\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{tikz,booktabs,graphicx,array,placeins}
\usetikzlibrary{arrows.meta,positioning,patterns}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A sharp Serrin-type uniqueness threshold for the Oseen system via pressure-induced concentration},pdfauthor={Francisco Javier Fernández Fernández},pdfsubject={Uniqueness for parabolic systems with prescribed drift},pdfkeywords={Oseen system, Serrin threshold, nonuniqueness, Leray projection}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Qq}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\norm}[1]{\left\|#1\right\|}

\title[Sharp uniqueness threshold for Oseen]{A sharp Serrin-type uniqueness threshold for the Oseen system via pressure-induced concentration}
\author{Francisco Javier Fernández Fernández}
\address{Área de Análisis Matemático, Universidade de Santiago de Compostela, Santiago de Compostela, Spain}
\email{fjavier.fernandez@usc.es}
\thanks{Corresponding author: Departamento de Matemáticas, Universidade de Santiago de Compostela, Santiago de Compostela, Spain. E-mail: \texttt{fjavier.fernandez@usc.es}.}
\date{16 December 2026 (extended preprint)}
\begin{document}
\begin{abstract}
{We determine the sharp Serrin-type mixed-norm criterion for universal uniqueness of distributional energy-class solutions of the evolutionary Oseen system on $\R^3$ and $\T^3$. For a prescribed solenoidal drift $b\in L^p_tL^q_x$ with $2/p+3/q\le1$, the equation implies strong $L^2$ continuity and global energy equality, without assuming energy admissibility. Conversely, for either domain and any finite time horizon we construct a single drift in every strictly supercritical mixed Lebesgue space and in none of the critical or subcritical spaces. This drift is continuous in $L^2$, square integrable in $H^1$, zero initially and smooth at positive times. For every $\nu>0$, the same drift admits a nonzero solution with zero weak initial datum and limiting $L^2$ norm one. The solution satisfies energy equality between positive times but violates the energy inequality from zero. The construction combines smoothing commutators of separated projected transports, a concentration cascade and a limit of homogeneous viscous evolutions. On the torus the same drift belongs to the scalar parabolic uniqueness class. We also obtain rigidity at the weak-$L^2_tL^\infty_x$ endpoint under positive-time energy admissibility, and a variational uniqueness criterion for weak spatial Serrin norms including $L^\infty_tL^{3,\infty}_x$. The constructed drift satisfies a logarithmically weakened time-integrability condition.}
\end{abstract}
\maketitle
\section{Introduction and main results}\label{sec:intro}
We study the evolutionary Oseen system with a prescribed, divergence-free drift $b$:
\begin{equation}\label{eq:oseen}
 \partial_t u-\nu\Delta u+(b\cdot\nabla)u+\nabla p=0,
 \qquad \operatorname{div}u=\operatorname{div}b=0,
\end{equation}
where $\nu>0$. The domain is either $\R^3$ or the flat cubic torus $\T^3=(\R/2\pi\mathbb Z)^3$. If the prescribed drift is a constant vector $B_0$, the equation is the classical evolutionary Oseen system, obtained by linearizing the Navier--Stokes equation about the constant flow $B_0$ (see \cite[Section 2, equation (2.2)]{GR2013}). Here we allow $b$ to depend on both time and space. We retain only the transport term $(b\cdot\nabla)u$: the full linearization about a variable background would also contain $(u\cdot\nabla)b$. The drift $b$ is prescribed independently of $u$. The question is whether the distributional formulation of \eqref{eq:oseen}, together with the spatial and temporal integrability of an energy solution, determines the solution uniquely from its weak initial trace.

For $1\le p,q\le\infty$, we write $L^p_tL^q_x=L^p(0,T;L^q(\Omega))$, with the convention $1/\infty=0$, and use analogous notation for other spatial spaces.
For smooth solutions, testing the equation with $u$ gives
\[
 \frac12\frac{d}{dt}\norm{u}_2^2+\nu\norm{\nabla u}_2^2=0.
\]
{For energy-class solutions the test by the velocity must be justified. The usual energy bounds on the drift and velocity give a time derivative in $L^{4/3}_t(H^1_\sigma)^*$, which is not the integrability required by the Hilbert-triple chain rule. Section~\ref{sec:prelim} explains this difficulty. We ask whether the critical and subcritical Ladyzhenskaya--Prodi--Serrin condition $2/p+3/q\le1$ is precisely the region of universal uniqueness; the scaling behind this condition is discussed there as well.}
The extended version also includes an illustration of the elementary mechanism by archived computations (Section~\ref{sec:numerical}), and separate analytic refinements of the radial coupling and the effective viscous pulse phase. None of these computations is used in the proofs of the main results.
\subsection{Solution class and main results}
Let $H=L^2_\sigma(\Omega)$ be the real Hilbert space of distributionally divergence-free square-integrable vector fields, and set $H^m_\sigma=H^m(\Omega)^3\cap H$. We use ordinary Lebesgue measure on both domains. Norms with a subscript $q$ are spatial $L^q$ norms; $\asymp$ denotes two-sided bounds by positive constants. Weak continuity in $H$ is denoted by $C_w([0,T];H)$. We do not impose a zero spatial mean on the velocity. On $\T^3$, every constant vector field belongs to $H$; equivalently, the zero Fourier mode is retained. Nonzero constant fields do not belong to $H$ on $\R^3$. The zero-mean normalization of the periodic pressure is independent of this convention for the velocity.
For clarity, we say that $u$ is a distributional solution with initial datum $u_0\in H$ if $u\in L^\infty(0,T;H)\cap L^2(0,T;H^1_\sigma)$ and
\begin{equation}\label{eq:weak}
 \begin{split}
 &-\int_0^T (u,\partial_t\phi)\,dt
 +\nu\int_0^T (\nabla u,\nabla\phi)\,dt
 -\int_0^T\!\int_\Omega (u\otimes b):\nabla\phi\,dx\,dt\\
 &\hspace{35mm}=(u_0,\phi(0))
 \end{split}
\end{equation}
{
for each solenoidal test field $\phi$ in the following space, according to the domain. On $\R^3$ we take
\[
 \mathcal D_{\sigma,T}(\R^3)=\{\phi\in C_c^\infty([0,T)\times\R^3;\R^3):\operatorname{div}_x\phi=0\}.
\]
On $\T^3$ we take
\[
\begin{aligned}
 \mathcal D_{\sigma,T}(\T^3)=\{\phi\in C^\infty([0,T]\times\T^3;\R^3):\;&\operatorname{div}_x\phi=0,\\
 &\phi=0\text{ near }T\}.
\end{aligned}
\]
}
In the first case the functions are smooth up to $t=0$, vanish near $T$, and have support in a fixed spatial compact set. In both cases $\phi(0)$ need not vanish: the right-hand side of \eqref{eq:weak} encodes the initial datum. Here $(u\otimes b)_{ij}=u_i b_j$ and $(\nabla\phi)_{ij}=\partial_j\phi_i$. All terms are well-defined for the constructed drift and for the drifts in Theorem~\ref{thm:sharp}(1). The definition does not include an energy inequality. 

\begin{theorem}\label{thm:main}
For each choice $\Omega=\R^3$ or $\T^3$, there exist $T>0$ and a real, divergence-free field
\[
 b\in C([0,T];H)\cap L^2(0,T;H^1_\sigma),\qquad b(0)=0,
\]
with $b\in C^\infty((0,T)\times\Omega)$ and $b$ bounded on every strip $[\tau,T]\times\Omega$, $0<\tau<T$, such that for every $\nu>0$ there is a distributional solution $u_\nu\in C_w([0,T];H)\cap L^2(0,T;H^1_\sigma)$ of \eqref{eq:oseen} in the sense of \eqref{eq:weak}, with $u_\nu(0)=0$ weakly in $H$ and $\lim_{t\downarrow0}\norm{u_\nu(t)}_2=1$. The full equation has a pressure $p_\nu\in L^{5/3}((0,T)\times\Omega)$. The same $b$ works for all $\nu$. Moreover $u_\nu\in C((0,T];H)$ (its restriction to every $[\tau,T]$, $0<\tau<T$, is continuous in the $L^2$ norm) and
\[
 \tfrac12\norm{u_\nu(t)}_2^2+\nu\int_0^t\norm{\nabla u_\nu(s)}_2^2\,ds=\tfrac12,
 \qquad 0<t\le T.
\]
\end{theorem}

The identically zero velocity, with zero pressure, satisfies \eqref{eq:weak} for the same $b$, $\nu$ and $u_0=0$ as the constructed solution $u_\nu$. The two velocities are distinct because
\[
 (u_\nu(t),h)\longrightarrow 0\quad(h\in H),\qquad
 \norm{u_\nu(t)}_2\longrightarrow 1\qquad(t\downarrow0).
\]
The first limit is the weak initial trace; the second shows that the convergence is not strong. There is no contradiction with weak lower semicontinuity of the norm. The kinetic energy has right-hand limit $1/2$, although the kinetic energy of the initial datum is zero.

 The usual energy inequality from the initial time, for a prescribed datum $u_0$, is
\[
 \tfrac12\norm{u(t)}_2^2+\nu\int_0^t\norm{\nabla u(s)}_2^2\,ds
 \leq\tfrac12\norm{u_0}_2^2.
\]
Here $u_0=0$, so the right-hand side is zero. Both terms on the left are nonnegative; hence any solution satisfying this inequality from zero must vanish almost everywhere, and at every time if represented weakly continuously in $H$. For the constructed $u_\nu$, Theorem~\ref{thm:main} instead gives $1/2$ on the left for every $t>0$. The weak initial trace does not force the norm to converge to the norm of the datum. On intervals starting at any $s>0$ the usual energy equality holds. Thus the nonuniqueness is in the functional energy class $L^\infty(0,T;H)\cap L^2(0,T;H^1_\sigma)$ with the distributional initial condition, and not in the energy-admissible class satisfying the inequality from time zero. Nor does the example establish nonuniqueness among solutions strongly continuous in $H$ at time zero, or for the nonlinear Navier--Stokes system.

\subsection{Sharpness in the mixed-norm scale}
{Theorem~\ref{thm:main} provides the obstruction} to a universal uniqueness criterion based only on the mixed Lebesgue norm of the drift. The next theorem combines the counterexample with a sufficient condition for all drifts in the closed critical/subcritical region. The sufficient direction is a direct energy argument: the equation itself justifies testing by the velocity, without assuming the energy inequality. The converse uses the simultaneous two-sided mixed-norm bounds for the constructed drift. Both directions use \eqref{eq:weak}, which prescribes the datum through the initial term and does not impose strong continuity or an energy inequality.
\begin{theorem}[Sharp Serrin-type threshold]\label{thm:sharp}
Let $\Omega=\R^3$ or $\T^3$, $T>0$, $\nu>0$, and $1\leq p,q\leq\infty$, with $1/\infty=0$.
\begin{enumerate}
\item If $2/p+3/q\leq1$ and the real drift $b\in L^p_tL^q_x$ is distributionally divergence-free, every distributional solution in the sense of \eqref{eq:weak} admits a representative in $C([0,T];H)$ with $u(0)=u_0$ and satisfies
\begin{equation}\label{eq:serrinenergy}
 \tfrac12\norm{u(t)}_2^2+\nu\int_s^t\norm{\nabla u(r)}_2^2\,dr
 =\tfrac12\norm{u(s)}_2^2,\qquad 0\leq s\leq t\leq T.
\end{equation}
In particular there is at most one velocity in the distributional energy class for each prescribed datum. Two solutions for the same drift satisfy $\norm{u_1(t)-u_2(t)}_2\leq\norm{u_1(0)-u_2(0)}_2$.
\item For each domain and each prescribed $T>0$, there is a drift with the regularity of Theorem~\ref{thm:main}, independent of $\nu$, such that simultaneously for all $1\leq p,q\leq\infty$,
\begin{equation}\label{eq:sharpregion}
 b\in L^p_tL^q_x\quad\Longleftrightarrow\quad 2/p+3/q>1.
\end{equation}
The same drift gives nonuniqueness in the distributional energy class for zero initial datum for every $\nu>0$.
\end{enumerate}
Consequently, for a fixed pair $(p,q)$ the assumption $b\in L^p_tL^q_x$ guarantees at most one distributional energy-class solution for every solenoidal drift and every initial datum precisely in the region $2/p+3/q\leq1$. For each pair outside this region, part (2) supplies a counterexample even with the additional energy regularity of the drift stated in Theorem~\ref{thm:main}. The counterexample is common to all such pairs and all $\nu>0$. This is a sharp universal criterion in the mixed Lebesgue scale, not a necessary condition for uniqueness for an individual drift.
\end{theorem}
{
For a measurable scalar, vector or tensor field $f$ on a measure space with Lebesgue measure, its weak Lebesgue quasinorm, for $1\le r<\infty$, is
\begin{equation}\label{eq:weaklorentzdef}
 \mu_f(\lambda)=|\{|f|>\lambda\}|,\qquad
 \norm{f}_{L^{r,\infty}}=\sup_{\lambda>0}\lambda\,\mu_f(\lambda)^{1/r}.
\end{equation}
Here $|f|$ denotes the Euclidean or Frobenius norm when appropriate. In the temporal condition $b\in L^{2,\infty}_tL^\infty_x$ we apply this definition with $r=2$ on $(0,T)$ to $g(t)=\norm{b(t)}_\infty$, the essential supremum in space. Joint measurability makes $g$ measurable: for each $\lambda>0$ the condition $g(t)>\lambda$ can be expressed using the spatial measures of the sets $\{|b(t,x)|>\lambda\}$, which are measurable in $t$ by Tonelli. No strong measurability of $b$ with values in $L^\infty$ is needed.
}
The universal quantifier in part (1) is essential: part (2) does not say that every strictly supercritical drift causes nonuniqueness. It says that no such mixed-norm condition, even combined with the energy regularity of the drift, can guarantee uniqueness for all drifts. Proposition~\ref{prop:lorentz} treats the weak-$L^2_t L^\infty_x$ endpoint under a positive-time energy inequality. Proposition~\ref{prop:spatiallorentz} gives a separate variational criterion with weak spatial norms. Section~\ref{sec:consequences} also records a logarithmic integrability property of the constructed drift.

\subsection{Relation to previous work}
The corresponding scalar equation has a different uniqueness theory. Bonicatto, Ciampa and Crippa \cite[Definitions 2.1, 2.3 and Theorem 2.7]{BCC2024} prove uniqueness of scalar parabolic solutions on the torus for a divergence-free drift in $L^2_tL^2_x$. Their definition imposes the same energy-space integrability, without assuming the energy inequality in advance. Theorem~\ref{thm:main} shows that this result cannot be extended to the projected vector system just by replacing the scalar with a divergence-free vector field. A precise formulation is given in Section~\ref{sec:consequences}.

There is already a pressure-free route to periodic vector nonuniqueness. Given a two-dimensional periodic scalar solution $\rho$ with divergence-free drift $a$, set
\[
 b=(a_1,a_2,0),\qquad u=(0,0,\rho),
\]
independently of $x_3$. Both fields are solenoidal and the three-dimensional equation holds with zero pressure, by averaging the third component of an arbitrary vector test in $x_3$. Constant rescalings accommodate the period of the torus. This applies to differences of the two solutions with common data in \cite[Theorems 1.1 and 1.2 of the cited preprint version]{MS2025}, and to the bounded-energy zero-datum example of \cite[Theorem 4, Section 8]{CL2026}. Such lifts preserve the energy-space integrability of the scalar, but cannot yield a nonzero solution of this type with $b\in L^2_tL^2_x$, by \cite[Theorem 2.7]{BCC2024}. The direct lift of a nonzero profile independent of the third coordinate also has infinite spatial energy on $\R^3$. Our construction instead retains the energy regularity of the drift itself and uses nonlocal pressure coupling.

Guenther and Roetman \cite[Sections 5--6]{GR2013} treat the constant-drift Oseen system and exhibit a Tychonoff-type zero-datum solution $v(x,y,z,t)=(\varphi(y,t),0,0)$ with spatially constant pressure. This nontrivial shear has infinite spatial $L^2$ norm. Here both the prescribed nonconstant drift and the velocity have finite spatial energy.

Ibdah \cite[Theorems 1.1, 1.3, 2.1 and 3.3]{Ibdah2026} constructs a fundamental matrix under strictly subcritical Serrin assumptions and derives a priori spatial H\"older estimates controlled by additional supercritical drift norms. The latter estimates retain the assumptions of the fundamental-matrix construction. Our drift satisfies the additional $L^\infty_tL^2_x\cap L^2_tL^{q_1}_x$ integrability for finite $q_1>6$, but lies outside the critical and subcritical Serrin classes. A priori smoothing for a constructed evolution does not imply representation of every distributional energy solution by that evolution.

The passive solenoidal vector equation, including the pressure term, is also studied in the inviscid mixing work of Kumar and Weber \cite[Section 2 and Lemma 2.5]{KW2026}; their uniqueness estimate assumes additional spatial regularity of the drift. Kumar \cite[Theorems 1.4 and 1.5]{Kumar2024} considers viscous dissipation in a channel with prescribed boundary data. The Cauchy problem with weak zero initial trace considered here is distinct from that boundary-driven problem. A useful methodological precedent is the scalar inverse-mixing construction of Cheskidov and Liu \cite[Theorem 4 and Section 8]{CL2026}, where diffusion is treated perturbatively. We use this general type of cascade and comparison argument; our contribution is the realization of a spatial dilation by projected transport with quantitative bounds allowing the drift itself to remain in the energy class. {
For related periodic duality results in larger solution classes, see \cite[Appendix A]{CLuo2022}.
} The positive direction of Theorem~\ref{thm:sharp} instead assumes the energy-space integrability of the solution and does not require the drift to solve Navier--Stokes. Further comparisons are given after the construction.

Silvestre and Vicol \cite[Theorems 1.1 and 4.1]{SV2012} treat the same Euclidean projected equation (opposite pressure sign, unit viscosity). Their H\"older existence result uses the critical Morrey--Campanato condition $b\in L^p_t M^\beta_x$, $p=2/(1+\beta)$, $-1<\beta\le1$, with an additional small-scale condition at $\beta=-1$. Our zero-datum example is compatible with H\"older existence. On a fixed fraction of pulse times, testing their seminorm \cite[(1.6)--(1.7)]{SV2012} on a ball scaled with a nonconstant pulse gives $[b(t)]_{M^\beta}\gtrsim_\beta\ell_n^{-1-\beta}n^{14}$: use absolute average for $\beta<0$, mean oscillation for $\beta=0$, and oscillation relative to the center for $\beta>0$. The critical finite-$p$ stage costs are at least $cn^{14p-2}$; at $\beta=-1$ the supremum is infinite. These exclusions survive viscosity normalization and do not establish a general Morrey--Campanato uniqueness threshold.

Recent preprints report nonuniqueness for the unforced three-dimensional Navier--Stokes equations; see \cite{HWY,GYSHA,HQSZ,BCL}. These reports are used only for context. In particular, Buckmaster, Coiculescu and Li \cite[Theorem A and Section 1.4]{BCL} construct a discretely self-similar background and a growing Floquet mode via a pressure-mediated strain return between thin rings. Their linearized equation contains $(w\cdot\nabla)b$ in addition to the skew transport $K_b$ considered here. The pressure-mediated coupling is a relevant methodological comparison, but their stress return is not the conservative group commutator constructed below.

In particular, conditional on \cite[Theorem A]{BCL}, there are distinct suitable Navier--Stokes solutions in $L^\infty_tL^{3,\infty}_x$ with the same strong initial datum and global and local energy equality. Proposition~\ref{prop:spatiallorentz} gives unconditional uniqueness of the prescribed-drift Oseen equation in the energy class for each fixed drift in precisely this space. There is no contradiction: different nonlinear branches have different advecting velocities. This comparison does not imply branching from smooth initial data, and the constructed Oseen drift lies outside the stated weak spatial class.

{
Tables~\ref{tab:linearprior} and \ref{tab:nonlinearprior} summarize the preceding comparisons.
}

\begin{table}[htbp]
\centering

\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.34\linewidth}>{\raggedright\arraybackslash}p{.36\linewidth}@{}}
\toprule
Reference & Setting and result & Distinction from the present work\\
\midrule
Bonicatto--Ciampa--Crippa \cite{BCC2024} & Scalar periodic equation; uniqueness for $b\in L^2_tL^2_x$ in the parabolic class. & Our solenoidal vector system admits nonuniqueness with this drift integrability.\\
Moerschell--Sorella; Cheskidov--Liu \cite{MS2025,CL2026} & Scalar advection--diffusion nonuniqueness; periodic pressure-free lifts are possible. & The lifts cannot have $b\in L^2_tL^2_x$ in the scalar energy class. The inverse cascade in \cite{CL2026} is a methodological precedent.\\
Guenther--Roetman \cite{GR2013} & Constant-drift Oseen; Tychonoff-type zero-datum shear. & The shear has infinite spatial $L^2$ norm on $\R^3$.\\
Ibdah \cite{Ibdah2026} & Fundamental matrix under strictly subcritical assumptions; additional supercritical norms in regularity estimates. & {The constructed drift lies outside those subcritical assumptions.}\\
Silvestre--Vicol \cite{SV2012} & Vector drift--diffusion with pressure; critical Morrey--Campanato H\"older existence. & Existence/regularity of an evolution, not the present energy-class sharpness assertion.\\
Cheskidov--Luo \cite{CLuo2022} & Periodic duality results for transport--diffusion. & Different solution classes; see the discussion above.\\
Kumar--Weber; Kumar \cite{KW2026,Kumar2024} & Inviscid passive-vector mixing; viscous channel dissipation, respectively. & Different drift regularity or boundary-driven setting.\\
Present work & Prescribed-drift Oseen on $\R^3$ and $\T^3$. & Finite-energy drift, zero weak trace, pressure-induced conservative transfer and sharp mixed-norm threshold.\\
\bottomrule
\end{tabular}
\caption{{Linear and scalar precedents. The comparisons concern the results discussed above, not an exhaustive classification.}}
\label{tab:linearprior}
\end{table}
\begin{table}[htbp]
\centering

\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.34\linewidth}>{\raggedright\arraybackslash}p{.36\linewidth}@{}}
\toprule
Reference & Reported mechanism & Distinction from the present work\\
\midrule
Hou--Wang--Yang \cite{HWY} & Unforced Navier--Stokes; self-similar instability and computer-assisted estimates. & Common singular strong datum, nonlinear branching.\\
Hou--Qin--Song--Zhang \cite{HQSZ} & Viscous cascade and quadratic stress transfer. & Amplification, not a skew transport loop.\\
Buckmaster--Coiculescu--Li \cite{BCL} & Discrete self-similarity and Floquet instability. & Growing mode with pressure-mediated strain return.\\
George et al. \cite{GYSHA} & Preprint on formalization of Navier--Stokes nonuniqueness. & Context only; no formalization result is used here.\\
Present work & One prescribed drift for all viscosities; skew projected transport. & Nonzero solution with zero weak initial trace; no global energy inequality from zero.\\
\bottomrule
\end{tabular}
\caption{{Comparison with recent nonlinear preprints, conditional on their reported results. None of these comparisons asserts nonuniqueness from smooth Navier--Stokes data.}}
\label{tab:nonlinearprior}
\end{table}

{\paragraph{Organization.} Section~\ref{sec:prelim} gathers the functional tools and Section~\ref{sec:uniqueness} proves the sufficient part of Theorem~\ref{thm:sharp} and the two Lorentz criteria. Section~\ref{sec:target} explains the construction and formulates the elementary stage. The projected groups, pressure commutator and quantitative transfer are established in Sections~\ref{sec:groups}--\ref{sec:products}. Sections~\ref{sec:stage} and \ref{sec:torus} complete the stage on the whole space and on large tori. Sections~\ref{sec:cascade} and \ref{sec:viscous} construct the drift and the viscous solution. Section~\ref{sec:consequences} proves the converse of the sharpness theorem, including the arbitrary time horizon, and draws the consequences. Section~\ref{sec:numerical} illustrates the elementary mechanism computationally. Appendices~\ref{app:chain} and \ref{app:pressure} contain the energy identity and periodic pressure estimates; Appendices~\ref{app:radial-num}--\ref{app:effective-viscous} develop the additional analysis and numerical methodology.}
\FloatBarrier
\section{Functional setting and preliminary facts}\label{sec:prelim}
\subsection{Sobolev embedding and parabolic scaling}
{Write $X=H^1_\sigma(\Omega)$, with the inhomogeneous $H^1$ norm, and use $X\subset H\subset X^*$ with the $L^2$ pivot. We first recall the embedding used in both the uniqueness proof and the construction.}
On both domains we use the continuous embedding $H^1(\Omega)\hookrightarrow L^6(\Omega)$. On $\R^3$ this is the Sobolev inequality \cite[Theorem 9.9, p.~278]{Brezis2011}. On $\T^3$ let $\widetilde z$ be the periodic extension of $z\in H^1(\T^3)$ and choose a smooth compactly supported cutoff $\chi$ on $\R^3$ equal to one on a fundamental cell. Applying the Euclidean inequality to $\chi\widetilde z$ gives $\norm{z}_6\le C\norm{z}_{H^1}$, since the support of $\chi$ intersects only finitely many cells and $\nabla(\chi\widetilde z)=\chi\nabla\widetilde z+\widetilde z\nabla\chi$. In particular the $L^2$ term in the inhomogeneous $H^1$ norm is retained.
If both $b$ and $u$ belong to $L^\infty_tL^2_x\cap L^2_tH^1_x$, interpolation yields $b\in L^4_tL^3_x$ and $u\in L^2_tL^6_x$. Thus $u\otimes b\in L^{4/3}_tL^2_x$, and the projected equation gives a time derivative in $L^{4/3}(0,T;(H^1_\sigma)^*)$, not necessarily in $L^2(0,T;(H^1_\sigma)^*)$. Here $H^1_\sigma$ is the divergence-free subspace of $H^1(\Omega)^3$. These bounds alone do not justify the classical Hilbert-triple energy identity, nor do they prove nonuniqueness.
In the terminology of the classical Ladyzhenskaya--Prodi--Serrin scale (see \cite[Section 1.2]{CLuo2022}), the critical line is $2/p+3/q=1$, including $(p,q)=(2,\infty)$ and $(\infty,3)$; the subcritical and supercritical regions correspond to $2/p+3/q<1$ and $2/p+3/q>1$, respectively.  On $\R^3$, this terminology comes from the parabolic scaling. For $\lambda>0$, set
\[
 b_\lambda(t,x)=\lambda b(\lambda^2t,\lambda x),\qquad
 0<t<T/\lambda^2.
\]
If $u$ and $p$ are rescaled as $u_\lambda(t,x)=\lambda u(\lambda^2t,\lambda x)$ and $p_\lambda(t,x)=\lambda^2p(\lambda^2t,\lambda x)$, each term of \eqref{eq:oseen} is multiplied by $\lambda^3$ at the rescaled point, with the same viscosity. The spatial change of variables $y=\lambda x$ gives $\norm{b_\lambda(t)}_q=\lambda^{1-3/q}\norm{b(\lambda^2t)}_q$. For finite $p$, the time change $s=\lambda^2t$ then yields
\begin{align*}
 \norm{b_\lambda}_{L^p(0,T/\lambda^2;L^q)}^p
 &=\lambda^{p(1-3/q)-2}\int_0^T\norm{b(s)}_q^p\,ds,\\
 \norm{b_\lambda}_{L^p(0,T/\lambda^2;L^q)}
 &=\lambda^{1-2/p-3/q}\norm{b}_{L^p(0,T;L^q)}.
\end{align*}
For $q=\infty$ the spatial step uses the essential supremum, and for $p=\infty$ the time step uses the essential supremum instead of integration. The same norm identity holds with $1/\infty=0$.
For $\lambda>1$ the scaling concentrates the field in space and shortens its time scale. Its mixed norm decreases in the supercritical region, is unchanged on the critical line, and increases in the subcritical region (Figure~\ref{fig:scaling}). The curves in the figure are the exact factors for exponents $1/2$, $0$ and $-1/2$, not numerical data. This classification describes scaling, not by itself a uniqueness theorem. On the fixed torus arbitrary continuous dilations do not preserve the domain; we retain the same terminology for the exponents.
\begin{figure}[htbp]
\centering

\begin{tikzpicture}[x=1.28cm,y=1.05cm,>=Stealth, every node/.style={font=\small}]
 \draw[->,black] (0,0)--(4.5,0) node[right] {$\lambda$};
 \draw[->,black] (0,0)--(0,3.55) node[above] {Norm factor};
 \draw[black,densely dotted] (0,1.35)--(4.05,1.35);
 \node[left] at (0,1.35) {$1$};
 \node[below] at (.6,0) {$1$};
 \draw[black,densely dotted] (.6,0)--(.6,1.35);
 \draw[black,thick,domain=1:4.2,samples=60] plot ({.6+\x-1},{1.35*sqrt(\x)});
 \draw[black,thick,dashed] (.6,1.35)--(3.8,1.35);
 \draw[black,thick,dashdotted,domain=1:4.2,samples=60] plot ({.6+\x-1},{1.35/sqrt(\x)});
 \node[anchor=west,align=left] at (3.85,2.77) {Subcritical};
 \node[anchor=west] at (3.85,1.35) {Critical};
 \node[anchor=west] at (3.85,.65) {Supercritical};
 \fill[black] (.6,1.35) circle (1.5pt);
 \node[align=center] at (2.65,-.65) {Increasing spatial concentration,\\ time horizon $T/\lambda^2$};
\end{tikzpicture}
\caption{Mixed-norm scaling factors on $\R^3$: exponents $1/2$, $0$, $-1/2$.}
\label{fig:scaling}
\end{figure}
\subsection{Density of smooth solenoidal tests}
{The weak formulation will be extended to $X^*$ by the following approximation. On either domain the smooth solenoidal spatial tests used in \eqref{eq:weak} are dense in $X$, and hence also in $H$.}
\emph{The torus.} Let $z\in X$. Its Fourier coefficients satisfy $k\cdot\widehat z(k)=0$ for every $k\in\mathbb Z^3$. Set
\[
 z_N(x)=\sum_{|k|\le N}\widehat z(k)e^{ik\cdot x}.
\]
This is a smooth periodic solenoidal field. It is real because the truncation is symmetric and $\widehat z(-k)=\overline{\widehat z(k)}$. The constant coefficient is included. Parseval's identity gives
\[
 \norm{z-z_N}_{H^1}^2=(2\pi)^3\sum_{|k|>N}(1+|k|^2)|\widehat z(k)|^2\longrightarrow0,
\]
since the full series is finite for $z\in H^1$.

\emph{The whole space.} Use the unitary Fourier transform with phase $e^{-ix\cdot\xi}$. For $z\in X$ and integer $N>1$, define
\[
 \widehat z_N(\xi)=\mathbf1_{\{N^{-1}\le |\xi|\le N\}}\widehat z(\xi).
\]
The symmetry and solenoidality of $\widehat z$ are preserved. By Plancherel,
\[
 \norm{z-z_N}_{H^1}^2=\int_{\{|\xi|<N^{-1}\}\cup\{|\xi|>N\}}
 (1+|\xi|^2)|\widehat z(\xi)|^2\,d\xi\longrightarrow0.
\]
Indeed the integrand is integrable and the indicators tend to zero almost everywhere. The truncation separates the frequencies from zero; it does not produce compact spatial support.

For fixed $N$, define the vector potential $A_N$ by
\[
 \widehat A_N(\xi)=\frac{i\xi\times\widehat z_N(\xi)}{|\xi|^2}
\]
on the annulus and by zero outside it. Since the multiplier is bounded there and the frequencies are bounded, $A_N\in H^2(\R^3)^3$. More explicitly,
\[
 \int(1+|\xi|^2)^2|\widehat A_N|^2\,d\xi
 \le C_N\int(1+|\xi|^2)|\widehat z_N|^2\,d\xi<\infty.
\]
Conjugate symmetry shows that $A_N$ is real. Using $\xi\cdot\widehat z_N=0$ and the vector triple-product identity gives
\[
 i\xi\times\widehat A_N
 =-\frac{\xi\times(\xi\times\widehat z_N)}{|\xi|^2}=\widehat z_N.
\]
Thus $\operatorname{curl}A_N=z_N$. Choose real $A_{N,j}\in C_c^\infty(\R^3;\R^3)$ with $A_{N,j}\to A_N$ in $H^2$. Such an approximation is obtained by multiplying by smooth cutoffs equal to one on increasing balls and then mollifying; the cutoff errors through order two tend to zero by the $H^2$ tail bounds and the derivative bounds on the cutoffs. The fields $\operatorname{curl}A_{N,j}$ are compactly supported, smooth and solenoidal because the divergence of a curl is zero. Moreover,
\[
 \norm{\operatorname{curl}A_{N,j}-z_N}_{H^1}
 \le C\norm{A_{N,j}-A_N}_{H^2}\longrightarrow0.
\]
Choose $j(N)$ so that this error is at most $1/N$ and combine it with $z_N\to z$ in $H^1$. This proves density on $\R^3$ as well.
\subsection{Helmholtz--Leray projection and pressure}
We denote by $\Pp:L^2(\Omega)^3\to H$ the orthogonal Helmholtz--Leray projection and put $\Qq=I-\Pp$. At every nonzero spatial frequency $\xi$ (or $k\in\mathbb Z^3$ on the torus), the Fourier symbols are
\[
 P(\xi)=I-\frac{\xi\otimes\xi}{|\xi|^2},\qquad
 Q(\xi)=\frac{\xi\otimes\xi}{|\xi|^2}.
\]
These are the orthogonal projections onto the plane perpendicular to $\xi$ and onto its orthogonal complement. At the constant torus mode set $P(0)=I$, $Q(0)=0$; the Euclidean value at zero is irrelevant in $L^2$. The symbols are real and even, so the projections preserve real fields. Plancherel, with the Sobolev weight $(1+|\xi|^2)^s$, gives contractivity on $H^s$ for every real $s$, in particular on $H^{-1}$, and the symbols commute with spatial differentiation. Equivalently, $P_{ij}=\delta_{ij}+R_iR_j$ with the Riesz transforms defined below (see \cite[Propositions 4.15--4.16]{RP2019} for the Euclidean multipliers). Section~\ref{sec:groups} constructs the associated transport groups.
 Solenoidal tests eliminate the pressure term. To see the formula for the pressure, first suppose the full equation is satisfied. Taking its spatial divergence and using $\operatorname{div}u=\operatorname{div}b=0$ gives
\[
 -\Delta p=\sum_{i,j=1}^3\partial_i\partial_j(u_i b_j).
\]
This is the pressure Poisson equation (compare \cite[equations (1.2)--(1.4)]{SV2012}, where the pressure has the opposite sign convention). Conversely, starting with the solenoidal formulation, we define the canonical pressure by
\[
 p=\sum_{i,j=1}^3 R_iR_j(u_i b_j),\qquad R_i=\partial_i(-\Delta)^{-1/2}.
\]
On $\R^3$, $R_i$ denotes the Fourier multiplier $i\xi_i/|\xi|$; its $L^s$ boundedness for $1<s<\infty$ and its symbol are given in \cite[Propositions 4.15--4.16, pp.~74--75]{RP2019}. On $\T^3$, the periodic Riesz transforms are defined on trigonometric polynomials by
\[
 \widehat f(k)=(2\pi)^{-3}\int_{\T^3}f(x)e^{-ik\cdot x}\,dx,
 \qquad k\in\mathbb Z^3,
\]
\[
 \widehat{R_j f}(k)=
 \begin{cases}i k_j|k|^{-1}\widehat f(k),&k\ne0,\\0,&k=0.\end{cases}
\]
For the analogous periodic definition in dimension two, see \cite[Section 2, p.~5 of the preprint]{CTV2015}. The first-order periodic multipliers are also bounded on $L^s$ for $1<s<\infty$. To see this, their heat representation on trigonometric polynomials is
\[
 R_j f=\frac{1}{\sqrt\pi}\int_0^\infty r^{-1/2}\partial_j e^{r\Delta}f\,dr,
\]
by integrating each nonzero Fourier mode; the zero mode contributes nothing. The periodic heat kernel is the sum of the Euclidean Gaussian over lattice translates. On a small coordinate ball around zero the terms from nonzero translates, integrated over $0<r\le1$, give a smooth kernel, by Gaussian decay with all spatial derivatives. Over $r\ge1$, the differentiated periodic heat kernel decays exponentially by its Fourier series, and the corresponding Euclidean kernel integral is smooth there. Thus the periodic Riesz kernel agrees locally with the Euclidean Riesz kernel up to a smooth remainder and is smooth away from the origin. Localizing by a smooth partition of unity as in Appendix~\ref{app:pressure} and using the Euclidean bound gives the stated $L^s$ estimate. The second-order multiplier has symbol $-k_i k_j/|k|^2$ for $k\ne0$ and zero at $k=0$. Consequently the periodic pressure has zero mean, regardless of the constant mode of $u$, which the Leray projection retains. The bound for the second-order multipliers on $L^s(\T^3)$, $1<s<\infty$, is proved directly in Appendix~\ref{app:pressure}. For the constructed drift the product belongs to $L^{5/3}((0,T)\times\Omega)$, and for the uniqueness criterion it belongs to $L^2_tL^2_x$. The pressure belongs to the corresponding space.  With $F=u\otimes b$, the multiplier identity $\Qq\operatorname{div}F=-\nabla p$ holds in distributions; it follows from the symbol of $\Qq=I-\Pp$ on $H^{-1}$. The solenoidal equation gives the projected residual zero by density of smooth solenoidal tests in $H^1_\sigma$. Section~\ref{sec:viscous} details this argument for the constructed drift; for the uniqueness criterion $F\in L^2_tL^2_x$ and the same argument applies. The full weak equation is obtained by adding $-\int_0^T\!\int_\Omega p\,\operatorname{div}_x\phi\,dx\,dt$ to the left-hand side of \eqref{eq:weak} and dropping the solenoidality restriction on the test fields. Thus the recovered pressure yields the original equation in distributions, with the same initial term.
\section{Uniqueness and energy equality}\label{sec:uniqueness}
\subsection{The strong mixed-norm criterion}
\begin{proof}[Proof of Theorem~\ref{thm:sharp}(1)]
	Put $X=H^1_\sigma(\Omega)$. The condition implies $3\leq q\leq\infty$. Write $\theta=3/q$, $r=2q/(q-2)$ for finite $q$, and $r=2$ if $q=\infty$. Sobolev embedding and interpolation give
	\[
	\norm{u(t)}_r\leq C\norm{u(t)}_2^{1-\theta}\norm{u(t)}_{H^1}^{\theta}.
	\]
	{Use the Sobolev inequality of Section~\ref{sec:prelim} on either domain.} The estimate at $\theta=0$ is simply the $L^2$ norm. With $a=2/\theta$ ($a=\infty$ when $\theta=0$), this yields $u\in L^a_tL^r_x$. Since $1/q+1/r=1/2$ and $1/p+1/a\leq1/2$, H\"older's inequality gives
	\begin{equation}\label{eq:serrinproduct}
		\norm{|b||u|}_{L^2_tL^2_x}
		\leq C T^{1/2-1/p-\theta/2}\norm{b}_{L^p_tL^q_x}
		\norm{u}_{L^\infty_tL^2_x}^{1-\theta}
		\norm{u}_{L^2_tH^1_x}^{\theta}.
	\end{equation}
	At $\theta=0,1$ the factor with zero exponent is omitted. In particular at the endpoints $(p,q)=(2,\infty),(\infty,3)$ the estimate uses, respectively, $u\in L^\infty_tL^2_x$ and $u\in L^2_tL^6_x$.
	The space-time divergence condition implies $\operatorname{div}b(t)=0$ for almost every $t$, by testing with separable time and space tests and taking a countable dense family of spatial tests on compact sets. The product in \eqref{eq:serrinproduct} is measurable with values in the separable space $L^2_x$, also for $q=\infty$.
	
	For $\psi\in X$ define $g(t)\in X^*$ by
	\[
	\langle g(t),\psi\rangle=-\nu(\nabla u(t),\nabla\psi)
	+\int_\Omega (u(t)\otimes b(t)):\nabla\psi\,dx.
	\]
	By \eqref{eq:serrinproduct}, $g\in L^2(0,T;X^*)$.  {The density statement of Section~\ref{sec:prelim} allows us to identify the time derivative in $X^*$.}
\emph{Extension of the weak equation.} For a smooth solenoidal spatial test $\psi$ and $\eta\in C_c^\infty(0,T)$, take $\phi(t,x)=\eta(t)\psi(x)$ in \eqref{eq:weak}. The result is
\[
 -\int_0^T (u(t),\psi)\eta'(t)\,dt
 =\int_0^T\langle g(t),\psi\rangle\eta(t)\,dt.
\]
Both sides are continuous linear functionals of $\psi\in X$ because $u\in L^2_tH$ and $g\in L^2_tX^*$. {By the density proved in Section~\ref{sec:prelim}} the identity holds for all $\psi\in X$. Hence $u'=g$ in $\mathcal D'(0,T;X^*)$, without applying a projection to an arbitrary distribution.
	
	 The Hilbert-triple identity in Appendix~\ref{app:chain} now supplies a representative $u\in C([0,T];H)$ and the chain rule. To identify its initial value, take a smooth solenoidal spatial test $\psi$ and a smooth temporal test $\eta$ vanishing near $T$ but not necessarily at zero. Integration by parts in $u'=g$ gives
\[
 -\int_0^T(u,\psi)\eta'\,dt-\int_0^T\langle g,\psi\rangle\eta\,dt
 =(u(0),\psi)\eta(0).
\]
By \eqref{eq:weak} the left side also equals $(u_0,\psi)\eta(0)$. Choosing $\eta(0)=1$ proves equality of the pairings. Density in $H$ follows from the same Fourier and curl-potential {approximations in Section~\ref{sec:prelim}} (or first approximating an $H$ field by its frequency truncations). Thus $u(0)=u_0$ in $H$. Any weakly continuous representative agrees with this representative at every time.
	
	 We next show that the transport term makes no contribution to the energy. Fix a time $t$ at which $u(t)\in H^1$, $b(t)\in L^q$ and $\operatorname{div}b(t)=0$; these properties hold for almost every $t$. Choose smooth compactly supported fields $z_j$ on $\R^3$ (smooth periodic fields on $\T^3$) converging to $u(t)$ in $H^1$. They need not be solenoidal. Since $|z_j|^2/2$ is an admissible scalar test for the divergence of $b(t)$,
\[
 \int_\Omega (z_j\otimes b):\nabla z_j\,dx
 =\int_\Omega b\cdot\nabla(|z_j|^2/2)\,dx=0.
\]
To pass to the limit, use $1/q+1/r+1/2=1$ and the continuous embedding $H^1\hookrightarrow L^r$, where $2\le r\le6$. Suppressing $t$ in the notation, H\"older's inequality gives
\begin{align*}
 &\left|\int_\Omega (z_j\otimes b):\nabla z_j-(u\otimes b):\nabla u\,dx\right|\\
 &\quad\le\norm b_q\bigl(\norm{z_j-u}_r\norm{\nabla z_j}_2
             +\norm u_r\norm{\nabla(z_j-u)}_2\bigr)\longrightarrow0.
\end{align*}
The same estimate holds at $q=3$, $r=6$, and $q=\infty$, $r=2$. We have therefore proved $\int_\Omega(u\otimes b):\nabla u\,dx=0$ for almost every $t$.

This pairing is integrable in time: by \eqref{eq:serrinproduct}, $u\otimes b\in L^2_tL^2_x$, and $\nabla u\in L^2_tL^2_x$. Since $u\in L^2(0,T;X)$ and $u'=g\in L^2(0,T;X^*)$, the chain rule applies and gives
\[
 \frac12\frac{d}{dt}\norm{u(t)}_2^2
 =\langle g(t),u(t)\rangle=-\nu\norm{\nabla u(t)}_2^2
 \quad\text{for a.e. }t.
\]
The squared norm is absolutely continuous, so integration from $s$ to $t$ yields \eqref{eq:serrinenergy} for every $0\le s\le t\le T$, with the strong initial trace identified above.

Finally, for two solutions $u_1,u_2$ with the same prescribed drift, the difference $w=u_1-u_2$ belongs to the same energy class and solves the linear weak equation with datum $u_1(0)-u_2(0)$. Applying the identity to $w$ with $s=0$ gives
\[
 \norm{w(t)}_2^2+2\nu\int_0^t\norm{\nabla w(r)}_2^2\,dr=\norm{w(0)}_2^2.
\]
{
This implies contractivity, and when the two data agree it gives $w(t)=0$ for every $t$. The energy identity follows directly from the equation and the stated integrability.
}
\end{proof}
\subsection{The weak temporal endpoint}
{The weak time norm is defined in \eqref{eq:weaklorentzdef}. We now prove rigidity under the stated positive-time energy condition.}

\begin{proposition}[Weak-$L^2$ time endpoint with positive-time energy inequality]\label{prop:lorentz}
Let $\Omega=\R^3$ or $\T^3$, $\nu>0$, and let $b$ be solenoidal with $b\in L^{2,\infty}_tL^\infty_x$. Suppose $w\in L^\infty_t H\cap L^2_{\mathrm{loc}}((0,T);H^1_\sigma)$ solves \eqref{eq:oseen} distributionally with zero weak initial datum, and
\[
 \norm{w(t)}_2^2+2\nu\int_s^t\norm{\nabla w(r)}_2^2\,dr\le\norm{w(s)}_2^2
\]
for almost every $s\in(0,T)$ and almost every $t\in(s,T)$. Then $w=0$. In particular, if in addition $b$ is bounded on every closed positive-time strip { (that is, $b\in L^\infty((\delta,S)\times\Omega)$ for every $0<\delta<S<T$)}, two distributional energy-class solutions with the same weak initial datum coincide.
\end{proposition}
\begin{proof}
We adapt Cheskidov and Liu's scalar argument \cite[Theorem 3(ii) and Proposition 11]{CL2026}.
{
\emph{Step 1: global dissipation and integrability of the transport tensor.}
Write
\[
 M=\operatorname{ess\,sup}_{0<t<T}\norm{w(t)}_2,\qquad
 K=\norm{g}_{L^{2,\infty}(0,T)},\qquad g(t)=\norm{b(t)}_\infty.
\]
By the assumed inequality there is a full-measure set of starting times $s$ for which it holds for almost every $t>s$. Intersect this set with the times for which $\norm{w(s)}_2\le M$ and choose a decreasing sequence $s_j\downarrow0$ there. For each fixed $j$, choose an increasing sequence of admissible final times tending to $T$. Dropping the nonnegative final energy and passing to the limit by monotone convergence gives
\[
 2\nu\int_{s_j}^T\norm{\nabla w(r)}_2^2\,dr\le M^2.
\]
A second application of monotone convergence, as $j\to\infty$, yields
\begin{equation}\label{eq:lorentz-global-diss}
 \int_0^T\norm{\nabla w(r)}_2^2\,dr\le M^2/(2\nu).
\end{equation}
Thus global dissipation is finite even though the hypothesis initially requires only local square integrability of the gradient. We have not used an energy inequality starting at zero.

For $K>0$, definition \eqref{eq:weaklorentzdef} gives $|\{r:g(r)>\lambda\}|\le K^2/\lambda^2$. The identity $g(r)=\int_0^\infty\mathbf1_{\{g(r)>\lambda\}}\,d\lambda$ and Tonelli's theorem imply, for $0<t\le T$,
\begin{align*}
 \int_0^t g(r)\,dr
 &=\int_0^\infty |\{r\in(0,t):g(r)>\lambda\}|\,d\lambda\\
 &\le\int_0^\infty\min\{t,K^2/\lambda^2\}\,d\lambda\\
 &=\int_0^{K/\sqrt t}t\,d\lambda+
 \int_{K/\sqrt t}^\infty K^2\lambda^{-2}\,d\lambda
 =2K\sqrt t.
\end{align*}
If $K=0$, the distribution function vanishes at every positive level, so $g=0$ almost everywhere and the same bound holds. Put $F=w\otimes b$, with $F_{ij}=w_i b_j$. Since $|F|=|w||b|$ pointwise,
\begin{equation}\label{eq:lorentz-tensor}
 \norm{F(r)}_2\le M g(r),\qquad
 \int_0^t\norm{F(r)}_2\,dr\le2KM\sqrt t.
\end{equation}
The first bound holds almost everywhere in time. Joint measurability and separability of the spatial $L^2$ tensor space make $F$ strongly measurable with values in that space. The second bound at $t=T$ gives Bochner integrability.

\emph{Step 2: the Fourier cutoff and its bounded equation.}
Use the unitary Fourier transform with phase $e^{-ix\cdot\xi}$ on $\R^3$, or the orthonormal Fourier basis on the $2\pi$-periodic torus, where $\xi=k\in\mathbb Z^3$. For $N>0$, define
\[
 \widehat{\Pi_N z}(\xi)=\mathbf1_{\{|\xi|\le N\}}\widehat z(\xi).
\]
This is the orthogonal projection onto frequencies of modulus at most $N$. It preserves real fields and $H$ and, unlike the annular cutoff {used for density in Section~\ref{sec:prelim}}, includes the zero mode on the torus. Its range need not be finite-dimensional on $\R^3$. The Leray projection has symbol $P(\xi)=I-\xi\otimes\xi/|\xi|^2$ for $\xi\ne0$, with $P(0)=I$ on the torus. The heat operator $e^{\nu\tau\Delta}$, $\tau\ge0$, has scalar symbol $e^{-\nu\tau|\xi|^2}$. The cutoff and the heat symbol are scalar, so both commute with $P(\xi)$ and with each other. At the torus zero mode the two scalar symbols and $P(0)$ act as the identity. On $\R^3$ the value at zero is irrelevant in $L^2$.

For an $L^2$ tensor $G$, the distributional divergence $(\operatorname{div}G)_i=\sum_j\partial_jG_{ij}$ has Fourier transform $i\widehat G(\xi)\xi$. The matrix Cauchy--Schwarz inequality and $\norm{P(\xi)}_{\mathrm{op}}\le1$ give
\[
 |P(\xi)i\widehat G(\xi)\xi|^2\le |\xi|^2|\widehat G(\xi)|^2.
\]
Integrating over $|\xi|\le N$ (summing on the torus) and applying Plancherel, we obtain
\begin{equation}\label{eq:lorentz-cutoff-bound}
 \norm{\Pi_N\Pp\operatorname{div}G}_2\le N\norm{G}_2.
\end{equation}
In particular the combined operator is bounded from $L^2$ tensors into $H$, even when the untruncated divergence is not an $L^2$ field. The divergence contributes zero at frequency zero.

Let $H_N=\Pi_N H$, $w_N=\Pi_Nw$, and $A_N=\nu\Delta|_{H_N}$. The space $H_N$ is closed in $H$ and $A_N$ is bounded on it, with $\norm{A_N}\le\nu N^2$. We claim that
\begin{equation}\label{eq:lorentz-truncated-eq}
 w_N'=A_N w_N-\Pi_N\Pp\operatorname{div}F
 \quad\text{in }\mathcal D'(0,T;H_N).
\end{equation}
Indeed, the solenoidal weak equation with a separated test $\eta(t)\psi(x)$, $\eta\in C_c^\infty(0,T)$, reads
\[
 -\int_0^T(w,\psi)\eta'\,dt
 =\int_0^T\big[\nu(w,\Delta\psi)+(F,\nabla\psi)\big]\eta\,dt.
\]
All terms are continuous with respect to the $H^2$ norm of $\psi$, by $w\in L^\infty_tH$ and \eqref{eq:lorentz-tensor}. Smooth solenoidal tests are dense in $H^2_\sigma$: on the torus, Fourier truncations converge in $H^2$; on $\R^3$, first truncate to $j^{-1}\le|\xi|\le j$, and then use the potential with symbol $i\xi\times\widehat z_j/|\xi|^2$. For fixed $j$ this potential is in $H^3$, its curl is $z_j$, and approximation in $H^3$ by compactly supported smooth potentials gives approximation of $z_j$ in $H^2$ by their curls. The annular truncations tend to $z$ in $H^2$, by Plancherel and dominated convergence. {This is the density argument of Section~\ref{sec:prelim} with one more derivative.}

We can therefore take $\psi=\Pi_N h$ for arbitrary $h\in H_N$, since this belongs to $H^2_\sigma$. Using self-adjointness of the cutoff, the commutation relations and the distributional identity $(\operatorname{div}F,\psi)=-(F,\nabla\psi)$, we obtain \eqref{eq:lorentz-truncated-eq} by duality in $H_N$. Its right-hand side is in $L^1(0,T;H_N)$: the first term is bounded in time, while the second is integrable by \eqref{eq:lorentz-tensor}--\eqref{eq:lorentz-cutoff-bound}. The same density argument works for tests with a temporal factor nonzero at zero in the initial weak formulation \eqref{eq:weak}.

\emph{Step 3: the initial trace and variation of constants.}
Let $G_N$ denote the right-hand side of \eqref{eq:lorentz-truncated-eq}. The Bochner primitive $t\mapsto\int_0^t G_N(r)\,dr$ is absolutely continuous on $[0,T]$. Subtracting it from $w_N$ gives an $H_N$-valued distribution with zero derivative, hence an almost everywhere constant field (test against fixed vectors in a countable dense subset of $H_N$). Consequently $w_N\in W^{1,1}(0,T;H_N)$ and has an absolutely continuous representative on $[0,T]$.

If the zero weak initial datum is given as a weak limit, take times tending to zero at which this representative equals $\Pi_Nw(t)$. For every $h\in H$, $(w_N(t),h)=(w(t),\Pi_N h)$ tends to zero, whereas absolute continuity gives the limit $(w_N(0),h)$. Thus $w_N(0)=0$. If instead the initial datum is specified through \eqref{eq:weak}, integration by parts in the absolutely continuous equation, against $\eta(t)h$ with $\eta(T)=0$, yields the initial pairing $(w_N(0),h)\eta(0)$. Comparing it with the zero initial term in the weak formulation, extended by the density argument above, gives the same conclusion. In neither interpretation do we assume a strong trace of $w$ itself.

Since $A_N$ is bounded, multiplying \eqref{eq:lorentz-truncated-eq} by $e^{-tA_N}$ and integrating in time yields, for the continuous representative,
\[
 w_N(t)=-\int_0^t e^{\nu(t-r)\Delta}\Pi_N\Pp\operatorname{div}F(r)\,dr.
\]
The heat operator is contractive in $H$ by Plancherel and the bound on its symbol. Equations \eqref{eq:lorentz-cutoff-bound} and \eqref{eq:lorentz-tensor} therefore imply
\begin{equation}\label{eq:lorentz-low}
 \norm{\Pi_N w(t)}_2\le N\int_0^t\norm{F(r)}_2\,dr\le2NKM\sqrt t
\end{equation}
for almost every $t$, for each fixed $N>0$. For every positive rational $N$, discard the null set where the original $\Pi_N w(t)$ may differ from its continuous representative. Discard also the null sets where $w(t)\notin H^1_\sigma$ or $\norm{w(t)}_2>M$. The countable union is null. At each remaining time all rational cutoffs satisfy \eqref{eq:lorentz-low}. For a real $N>0$ take positive rationals $N_j\downarrow N$. The indicators of the closed frequency balls converge pointwise to the indicator of the closed ball of radius $N$, including any Fourier modes on its boundary. Plancherel and dominated convergence imply $\Pi_{N_j} w(t)\to\Pi_N w(t)$ strongly in $H$. Passing to the limit proves \eqref{eq:lorentz-low} for every real $N>0$ on the same full-measure set. A cutoff depending on time is thus permissible.

If $M=0$, $w=0$ almost everywhere by definition. If $K=0$, \eqref{eq:lorentz-low} gives $\Pi_Nw=0$ for every integer $N>0$ on the common set, and $\Pi_Nw\to w$ in $H$ as $N\to\infty$. Hence $w=0$ also in this case. Below we may assume $K,M>0$.

\emph{Step 4: a nonzero solution would have infinite dissipation.}
The exceptional pairs $(s,t)$, $0<s<t<T$, for which the assumed energy inequality fails form a measurable null set: measurability follows from the energy norms and the integral of the nonnegative gradient energy, and nullity follows from Fubini in the order stated in the hypothesis. Applying Fubini in the reverse order, for almost every final time $s_*$ the inequality holds for almost every starting time $t<s_*$. If $w\ne0$ as an almost everywhere defined field, the set of times where $\norm{w(t)}_2>0$ has positive measure. We can choose $s_*$ in this set which is also a good final time and set $m=\norm{w(s_*)}_2>0$. The nonnegative dissipation term in the inequality with final time $s_*$ gives $\norm{w(t)}_2\ge m$ for almost every $t<s_*$.

For such times in the common full-measure set of Step 3, take
\[
 N(t)=\frac{m}{4KM\sqrt t}.
\]
By \eqref{eq:lorentz-low}, $\norm{\Pi_{N(t)}w(t)}_2\le m/2$, and the triangle inequality gives
\[
 \norm{(I-\Pi_{N(t)})w(t)}_2
 \ge\norm{w(t)}_2-\norm{\Pi_{N(t)}w(t)}_2\ge m/2.
\]
Plancherel now shows, on $\R^3$ (with the corresponding sum on the torus), that
\begin{align*}
 \norm{\nabla w(t)}_2^2
 &\ge\int_{|\xi|>N(t)}|\xi|^2|\widehat w(t,\xi)|^2\,d\xi\\
 &\ge N(t)^2\norm{(I-\Pi_{N(t)})w(t)}_2^2
 \ge\frac{m^4}{64K^2M^2t}.
\end{align*}
This means that a positive amount of the $L^2$ norm would have to remain at frequencies of order $t^{-1/2}$ or higher as $t\downarrow0$. It is a frequency-space statement, not an assertion of spatial localization. For $0<\varepsilon<s_*$, integrating the lower bound and using \eqref{eq:lorentz-global-diss} yields
\[
 \frac{m^4}{64K^2M^2}\log\frac{s_*}{\varepsilon}
 \le\int_\varepsilon^{s_*}\norm{\nabla w(t)}_2^2\,dt\le\frac{M^2}{2\nu}.
\]
The left-hand side tends to infinity as $\varepsilon\downarrow0$, a contradiction. Global, not merely local, finiteness of the dissipation is crucial. This proves $w=0$ almost everywhere.

\emph{Step 5: application to two solutions.}
Let $u_1,u_2$ solve the same prescribed-drift equation with the same viscosity and weak initial datum. Their difference $w=u_1-u_2$ solves the homogeneous equation with zero weak datum and lies in the same functional energy class. Under the additional bounded-strip hypothesis, fix $0<\delta<S<T$. On $(\delta,S)$, $w\otimes b\in L^2_tL^2_x$, since $w\in L^\infty_tH$ and $b$ is essentially bounded there. The diffusion term belongs to $L^2(\delta,S;X^*)$, where $X=H^1_\sigma$. By solenoidal test density, the equation gives $w'\in L^2(\delta,S;X^*)$. Appendix~\ref{app:chain} supplies a strongly continuous representative on $[\delta,S]$. The transport pairing vanishes by the $H^1$ approximation argument of Theorem~\ref{thm:sharp}, now with bounded $b$, and the chain rule gives
\[
 \norm{w(t)}_2^2+2\nu\int_s^t\norm{\nabla w(r)}_2^2\,dr
 =\norm{w(s)}_2^2,\qquad \delta\le s\le t\le S.
\]
The continuous representatives agree on overlapping intervals because they agree almost everywhere. Exhausting $(0,T)$ by such intervals establishes the required positive-time energy inequality for the difference; no inequality for either solution at zero is needed. The first part then yields $u_1=u_2$. The bounded-strip condition concerns $b$ alone and requires no bound uniform as $\delta\downarrow0$.
}
\end{proof}

{
The low-frequency argument in Steps 2--3, including \eqref{eq:lorentz-tensor}, does not use the positive-time energy inequality. Suppose it is omitted but $w$ has finite global gradient energy. If $\operatorname{ess\,liminf}_{t\downarrow0}\norm{w(t)}_2>0$, there are $m>0$ and $\delta>0$ such that $\norm{w(t)}_2\ge m$ for almost every $0<t<\delta$. For $K,M>0$ the same choice of $N(t)$ and the calculation in Step 4 imply $\norm{\nabla w(t)}_2^2\ge m^4/(64K^2M^2t)$ there. This contradicts the assumed finite global dissipation. The cases $K=0$ or $M=0$ were already settled in Step 3. Thus
\[
 \operatorname{ess\,liminf}_{t\downarrow0}\norm{w(t)}_2=0.
\]
This supplies a sequence of positive times tending to zero along which the norm tends to zero. It does not by itself give a strong initial limit or propagate the zero value to later times: the energy comparison between different times was precisely the extra input in Step 4.

The equation is linear, but the energy inequality is quadratic. In particular,
\begin{align*}
 \norm{u_1-u_2}_2^2&=\norm{u_1}_2^2+\norm{u_2}_2^2-2(u_1,u_2),\\
 \norm{\nabla(u_1-u_2)}_2^2&=\norm{\nabla u_1}_2^2+\norm{\nabla u_2}_2^2-2(\nabla u_1,\nabla u_2).
\end{align*}
The separate energy inequalities for $u_1$ and $u_2$ do not directly control the cross terms in these identities. Adding them therefore does not establish an energy inequality with the initial energy of $u_1-u_2$. This does not assert that the difference necessarily fails such an inequality. Under the bounded-strip assumption the direct argument in Step 5 proves it independently.

Finally, no $L^\infty$ bound for the Leray projection is required. The spatial essential supremum of $b$ is used only in the product estimate \eqref{eq:lorentz-tensor}. The projection acts on the Fourier-truncated divergence of an $L^2$ tensor, where \eqref{eq:lorentz-cutoff-bound} is a direct $L^2$ estimate. In particular there is no need to estimate $\Pp b$ or $\Pp\operatorname{div}F$ in $L^\infty$, an endpoint not supplied by the usual Calder\'on--Zygmund bounds.
}

\subsection{Weak spatial Serrin norms}
{
For the spatial weak norm in \eqref{eq:weaklorentzdef}, Chebyshev's inequality gives $\norm{f}_{L^{q,\infty}}\le\norm{f}_q$. The converse is false: on $\R^3$ the scalar function $f(x)=|x|^{-1}\mathbf1_{\{|x|<1\}}$ has distribution function $(4\pi/3)\min\{1,\lambda^{-3}\}$ for $\lambda>0$. Its weak $L^3$ quasinorm is $(4\pi/3)^{1/3}$, whereas $\int_{|x|<1}|x|^{-3}\,dx=4\pi\int_0^1 r^{-1}\,dr=\infty$. This example illustrates only the function space, not an admissible solenoidal drift. In the following proposition the mixed condition means that $t\mapsto\norm{b(t)}_{L^{q,\infty}}$ lies in $L^p(0,T)$, with the essential supremum if $p=\infty$; this scalar function is measurable by Tonelli and the supremum over rational positive levels in \eqref{eq:weaklorentzdef}.
}

\begin{proposition}[Weak spatial Serrin norms]\label{prop:spatiallorentz}
Put $X=H^1_\sigma(\Omega)$. Let $3\le q<\infty$, $1\le p\le\infty$, $2/p+3/q\le1$, and let $b$ be a jointly measurable solenoidal drift with $\|b(t)\|_{L^{q,\infty}}\in L^p(0,T)$ { (with the spatial quasinorm defined in \eqref{eq:weaklorentzdef}, and the ordinary $L^p$ norm in time)}. Every distributional energy solution of \eqref{eq:weak} has $\partial_tu\in L^2(0,T;X^*)$, a strongly continuous representative with the prescribed datum, and satisfies \eqref{eq:serrinenergy}. In particular, velocities are unique, without any a priori energy inequality or positive-strip boundedness. At $(p,q)=(\infty,3)$ a solution exists for every $u_0\in H$.
\end{proposition}
\begin{proof}
{
For a nonnegative measurable function $f$ (or the modulus of a field), define its decreasing rearrangement by
\[
 f^*(s)=\inf\{\lambda\ge0:\mu_f(\lambda)\le s\},\qquad s>0,
\]
where the infimum of the empty set is $+\infty$ and $f^*$ is zero beyond the volume on the torus. This is a decreasing function of the volume variable $s$, not a function of physical radius or time. It records the values of $f$ in decreasing order, with their distribution preserved. For example, if $f=A\mathbf1_E$ with $A>0$ and $|E|<\infty$, then $f^*(s)=A$ for $0<s<|E|$ and zero for $s>|E|$. More generally, right continuity of $\mu_f$ follows by continuity from below of the sets $\{f>\lambda+\varepsilon\}$ as $\varepsilon\downarrow0$. It follows from the inverse definition that $f^*(s)>\lambda$ exactly when $s<\mu_f(\lambda)$: if $\mu_f(\lambda)\le s$ then the infimum is at most $\lambda$, while if $s<\mu_f(\lambda)$, right continuity gives a positive increment $\varepsilon$ for which $s<\mu_f(\lambda+\varepsilon)$. Thus
\[
 |\{s>0:f^*(s)>\lambda\}|=\mu_f(\lambda),\qquad \lambda>0.
\]
This equality of distribution functions is called equimeasurability. By Tonelli and $a^2=2\int_0^a\lambda\,d\lambda$, it implies $\int_0^\infty f^*(s)^2\,ds=\norm f_2^2$. Also \eqref{eq:weaklorentzdef} gives $|b|^*(s)\le\norm b_{L^{q,\infty}}s^{-1/q}$: any level larger than the right-hand side has distribution measure at most $s$.

The endpoint product estimate is standard (see also \cite[(A.5)]{HQSZ}); we give a self-contained argument that includes the torus and the mixed norms. For $f=|u|$ write $\mu(\lambda)=\mu_f(\lambda)$. By Tonelli and equimeasurability,
\begin{align*}
 \int_0^\infty s^{-2/3} f^*(s)^2\,ds
 &=2\int_0^\infty \lambda\int_0^{\mu(\lambda)}s^{-2/3}\,ds\,d\lambda\\
 &=6\int_0^\infty\lambda\mu(\lambda)^{1/3}\,d\lambda\\
 &\le C\sum_{k\in\mathbb Z}2^{2k}\mu(2^k)^{1/3}.
\end{align*}
The factor $6$ comes from $2\cdot3$, since the inner integral equals $3\mu(\lambda)^{1/3}$. These identities initially hold for extended nonnegative integrals. The last bound follows by splitting the $\lambda$ integral over $[2^k,2^{k+1})$, using $\mu(\lambda)\le\mu(2^k)$ on each interval and integrating $\lambda$ there.

To estimate the sum, introduce $f_k=\min\{(f-2^{k-1})_+,2^{k-1}\}$. On $\{f>2^k\}$, $f_k=2^{k-1}$, so $\norm{f_k}_6^2\ge 2^{2(k-1)}\mu(2^k)^{1/3}$. Each $f_k$ belongs to $H^1$ by the Sobolev chain rule for Lipschitz compositions and $0\le f_k\le f$. The same chain rule gives $|\nabla f|\le|\nabla u|$ and
\[
 \nabla f_k=\mathbf1_{\{2^{k-1}<f<2^k\}}\nabla f\quad\text{a.e.}
\]
The weak gradient of a Sobolev scalar function vanishes almost everywhere on each of its level sets, so the endpoints of the active bands cause no additional term. Since the bands are disjoint, $\sum_k\norm{\nabla f_k}_2^2\le\norm{\nabla u}_2^2$. For fixed $f(x)>0$ only indices with $2^{k-1}<f(x)$ contribute, and summing the geometric series of $2^{2(k-1)}$ gives $\sum_k f_k(x)^2\le C f(x)^2$ (the sum is zero when $f(x)=0$). Apply the ordinary Sobolev inequality from the introduction to $f_k$ and sum, obtaining
\[
 \int_0^\infty s^{-2/3}f^*(s)^2\,ds\le C\sum_k\norm{f_k}_{H^1}^2\le C\norm u_{H^1}^2.
\]
The inhomogeneous norm is retained, in particular on the torus, where constants need not vanish.

For two nonnegative functions $a,c$, Tonelli applied to the two layer-cake integrals gives
\[
 \int_\Omega ac\,dx
 =\int_0^\infty\!\int_0^\infty|\{a>\lambda\}\cap\{c>\gamma\}|\,d\lambda\,d\gamma
 \le\int_0^\infty a^*(s)c^*(s)\,ds.
\]
Indeed each intersection has measure at most $\min\{\mu_a(\lambda),\mu_c(\gamma)\}$, which is exactly the intersection measure of the two rearranged superlevel intervals. Apply this inequality to $a=|b|^2$ and $c=f^2$, whose rearrangements are $(|b|^*)^2$ and $(f^*)^2$, respectively. With $\theta=3/q\in(0,1]$, it follows that
\begin{align*}
 \norm{|b||u|}_2^2&\le\norm b_{L^{q,\infty}}^2\int_0^\infty s^{-2/q} f^*(s)^2\,ds\\
 &\le C\norm b_{L^{q,\infty}}^2\norm u_2^{2(1-\theta)}\norm u_{H^1}^{2\theta}.
\end{align*}
For $0<\theta<1$ the last step uses
\[
 s^{-2/q}f^*(s)^2=(s^{-2/3}f^*(s)^2)^\theta(f^*(s)^2)^{1-\theta}
\]
and H\"older with exponents $1/\theta$ and $1/(1-\theta)$, followed by equimeasurability and the preceding Sobolev bound. At $\theta=1$ the Sobolev bound applies directly.

To integrate in time, write $B(t)=\norm{b(t)}_{L^{q,\infty}}$ and $U(t)=\norm{u(t)}_{H^1}$. The pointwise estimate gives $\norm{u\otimes b}_2\le C\norm{u}_{L^\infty_tH}^{1-\theta}B(t)U(t)^\theta$ (omit the first factor when $\theta=1$). The product belongs to $L^r(0,T)$ with $1/r=1/p+\theta/2$, by H\"older, since $U^\theta\in L^{2/\theta}$. For $p=\infty$ use the essential supremum of $B$ directly. At $q=3$, $\theta=1$ and the exponent condition forces $p=\infty$. In all cases $r\ge2$, and the finite time interval gives $L^r\subset L^2$. Thus $u\otimes b\in L^2_{t,x}$. Joint measurability suffices for the product in this separable space; no norm density of smooth functions in weak Lebesgue spaces is needed.
}
{
The product bound just proved permits us to write the distributional equation as an evolution in $X^*$. More precisely, for $z,\psi\in X$ define the real transport form, for almost every fixed $t$, by
\[
 c_t(z,\psi)=-\int_\Omega (z\otimes b(t)):\nabla\psi\,dx.
\]
The spatial estimate above and $\|z\|_2\le\|z\|_X$ show that
\[
 |c_t(z,\psi)|\le C B(t)\|z\|_X\|\psi\|_X.
\]
For a smooth solenoidal field $z$ with compact support on $\R^3$ (or a smooth periodic field on the torus),
\[
 c_t(z,z)=-\sum_{i,j}\int_\Omega z_i b_j\partial_j z_i\,dx
 =-\int_\Omega b(t)\cdot\nabla(|z|^2/2)\,dx=0.
\]
The last equality is exactly the distributional identity $\operatorname{div}b(t)=0$ tested against the smooth scalar function $|z|^2/2$. {
Compact support or periodicity makes this an admissible test for the distributional divergence of $b$.
} For general $z\in X$, take smooth solenoidal $z_j\to z$ in $X$ {by the density argument in Section~\ref{sec:prelim}}. At a fixed time with $B(t)<\infty$,
\begin{align*}
 |c_t(z_j,z_j)-c_t(z,z)|
 &\le |c_t(z_j-z,z_j)|+|c_t(z,z_j-z)|\\
 &\le CB(t)\|z_j-z\|_X(\|z_j\|_X+\|z\|_X)\longrightarrow0.
\end{align*}
We approximate the velocity, keeping the drift fixed: no density of smooth fields in weak $L^q$ is asserted. Thus $c_t(z,z)=0$ throughout $X$.

Since $u\otimes b\in L^2(0,T;L^2)$ and $\nabla u\in L^2(0,T;L^2)$, the right-hand side of
\[
 \langle u'(t),\psi\rangle=-\nu(\nabla u(t),\nabla\psi)-c_t(u(t),\psi)
\]
is in $L^2(0,T;X^*)$. Testing first against products of scalar time tests and smooth solenoidal fields, and then using their spatial density in $X$, identifies this expression with the distributional time derivative. Appendix~\ref{app:chain} therefore provides a representative in $C([0,T];H)$ and the Hilbert-triple chain rule. Integrating by parts in time in \eqref{eq:weak} with such product tests identifies $(u(0),\psi)=(u_0,\psi)$ for a dense set in $H$, hence $u(0)=u_0$. With the cancellation just proved, the chain rule gives \eqref{eq:serrinenergy} for every pair of times, including the endpoints.

To prove uniqueness, let $u_1,u_2$ solve the equation with the same prescribed drift and initial data $h_1,h_2\in H$. Their difference $w=u_1-u_2$ is in the same energy class and solves \eqref{eq:weak} with datum $h_1-h_2$, by linearity. Applying the preceding argument directly to $w$ gives
\[
 \|w(t)\|_2^2+2\nu\int_s^t\|\nabla w(r)\|_2^2\,dr
 =\|w(s)\|_2^2,\qquad 0\le s\le t\le T.
\]
In particular $\|u_1(t)-u_2(t)\|_2\le\|h_1-h_2\|_2$, so identical data give identical velocities. This does not rely on an energy inequality inherited from the individual solutions.

For pressure recovery use the {formula established in Section~\ref{sec:prelim}}, with $F=u\otimes b\in L^2_{t,x}$:
\[
 p=\sum_{i,j}R_iR_j F_{ij},\qquad -\Delta p=\sum_{i,j}\partial_i\partial_j F_{ij}.
\]
Plancherel gives $p\in L^2_{t,x}$, with zero spatial mean on the torus. By the multiplier identity $\Qq\operatorname{div}F=-\nabla p$, the vanishing projected residual implies the full equation: the time derivative and diffusion are solenoidal, and the remaining gradient part of the transport is cancelled by $\nabla p$. Equivalently, for arbitrary smooth vector tests add $-\int p\operatorname{div}\phi$ to the left-hand side of \eqref{eq:weak}; the initial term is unchanged. See also Section~\ref{sec:viscous} and Appendix~\ref{app:pressure}.

It remains to justify existence for arbitrary $u_0\in H$ at the spatial endpoint $(p,q)=(\infty,3)$. Set $K=\operatorname*{ess\,sup}_{0<t<T}\|b(t)\|_{L^{3,\infty}}$ and define
\[
 a_t(z,\psi)=\nu(\nabla z,\nabla\psi)+c_t(z,\psi),\qquad z,\psi\in X.
\]
The endpoint product bound yields
\[
 |a_t(z,\psi)|\le(\nu+CK)\|z\|_X\|\psi\|_X.
\]
For fixed $z,\psi$, the integrand in $c_t(z,\psi)$ is jointly measurable and its absolute spatial integral is bounded by $CK\|z\|_X\|\psi\|_X$ for almost every $t$. Fubini gives measurability of $t\mapsto a_t(z,\psi)$; strong Bochner measurability of $b$ in the nonseparable weak Lebesgue space is not required. We can modify the form on a null set of times. The cancellation above gives $a_t(z,z)=\nu\|\nabla z\|_2^2$ (and the transport form, not the entire form, is skew by real polarization). With the inhomogeneous norm $\|z\|_X^2=\|z\|_2^2+\|\nabla z\|_2^2$, we have, for every $\gamma>0$,
\[
 a_t(z,z)+\gamma\|z\|_2^2\ge\min\{\nu,\gamma\}\|z\|_X^2.
\]
The shift controls the $L^2$ part of the norm, which the gradient alone cannot control uniformly on $\R^3$ or on the torus when constant modes are retained.

The bounded measurable form theorem for a dense Hilbert triple $X\hookrightarrow H\hookrightarrow X^*$ asserts that these uniform boundedness, measurability and shifted coercivity conditions yield, for each $h\in H$ and $g\in L^2(0,T;X^*)$, a unique $u\in L^2(0,T;X)$ with $u'\in L^2(0,T;X^*)$, $u\in C([0,T];H)$, satisfying $u'+A(t)u=g$, $u(0)=h$, where $\langle A(t)z,\psi\rangle=a_t(z,\psi)$. The real setting follows by complexification of the forms and uniqueness (or by the real version of the argument). This is the $L^2(0,T;X^*)$ forcing case of \cite[Vol.~I, Ch.~III, (4.3)--(4.4), p.~235, Theorem~4.4, p.~243]{LM1972}; the continuity statement follows from Ch.~I, Theorem~3.1 and Proposition~2.1 of that volume. If one first uses a strictly coercive form, $y=e^{-\gamma t}u$ satisfies $y'+(A(t)+\gamma I)y=e^{-\gamma t}g$ with the same initial value, where $I$ denotes the embedding through $H$. Here take $g=0$ and $h=u_0$. Integration against time-dependent solenoidal tests gives \eqref{eq:weak}; the preceding pressure and energy arguments apply. No smallness condition on $K$ occurs: it affects only the form's upper bound, not the shifted coercivity constant. This proves the claimed existence at $(\infty,3)$.
}

\end{proof}
{
The two Lorentz results concern different endpoint extensions. Proposition~\ref{prop:lorentz} weakens the temporal $L^2$ norm while retaining the spatial $L^\infty$ norm. Its zero-trace rigidity argument uses the positive-time energy inequality to obtain a lower bound for the norm at earlier times; bounded positive strips are used in its uniqueness consequence for differences. In contrast, Proposition~\ref{prop:spatiallorentz} weakens the spatial $L^q$ norm for finite $q\ge3$ while retaining ordinary $L^p$ integrability in time with $2/p+3/q\le1$. The product estimate gives $u'\in L^2X^*$ and the energy equality directly, without assuming admissibility. The two endpoint conditions $L^{2,\infty}_tL^\infty_x$ and $L^\infty_tL^{3,\infty}_x$ should not be identified. We have neither proved that the temporal energy hypothesis is necessary nor classified spaces with both time and space norms weak.
}

\section{Strategy of the counterexample and the elementary stage}\label{sec:target}
\subsection{Overview of the construction}
{
The difficulty is to produce a nonzero solution whose initial trace is zero only in the weak topology. A family of unit $L^2$ fields concentrating on smaller and smaller regions can have precisely this behaviour. We therefore seek a controlled inviscid trajectory that transfers a field from one spatial scale to the next without losing its norm appreciably. A quantitative bound on the cost of each transfer is essential: it will allow us to concatenate infinitely many transfers while keeping the drift in the energy class, and then to construct the viscous solution by comparison with this trajectory.

\emph{The nonlocal interaction.} Throughout this overview repeated spatial indices are summed. For a smooth solenoidal field $a$, put $T_a=a\cdot\nabla$ and $K_a=\Pp T_a$ on the common smooth solenoidal class introduced in Section~\ref{sec:groups}. Suppose $B$ and $C$ have positively separated supports. On smooth fields, componentwise differentiation gives
\[
 T_BT_Cu=B_j(\partial_j C_k)\partial_k u+B_j C_k\partial_j\partial_k u=0,
\]
and the reverse composition vanishes for the same reason. However, the projection adds the pressure gradient: $K_a u=T_a u+\nabla p_a[u]$, where $p_a[u]=R_iR_j(a_ju_i)$. Thus applying $T_C$ to a pressure gradient generated by $B$ need not give zero. In fact, Section~\ref{sec:comm} derives the identity
\[
 D u:=[K_B,K_C]u=\Pp\{(\nabla^2p_C[u])B-(\nabla^2p_B[u])C\}.
\]
On $\R^3$, the Newtonian potential $N(x)=1/(4\pi|x|)$ represents the pressure Hessian on the remote support by integration against four derivatives of $N$. At separation $d$ between fixed-size supports, their magnitude is bounded by $C d^{-5}$; further spatial derivatives gain powers of $d^{-1}$. The bound $\|B\otimes u\|_1\le\|B\|_2\|u\|_2$ (and its counterpart for $C$), followed by multiplication by the fixed smooth profiles and the final projection, yields the smoothing estimate $\|D\|_{H\to H^m_\sigma}\le C_m d^{-5}$. Lemma~\ref{lem:smoothing} proves this bound and the skew-adjoint bounded extension of $D$; Section~\ref{sec:torus} handles the large-period torus. We do not assume that projected evolution preserves support.

\emph{Choice of spatial fields and transfer.} A profile here is a fixed spatial vector field. In Section~\ref{sec:target} we choose $V(x)=c_0\varphi(x)(0,-x_3,x_2)$, where $\varphi$ is a nonzero real radial smooth compactly supported function and $c_0$ normalizes $\|V\|_2=1$. The radial gradient is perpendicular to the axial swirl, so $V$ is solenoidal. The $L^2$-unitary dilation $S_\ell V(x)=\ell^{-3/2}V(x/\ell)$ preserves the norm by change of variables and shrinks the support by the factor $\ell$; this is a field dilation, not the parabolic drift scaling above. We take $B=S_{1/2}V$ and $C=V(\cdot-de_1)$, orthogonal in $H$ for sufficiently large $d$ (Figure~\ref{fig:transfer}). Their common quadratic tensor is $\int V\otimes V=\tfrac12\operatorname{diag}(0,1,1)$. By axial symmetry, the leading pressure Hessian at the remote centre is $q_d\operatorname{diag}(-2,1,1)$, with $q_d=3/(2\pi d^5)$. This acts as $q_d$ on the transverse components of these two fields. Since $p_C[B]=p_B[C]=0$ by disjointness, the full-space estimates in Lemma~\ref{lem:rotation} give
\[
 DB=-q_d C+O_H(d^{-6}),\qquad DC=q_d B+O_H(d^{-6}).
\]
For $Z(s)=\cos(q_ds)B+\sin(q_ds)C$, the defect $Z'+DZ$ is $O_H(d^{-6})$. The group $e^{-sD}$ is unitary on $H$, so Duhamel's formula bounds $\|e^{-sD}B-Z(s)\|_2$ by $Csd^{-6}$. At $s_d=\pi/(2q_d)$ the reference state is $C$ and the error is $O(d^{-1})$. This is an effective commutator time, not the duration of the physical transport. The estimate controls the entire field, including any component outside the reference plane; it does not assert invariance of $\operatorname{span}\{B,C\}$ (Figure~\ref{fig:rotation}).

\emph{Realization by allowed transports.} Our available equation is $z'+K_a z=0$ with one real prescribed solenoidal control $a$ at each time. The bracket $D$ is not itself supplied as such a control. Write $A=K_B$, $K=K_C$. With the unitary groups of Lemma~\ref{lem:groups}, we realize the desired orientation by the four-factor loop
\[
 \widetilde L(h)=e^{hK}e^{hA}e^{-hK}e^{-hA}.
\]
The rightmost operator acts first, so the chronological controls are $B,C,-B,-C$. Each pulse has duration $h$ and integral $h$ of its smooth scalar amplitude; one loop takes time $4h$ before the stage is normalized (Figure~\ref{fig:pulses}). {
Lemma~\ref{lem:loop} derives two bounds from an exact double-integral identity:
}
\begin{align*}
 \|\widetilde L(h)-e^{-h^2D}\|_{H\to H}&\le Ch^3d^{-5},\\
 \|\widetilde L(h)-I\|_{H\to H^m_\sigma}&\le C_mh^2d^{-5}.
\end{align*}
{The $H$ error accumulates by telescoping between unitary operators. The second bound controls the increase of the Sobolev norm at each cycle by the conserved $H$ norm, rather than by the Sobolev norm of the preceding state. Choosing $N_0h^2=s_d$ gives total error $O(h)$ and uniformly bounded Sobolev norms: $N_0h^3d^{-5}=O(h)$ and $N_0h^2d^{-5}=O(1)$. Section~\ref{sec:products} proves these estimates and controls the intermediate factors of the loop.}

\emph{Exact stages and the concentration cascade.} The rotation is approximate. Section~\ref{sec:stage} corrects its endpoint by a small forcing and then translates it to the origin, obtaining an exact connection from $S_{1/2}V$ to $V$. In normalized time $s\in[0,1]$ the residual has $L^1_sL^2_x$ norm at most $\epsilon$, with uniformly bounded Sobolev norms of the state; the drift and force vanish near the endpoints. Section~\ref{sec:torus} gives the uniform periodic version. Choose $\ell_n=2^{-n}$, $\delta_n=\ell_n^2 n^{-2}$, $t_n=\sum_{j\ge n}\delta_j$ and $I_n=[t_{n+1},t_n]$. The rescaled stages in Section~\ref{sec:cascade} match exactly at the nodes:
\[
 v(t_{n+1})=S_{\ell_{n+1}}V,\qquad v(t_n)=S_{\ell_n}V.
\]
They form a forced inviscid trajectory $v$ with drift $b$ and residual $f$. The unit-norm node states converge weakly to zero because their supports shrink (Figure~\ref{fig:cascade}); intermediate states need not have compact support. With stage accuracy of order $n^{-2}$, the estimates give
\begin{align*}
 \int_{I_n}\|\nabla v\|_2^2&\le C n^{-2}, & \int_{I_n}\|f\|_2&\le C n^{-2},\\
 \sup_{I_n}\|b\|_2&\le C\ell_n^{1/2}n^{14}, &
 \int_{I_n}\|\nabla b\|_2^2&\le C\ell_n n^{26}.
\end{align*}
The integral costs are summable and the drift's node-neighbourhood norm tends uniformly to zero as $n\to\infty$, yielding $b(0)=0$ strongly. The choices of drift and reference trajectory do not depend on viscosity. The node convergence alone is insufficient to identify the weak trace. For a smooth solenoidal test $\phi$, the derivative of $(v,\phi)$ is bounded by $\|\phi\|_\infty\|b\|_2\|\nabla v\|_2+\|f\|_2\|\phi\|_2$, which is integrable in time. Thus the pairing has a limit at zero, identified along the nodes, and density with the uniform $L^2$ bound gives $v(t)\rightharpoonup0$ at all times approaching zero. The initial boundary term in the weak equation tends to zero by the same pairing argument.

\emph{Viscous launches and the limit.} For a fixed $\nu>0$ we start homogeneous viscous solutions $U^{(m)}$ at $t_m>0$ with data $v(t_m)$, using the very same drift. Well-posedness is required only on positive closed intervals. Section~\ref{sec:viscous} proves the comparison bound \eqref{eq:comparison}, with
\[
 M_\nu(t)=2\int_0^t\|f(r)\|_2\,dr+
 \sqrt{\nu\int_0^t\|\nabla v(r)\|_2^2\,dr}\longrightarrow0.
\]
For $m>k$ the discrepancy of $U^{(m)}$ and $U^{(k)}$ at $t_k$ is at most $M_\nu(t_k)$; the energy identity for differences propagates it and bounds its gradient cost. This gives a Cauchy limit in $C([\tau,T];H)\cap L^2(\tau,T;X)$ for every $\tau>0$. The global energy bounds and comparison pass to the limit, giving $\|u_\nu(t)-v(t)\|_2\le M_\nu(t)$, hence zero weak trace and limiting norm one. Testing the limit on intervals starting at $t_m$ and sending $m\to\infty$ eliminates the initial boundary term. We never extend the individual launches by zero across their starting times. The resulting solution is nontrivial, but does not satisfy the global energy inequality with initial datum zero.

}
\begin{figure}[htbp]
 \centering
\begin{tikzpicture}[font=\normalfont\normalsize,>=Stealth, line cap=round]
  \definecolor{oseenblue}{RGB}{37,78,132}
  \draw[densely dashed,gray] (-.9,0)--(10.9,0);
  \draw[oseenblue,thick,fill=oseenblue!7] (1,0) circle (.58);
  \draw[oseenblue,thick,fill=oseenblue!7] (8.5,0) circle (1.16);
  \foreach \r in {.19,.38}{\draw[oseenblue,->] (1,\r) arc[start angle=90,end angle=-215,radius=\r];}
  \foreach \r in {.38,.76}{\draw[oseenblue,->] (8.5,\r) arc[start angle=90,end angle=-215,radius=\r];}
  \node[above=3pt] at (1,.62) {$B=S_{1/2}V$};
  \node[above=3pt] at (8.5,1.2) {$C=V(\cdot-de_1)$};
  \draw[<->] (1,-1.55)--node[fill=white,inner sep=3pt] {$d$} (8.5,-1.55);
  \draw[gray,densely dotted] (1,-.62)--(1,-1.65) (8.5,-1.2)--(8.5,-1.65);
  \draw[oseenblue,dashed,->] (1.62,.35) to[bend left=22] node[above] {Pressure coupling} (7.4,.42);
  \draw[oseenblue,dashed,->] (7.36,-.38) to[bend left=11] (1.62,-.3);
  \node[align=center,fill=white,inner sep=2pt] at (4.75,-1.02) {$\|B\|_2=\|C\|_2=1$};
  \node[align=center] at (4.75,-2.16) {Disjoint supports; nonlocal interaction};
\end{tikzpicture}
 \caption{Support envelopes of the two axial vortices, not particle paths. The dashed arrows indicate the nonlocal pressure coupling. $B=S_{1/2}V$ and $C=V(\cdot-de_1)$ have disjoint supports and unit $L^2$ norms. The pressure commutator nearly transfers $B$ to $C$; a small correction and a translation then recover $V$ at the origin. No exact support property is asserted for intermediate evolved states.}
 \label{fig:transfer}
\end{figure}

\subsection{Profiles and the finite-stage target}
{
Let $\varphi\in C_c^\infty(\R^3)$ be a nonzero real function satisfying $\varphi(Rx)=\varphi(x)$ for every orthogonal matrix $R$. Write $W(x)=(0,-x_3,x_2)$ and set
\[
 c_0=\left(\int_{\R^3}\varphi(x)^2(x_2^2+x_3^2)\,dx\right)^{-1/2},
 \qquad V=c_0\varphi W.
\]
The integral is finite by compact support and is strictly positive: the open set where $\varphi\ne0$ contains points outside the $x_1$-axis, where $|W|>0$. Thus $c_0>0$ and $\|V\|_2=1$. We have $\operatorname{div}W=0$. For $x\ne0$, radiality makes $\nabla\varphi(x)$ parallel to $x$, and $x\cdot W(x)=0$. At zero the product $\nabla\varphi\cdot W$ vanishes because $W(0)=0$. The product rule therefore gives
\[
 \operatorname{div}V=c_0(\nabla\varphi\cdot W+\varphi\operatorname{div}W)=0.
\]
Define the matrix of quadratic integrals $M=\int_{\R^3}V\otimes V\,dx$. Its first row and column vanish because $V_1=0$. Reflection in $x_2$ changes the sign of $V_2V_3=-c_0^2\varphi^2x_2x_3$ and preserves the integration measure, so $M_{23}=M_{32}=0$. Interchanging $x_2$ and $x_3$ gives $M_{22}=M_{33}$, and their sum is $\|V\|_2^2=1$. Hence
\[
 M=\tfrac12\operatorname{diag}(0,1,1).
\]
For $\ell>0$ define the dilation $S_\ell$ on $L^2(\R^3;\R^3)$ by $S_\ell z(x)=\ell^{-3/2}z(x/\ell)$. Changing variables $x=\ell y$ gives $\|S_\ell z\|_2=\|z\|_2$ and $\int(S_\ell z)\otimes(S_\ell z)=\int z\otimes z$. Its inverse is $S_{1/\ell}$, and $\operatorname{div}(S_\ell z)=\ell^{-5/2}(\operatorname{div}z)(\cdot/\ell)$ in distributions. Translations preserve these same properties by translation invariance of Lebesgue measure and differentiation. Set
\[
 B=S_{1/2}V,\qquad C=V(\cdot-de_1).
\]
Choose $R_0>0$ with $\operatorname{supp}V\subset B(0,R_0)$. Then $\operatorname{supp}B\subset B(0,R_0/2)$ and $\operatorname{supp}C\subset B(de_1,R_0)$; their distance is at least $d-3R_0/2$, which is at least $d/2$ for $d\ge3R_0$. On a torus of period $L$ large compared with $d+R_0$, take a common coordinate cell containing both closed support balls in its interior and periodically extend the two compact fields. Their integrals over that cell and their derivative norms are unchanged; their periodic supports remain disjoint. Both fields take values in the plane perpendicular to $e_1$ at every point. Their identical matrix $M$ and transverse polarization will give the same leading coupling coefficient in Section~\ref{sec:rotation}.

The elementary stage connects $S_{1/2}V$ to $V$ exactly while permitting a solenoidal residual $F_\epsilon$ of size at most $\epsilon$ in $L^1_sL^2_x$. It first transfers the smaller profile to a translated unit-scale profile, corrects the small transfer error, and translates that profile back to the origin. At spatial scale $\ell_n=2^{-n}$, the left endpoint is $S_{\ell_n}S_{1/2}V=S_{\ell_{n+1}}V$, exactly the right endpoint of the preceding, smaller-scale stage. The uniform $H^1$ bound controls the integrated gradient cost after scaling; the polynomial drift cost is offset by the spatial and temporal factors computed in Section~\ref{sec:cascade}.
}
\begin{proposition}[Elementary stage]\label{prop:stage}
For every $0<\epsilon\le\epsilon_0$, there exist smooth solenoidal fields $U_\epsilon,a_\epsilon,F_\epsilon$ on $[0,1]\times\R^3$ such that
\[
 U_\epsilon(0)=S_{1/2}V,\quad U_\epsilon(1)=V,\quad
 \partial_s U_\epsilon+\Pp(a_\epsilon\cdot\nabla U_\epsilon)=F_\epsilon.
\]
For every fixed integer $m\ge0$,
\[
 \sup_s\norm{U_\epsilon(s)}_{H^m}\le C_m,\qquad
 \sup_s\norm{a_\epsilon(s)}_{H^m}\le C_m\epsilon^{-6},
\]
while $\int_0^1\norm{F_\epsilon}_2\le\epsilon$ and $1-\epsilon\le\norm{U_\epsilon(s)}_2\le1$. {There exists $\eta_\epsilon>0$ such that $a_\epsilon=F_\epsilon=0$ on $[0,\eta_\epsilon]\cup[1-\eta_\epsilon,1]$ for all spatial points. The equation then makes $U_\epsilon$ constant on these time intervals.} The constants are independent of $\epsilon$.
\end{proposition}

The proof is given in Section~\ref{sec:stage}, after the pressure transfer has been constructed. The large-period version is explained in Section~\ref{sec:torus}.

\section{Projected transport groups}\label{sec:groups}
{
We use the Helmholtz--Leray projection defined in {Section~\ref{sec:prelim}}. On $\T_L^3=\R^3/(L\mathbb Z)^3$ use physical frequencies $\xi_k=2\pi k/L$ and Fourier coefficients $\widehat z(k)=L^{-3}\int_{\T_L^3}z(x)e^{-i\xi_k\cdot x}\,dx$. Plancherel reads $\|z\|_2^2=L^3\sum_k|\widehat z(k)|^2$. The same symbol $P(\xi)$ acts at every nonzero frequency and $P(0)=I$. On $\R^3$ we use the unitary Fourier transform with phase $e^{-ix\cdot\xi}$. We use derivative Sobolev norms $\|z\|_{H^m}^2=\sum_{|\beta|\le m}\|\partial^\beta z\|_2^2$. Their equivalence with the Fourier weight $(1+|\xi|^2)^m$ has constants depending only on $m$ and the dimension. The estimates below involve finitely many uniform coefficient bounds; when $a$ is one of the compact profiles, these bounds are independent of translations and of the period $L$ provided the supports fit in a cell. In component formulas, an index repeated within a monomial is summed from $1$ to $3$.

Write $\mathcal S=\bigcap_{m\ge0}H^m_\sigma$. Fourier truncation shows density of $\mathcal S$ in every $H^m_\sigma$: a field with bounded frequency support belongs to every Sobolev space and the cutoffs converge in each prescribed norm. Local Sobolev embedding gives smooth representatives of elements of $\mathcal S$. A strongly continuous unitary group on $H$ is a family of surjective linear isometries satisfying $E(0)=I$, $E(t+s)=E(t)E(s)$ for real $t,s$, with $t\mapsto E(t)z$ continuous in $H$ for every $z\in H$. For real $H$, this means an orthogonal group, equivalently a unitary group after complexification. We construct it directly in the following lemma.
}

\begin{lemma}\label{lem:groups}
Let $a$ be a real smooth solenoidal field, bounded together with all its derivatives. On $H$ there is a strongly continuous unitary group $E_a(t)$ which, on $\mathcal S=\bigcap_{m\ge0}H^m_\sigma$, solves $z'=K_a z$, where $K_a=\Pp(a\cdot\nabla)$. It preserves every $H^m_\sigma$, and
\[
 \norm{E_a(t)}_{H^m\to H^m}\le e^{C_m|t|}
\]
in the derivative Sobolev norm. The constants depend only on finitely many uniform bounds on derivatives of $a$. The class $\mathcal S$ is dense and invariant and the equation is differentiable there in every fixed Sobolev norm.
\end{lemma}
\begin{proof}
{
\emph{Step 1: bounded frequency approximations.} For $M>0$, let $J_M$ be the Fourier multiplier $\mathbf1_{\{\xi:|\xi|\le M\}}$, applied componentwise, with $\xi=\xi_k$ on the torus. It is an orthogonal projection on $H$, commutes with $\Pp$ and derivatives, and is a contraction in every derivative Sobolev norm. Plancherel gives $\|\nabla J_M z\|_2\le M\|z\|_2$. In particular $L_M=J_MK_aJ_M$ is a bounded operator on $H$, since
\[
 \|L_M z\|_2\le\|a\cdot\nabla J_M z\|_2\le M\|a\|_\infty\|z\|_2.
\]
For $v,w\in H^1_\sigma$, integration by parts gives $(K_av,w)=-(v,K_aw)$: orthogonality of $\Pp$ removes it against a solenoidal test field, and $\operatorname{div}a=0$. This computation follows first for compactly supported smooth solenoidal fields or smooth periodic fields and then by the $H^1$ density proved in {Section~\ref{sec:prelim}}, using boundedness of $a$. Consequently, for $z,w\in H$,
\[
 (L_Mz,w)=(K_aJ_Mz,J_Mw)=-(J_Mz,K_aJ_Mw)=-(z,L_Mw).
\]
Thus $L_M^*=-L_M$. The series $e^{tL_M}=\sum_{j=0}^\infty t^jL_M^j/j!$ converges in operator norm, is differentiable with derivative $L_M e^{tL_M}$, and has inverse $e^{-tL_M}$ by multiplication of the absolutely convergent series. The corresponding evolution satisfies
\[
 \frac{d}{dt}\|e^{tL_M}z\|_2^2=2(L_Me^{tL_M}z,e^{tL_M}z)=0.
\]
Here and below the scalar products are real (or their real parts are taken after complexification). Thus $e^{tL_M}$ is unitary. On a fixed torus the band-limited range has finite dimension, since there are finitely many lattice frequencies $|\xi_k|\le M$. On $\R^3$ it is infinite-dimensional: choose infinitely many disjoint measurable subsets of positive measure inside the frequency ball and away from the axis of a fixed vector $e$; use on each subset a square-integrable polarization perpendicular to $\xi$, for instance $P(\xi)e$, with conjugate-symmetric reflected subsets to obtain real fields. These fields are nonzero and orthogonal. In both domains the problem is an ordinary differential equation in the Hilbert space $H$ with bounded linear coefficient.

For $z_0\in\mathcal S$ put $z_M(t)=e^{tL_M}J_Mz_0$. Since $(I-J_M)L_M=0$, differentiation gives $(I-J_M)z_M(t)=0$ for all $t$, from its zero initial value. Band limitation then yields differentiability in every $H^m$ (on that range each $H^m$ norm is bounded by a constant depending on $M,m$ times the $H$ norm).

\emph{Step 2: uniform derivative estimates.} For a multi-index $\beta$, the product differentiation formula is
\[
 \partial^\beta(a\cdot\nabla z_M)=
 a\cdot\nabla\partial^\beta z_M+
 \sum_{0<\gamma\le\beta}\binom{\beta}{\gamma}
 (\partial^\gamma a)\cdot\nabla\partial^{\beta-\gamma}z_M.
\]
The notation $\gamma\le\beta$ means componentwise inequality, and $\binom\beta\gamma=\prod_{i=1}^3\binom{\beta_i}{\gamma_i}$. Testing the differentiated equation by $\partial^\beta z_M$ removes $J_M$ and $\Pp$ because that field belongs to both ranges. The first term contributes $\tfrac12\int a\cdot\nabla|\partial^\beta z_M|^2=0$ by the same integration by parts. Hence
\[
 \tfrac12\frac{d}{dt}\|\partial^\beta z_M\|_2^2
 =\sum_{0<\gamma\le\beta}\binom{\beta}{\gamma}
 ((\partial^\gamma a)\cdot\nabla\partial^{\beta-\gamma}z_M,\partial^\beta z_M).
\]
If $|\beta|\le m$ and $|\gamma|\ge1$, the derivative on $z_M$ has order $|\beta-\gamma|+1\le m$. Each term in absolute value is bounded by $C_m\|\partial^\gamma a\|_\infty\|z_M\|_{H^m}^2$. Summing the finitely many terms and applying Gronwall to the absolute differential inequality in both time directions gives
\begin{equation}\label{eq:group-uniform}
 \|z_M(t)\|_{H^m}\le e^{C_m|t|}\|J_Mz_0\|_{H^m}
 \le e^{C_m|t|}\|z_0\|_{H^m}.
\end{equation}
For $m=0$ the sum is empty and the norm is conserved. The constants depend on the indicated derivative bounds of $a$, the dimension and $m$.

\emph{Step 3: convergence.} Since $J_Mz_M=z_M$, we may write
\[
 z_M'=K_a z_M+r_M,\qquad r_M=-(I-J_M)K_a z_M.
\]
For $g\in H^1$, Plancherel on $|\xi|>M$ gives $\|(I-J_M)g\|_2\le M^{-1}\|\nabla g\|_2$. Differentiating $a\cdot\nabla z_M$ once and using the contraction of $\Pp$ in $H^1$ yields
\[
 \|K_a z_M\|_{H^1}\le C(\|a\|_\infty+\|\nabla a\|_\infty)\|z_M\|_{H^2}.
\]
Therefore $\|r_M\|_2\le C M^{-1}\|z_M\|_{H^2}$. The difference $v=z_M-z_N$ satisfies $v'=K_av+r_M-r_N$; it is regular and solenoidal, so $\tfrac12(\|v\|_2^2)'=(r_M-r_N,v)$. For $\delta>0$ differentiate $(\|v\|_2^2+\delta^2)^{1/2}$ to bound the absolute derivative by $\|r_M\|_2+\|r_N\|_2$. Integrate between $0$ and $t$ in either time direction and let $\delta\downarrow0$. On $[-S,S]$ this proves
\[
 \sup_{|t|\le S}\|z_M(t)-z_N(t)\|_2
 \le\|(J_M-J_N)z_0\|_2+\int_{-S}^S(\|r_M\|_2+\|r_N\|_2)\,dr.
\]
By \eqref{eq:group-uniform} the integral tends to zero, and so does the initial difference by Plancherel. For $m>0$, Cauchy--Schwarz in Fourier variables gives $\|g\|_{H^m}\le C_m\|g\|_2^{1/2}\|g\|_{H^{2m}}^{1/2}$, using the derivative-norm equivalence above. The uniform higher-order bound therefore makes the same sequence Cauchy in $C([-S,S];H^m_\sigma)$ for every $m$. All these limits agree in $H$. Call the common limit $z$.

The product rule and $\Pp$ give $K_a:H^{m+1}_\sigma\to H^m_\sigma$ bounded for every $m$. Applying the cutoff estimate with the $H^m$ weight also gives $\|r_M\|_{H^m}\le C_m M^{-1}\|z_M\|_{H^{m+2}}$. Thus in
\[
 z_M(t)=J_Mz_0+\int_0^t(K_az_M(r)+r_M(r))\,dr
\]
every term converges in $H^m$, uniformly on bounded time intervals. We obtain the integral equation with $K_az$ and zero residual. The integrand is continuous in $H^m$ because $z$ is continuous in $H^{m+1}$. The fundamental theorem of calculus for Hilbert-valued integrals then gives $z\in C^1(\R;H^m)$ and $z'=K_a z$ there. The limits on different time intervals agree, and \eqref{eq:group-uniform} passes to $z$.

\emph{Step 4: the group and its extensions.} For two regular solutions with equal initial values their difference solves the homogeneous equation, and the skew-symmetry computation in Step 1 makes its squared norm constant and zero. Thus the solution is unique on $\mathcal S$. Define $E_a(t)z_0=z(t)$. Time translation of a solution and uniqueness show $E_a(t+s)=E_a(t)E_a(s)$, and $E_a(0)=I$. Norm conservation follows either from the limit of the truncated norms or directly by skew symmetry. The inverse is $E_a(-t)$. By density, each $E_a(t)$ extends uniquely as an isometry to $H$; the group law and inverse extend by continuity of bounded operators. For $z\in H$, approximate it by $z_j\in\mathcal S$ and use
\[
 \|E_a(t)z-E_a(s)z\|_2\le2\|z-z_j\|_2+\|E_a(t)z_j-E_a(s)z_j\|_2.
\]
This proves strong continuity. Similarly, \eqref{eq:group-uniform} extends $E_a(t)$ to a bounded operator on $H^m_\sigma$ by density, consistently with the $H$ extension. The approximation error is uniform on compact time intervals, so strong continuity in $H^m$ follows from that on $\mathcal S$. The inverse acts there as well, hence every $H^m_\sigma$ and their intersection are invariant. All constants in this construction follow from Plancherel with physical frequencies and coefficient derivative bounds, and are uniform in the period under those bounds.
}

\end{proof}
{
Write $e^{tK_a}=E_a(t)$. Lemma~\ref{lem:groups} provides the invariant dense space $\mathcal S$ on which all the operator differentiations below are valid. Once a resulting identity is bounded in $H$ on $\mathcal S$, approximation in $H$ extends it uniquely to $H$. For example, $e^{-tK_a}z_0$ solves $z_t+K_a z=0$ on $\mathcal S$ by the chain rule, and for $z_0\in H$ the same conclusion holds in distributions by approximation, testing against smooth fields and transferring the derivative to the test. The cutoffs and $\Pp$ preserve real fields by conjugate symmetry of Fourier transforms, and multiplication and differentiation with real $a$ do likewise. The exponential series and the strong limits therefore preserve reality.
}
\section{Pressure commutators of separated transports}\label{sec:comm}
We first work on $\R^3$. The purpose of the profile choice below is to make the nonlocal interaction transfer an entire velocity field rather than merely one of its components.

\subsection{The nonlocal commutator}
{
For $u\in\mathcal S$, define $p_a[u]=\sum_{i,j=1}^3R_iR_j(a_ju_i)$ using the Riesz transforms of {Section~\ref{sec:prelim}}. Their symbol is $i\xi_i/|\xi|$ at nonzero frequencies, with value zero at the constant periodic mode. For $F_{ij}=a_ju_i$, multiplication of the symbol by $|\xi|^2$ gives $-\xi_i\xi_j$, which is the symbol of $\partial_i\partial_j$. At the periodic zero mode both sides vanish. Thus
\[
 -\Delta p_a[u]=\sum_{i,j=1}^3\partial_i\partial_j(a_ju_i).
\]
Since $\operatorname{div}a=0$, the field $f=a\cdot\nabla u$ equals $\operatorname{div}F$. At nonzero frequency $\widehat{\Qq f}=\xi(\xi\cdot\widehat f)/|\xi|^2=-i\xi\widehat{p_a[u]}$. The periodic constant mode gives zero on both sides. It follows that $\Qq f=-\nabla p_a[u]$ and $K_a u=\Pp f=f+\nabla p_a[u]$.

Let $A=K_B$, $K=K_C$ and $D=[A,K]=AK-KA$ on $\mathcal S$. For every component, $B_jC_k$ and $B_j\partial_j C_k$ vanish: $C$ is identically zero in a neighbourhood of $\operatorname{supp}B$, by separation. The same holds with the roles reversed. In particular
\[
 (B\cdot\nabla)(C\cdot\nabla u_i)
 =\sum_{j,k}(B_j\partial_jC_k)\partial_ku_i+
 \sum_{j,k}B_jC_k\partial_j\partial_ku_i=0.
\]
Expanding the two compositions using the pressure representation gives
\[
 \begin{aligned}
 AKu&=\Pp\big((B\cdot\nabla)(C\cdot\nabla u)+(B\cdot\nabla)\nabla p_C[u]\big),\\
 KAu&=\Pp\big((C\cdot\nabla)(B\cdot\nabla u)+(C\cdot\nabla)\nabla p_B[u]\big).
 \end{aligned}
\]
The local terms vanish by the preceding calculation. Since the $i$th component of $(B\cdot\nabla)\nabla p$ is $\sum_j\partial_i\partial_jp\,B_j$, subtraction gives
\begin{equation}\label{eq:D}
 D u=\Pp\{(\nabla^2 p_C[u]) B-(\nabla^2p_B[u])C\}.
\end{equation}
}
\begin{lemma}[Smoothing across separated supports]\label{lem:smoothing}
For $B,C$ as above, the commutator on the invariant smooth class extends to a bounded skew-adjoint operator $D$ on $H$. For every integer $m\ge0$ it satisfies $\norm{D}_{L^2\to H^m}\le C_m d^{-5}$. The compositions $AD,KD$ and the extensions of $DA,DK$ are bounded on $H$ by $C d^{-5}$.
\end{lemma}
\begin{proof}
{
On $\R^3$, $N(x)=1/(4\pi|x|)$ satisfies $-\Delta N=\delta_0$. The pressure formula gives $p_B[u]=\sum_{i,j}\partial_i\partial_jN*(B_j u_i)$ as a distribution, by the Fourier symbol. On a neighbourhood of $\operatorname{supp}C$ the compact support of $B$ stays at distance at least $c d$ for some fixed $c>0$ (after increasing the lower bound on $d$). The convolution there is the ordinary integral of the smooth kernel $\partial_i\partial_jN(x-y)$ against $B_j(y)u_i(y)$. Its derivatives can be computed under the integral: on this separated set they are uniformly bounded, and $B_ju_i\in L^1$ by Cauchy--Schwarz. In particular,
\[
 \partial_k\partial_l p_B[u](x)=\sum_{i,j}\int_{\R^3}
 \partial_k\partial_l\partial_i\partial_jN(x-y) B_j(y)u_i(y)\,dy.
\]
For a multi-index $\alpha$, differentiating the homogeneity identity $N(\lambda x)=\lambda^{-1}N(x)$ gives $\partial^\alpha N(\lambda x)=\lambda^{-1-|\alpha|}\partial^\alpha N(x)$. The derivatives are smooth and bounded on the unit sphere; hence $|\partial^\alpha N(x-y)|\le C_\alpha|x-y|^{-1-|\alpha|}$. For $|\alpha|=4+r$ this is at most $C_r d^{-5-r}$ on the separated supports. With $\int|B_j u_i|\le\|B_j\|_2\|u_i\|_2\le\|u\|_2$, we obtain
\[
 \sup_{x\in\operatorname{supp}C}|\partial^\gamma\nabla^2p_B[u](x)|\le C_\gamma d^{-5-|\gamma|}\|u\|_2.
\]
Interchanging $B,C$ gives the corresponding bound for $p_C[u]$ on $\operatorname{supp}B$. For $|\beta|\le m$ the product rule yields
\[
 \partial^\beta[(\nabla^2p_B[u])C]=
 \sum_{\gamma\le\beta}\binom\beta\gamma
 (\partial^\gamma\nabla^2p_B[u])\partial^{\beta-\gamma}C.
\]
Each term has $L^2$ norm at most $C_m d^{-5-|\gamma|}\|u\|_2\|\partial^{\beta-\gamma}C\|_2$, since the latter derivative is supported in $\operatorname{supp}C$. The derivative norms of $C$ are those of $V$ and those of $B$ are fixed. Sum over $\gamma,\beta$, use $d\ge1$, and apply the contraction of $\Pp$ in derivative Sobolev norms to \eqref{eq:D}. By density of $\mathcal S$ this proves the unique bounded extension
\begin{equation}\label{eq:smooth}
 \norm{D}_{L^2_\sigma\to H^m_\sigma}\le C_m d^{-5}.
\end{equation}
The extensions for different $m$ agree in $H$ by the continuous inclusion. In particular $D$ maps $H$ into $\mathcal S$.

For $u,v\in\mathcal S$, skew symmetry of $A$ and $K$ gives
\[
 (Du,v)=-(Ku,Av)+(Au,Kv)=(u,KAv-AKv)=-(u,Dv).
\]
Since $D$ is bounded on $H$, this identity extends to all $u,v\in H$; the definition of the Hilbert adjoint gives $D^*=-D$. Its exponential $e^{sD}$, defined by the norm-convergent series, is thus unitary as in Lemma~\ref{lem:groups}.

By \eqref{eq:smooth} at $m=1$,
\[
 \|ADu\|_2\le\|B\|_\infty\|\nabla Du\|_2\le C d^{-5}\|u\|_2,
\]
and the same holds for $KD$. To estimate the reversed compositions, for $u,v\in\mathcal S$ compute $(ADu,v)=-(Du,Av)=(u,DAv)$. Thus on $\mathcal S$, $DA$ coincides with the adjoint of the bounded operator $AD$ on $H$. Its extension is $(AD)^*$ and has the same operator norm as $AD$. Likewise $DK$ extends as $(KD)^*$. We have proved
\begin{equation}\label{eq:comm-compositions}
 \|AD\|_{H\to H}+\|KD\|_{H\to H}+\|DA\|_{H\to H}+\|DK\|_{H\to H}\le C d^{-5},
\end{equation}
where the last two norms refer to these bounded extensions.
}
\end{proof}

{
Spatial separation bounds the pressure kernel on the interacting supports. The final Helmholtz projection then controls the result in the whole Sobolev space.
}

\section{Multipolar transfer of localized profiles}\label{sec:rotation}
{
The bound \eqref{eq:smooth} quantifies the size of the interaction, but the transfer also depends on its direction. We compute $DB$ and $DC$ to show that their leading terms are respectively scalar multiples of $-C$ and $B$, with a controlled error in $H$.
}
\begin{lemma}[Transfer between the two profiles]\label{lem:rotation}
There exists $s_d\asymp d^5$ such that
\[
 \norm{e^{-s_dD}B-C}_2\le C/d.
\]
\end{lemma}
\begin{proof}
{
\emph{The leading pressure.} For either self-interaction, the zeroth moment of the compact quadratic tensor is $M=\operatorname{diag}(0,1,1)/2$. Accordingly the leading term of the pressure far from the centre of the profile is
\[
 P_*(x)=\sum_{i,j}M_{ij}\partial_i\partial_j N(x)
 =\tfrac12(\partial_{22}+\partial_{33})N(x)=-\tfrac12\partial_{11}N(x),\quad x\ne0,
\]
where the last equality uses $\Delta N=0$ away from zero. Differentiating $N$ twice gives
\[
 \partial_i\partial_jN(x)=\frac{3x_ix_j-\delta_{ij}|x|^2}{4\pi|x|^5},
 \qquad P_*(x)=\frac{-2x_1^2+x_2^2+x_3^2}{8\pi|x|^5}.
\]
To justify the approximation for the Hessian, let $x=de_1+z\in\operatorname{supp}C$; thus $|z|\le R_0$. For $y\in\operatorname{supp}B$, $|y|\le R_0/2$. Inserting $M_{ij}=\int B_i B_j$ into the formula for $\nabla^2P_*(de_1)$ yields
\[
\begin{split}
 &\nabla^2p_B[B](de_1+z)-\nabla^2P_*(de_1)\\
 &\quad=\sum_{i,j}\int\big[\nabla^2\partial_{ij}N(de_1+z-y)
             -\nabla^2\partial_{ij}N(de_1)\big]B_i(y)B_j(y)\,dy.
\end{split}
\]
For $G=\nabla^2\partial_{ij}N$ the difference in brackets is $\int_0^1 (\nabla G)(de_1+\theta(z-y))[z-y]\,d\theta$. Along this segment the distance to the origin is at least $d-3R_0/2\ge d/2$. By the homogeneity estimate in Lemma~\ref{lem:smoothing}, the fifth derivatives have magnitude at most $Cd^{-6}$ there, and $|z-y|\le3R_0/2$. Also $\int |B_i B_j|\le\|B_i\|_2\|B_j\|_2\le1$. Summing gives a uniform Hessian error $Cd^{-6}$. For the reverse interaction write $x\in\operatorname{supp}B$ and $y=de_1+\eta$ with $\eta\in\operatorname{supp}V$. The kernel argument is $-de_1+x-\eta$; expand about $-de_1$ with $|x-\eta|\le3R_0/2$, use $\int V_iV_j=M_{ij}$ and $\int|V_i V_j|\le1$. This gives the same error on $\operatorname{supp}B$ for $\nabla^2p_C[C](x)-\nabla^2P_*(-de_1)$.

\emph{The Hessian on the axis.} On the positive axis $P_*(re_1)=-1/(4\pi r^3)$ for $r>0$. Twice differentiating in $r$ yields $\partial_{11}P_*(de_1)=-3/(\pi d^5)$. The explicit expression for $P_*$ is even separately in $x_2,x_3$, so the mixed second derivatives vanish when both are zero. Indeed $\partial_2P_*(x_1,0,x_3)=0$ for all $x_1,x_3$, and differentiating tangentially gives $\partial_{12}P_*=\partial_{32}P_*=0$ there; reflection in $x_3$ similarly gives $\partial_{13}P_*=0$ on the axis. Interchanging $x_2,x_3$ proves equality of the transverse diagonal entries. The trace of the Hessian is zero because $P_*=-\partial_{11}N/2$ is harmonic off the origin. Therefore the two transverse diagonal entries equal $-\partial_{11}P_*/2=3/(2\pi d^5)$. Finally $P_*(-x)=P_*(x)$ gives the same Hessian on the negative axis. Hence
\[
 \nabla^2P_*(\pm de_1)=q_d\operatorname{diag}(-2,1,1),\qquad q_d=\frac3{2\pi d^5}.
\]
\emph{Action on the profiles.} By their definition both $B$ and $C$ have zero first component. Their solenoidality gives $\Pp B=B$, $\Pp C=C$. Moreover, $C_jB_i=B_jC_i=0$ pointwise, so $p_C[B]=p_B[C]=0$ by the defining Riesz formula. Equation~\eqref{eq:D} gives $DB=-\Pp[(\nabla^2p_B[B])C]$ and $DC=\Pp[(\nabla^2p_C[C])B]$. Since the diagonal matrix above acts as $q_d I$ on transverse vectors, we conclude that
\begin{equation}\label{eq:rot}
 DB=-q_d C+r_1,\qquad DC=q_d B+r_2,\qquad \norm{r_1}_2+\norm{r_2}_2\le Cd^{-6}.
\end{equation}
For clarity, the two errors are
\[
 \begin{aligned}
 r_1&=-\Pp[(\nabla^2p_B[B]-q_d\operatorname{diag}(-2,1,1))C],\\
 r_2&=\Pp[(\nabla^2p_C[C]-q_d\operatorname{diag}(-2,1,1))B].
 \end{aligned}
\] The first norm is bounded by the supremum of the Hessian error on $\operatorname{supp}C$ times $\|C\|_2=1$, since $\Pp$ is contractive; the same reasoning uses $\operatorname{supp}B$ for $r_2$.

\emph{Independent scalar sign check.} Put $f_B=(B\cdot\nabla)B$, $f_C=(C\cdot\nabla)C$. Separation gives $KB=AC=0$ and $(f_B,f_C)=0$. Using skew symmetry of $K$ and $AB=\Pp f_B$, $KC=\Pp f_C$, we obtain
\[
 (DB,C)=(-KAB,C)=(AB,KC)=(\Pp f_B,\Pp f_C).
\]
As $\Pp$ is an orthogonal projection, $(\Pp f_B,\Pp f_C)=(f_B,f_C)-(\Qq f_B,f_C)=-(\Qq f_B,f_C)$. With $\Qq f_B=-\nabla p_B[B]$, integration by parts against the compact field $C$ gives
\[
 \begin{aligned}
 (DB,C)&=\int\sum_{i,j}\partial_i p_B[B] C_j\partial_j C_i\,dx\\
 &=-\int\sum_{i,j}\partial_i\partial_j p_B[B] C_i C_j\,dx,
 \end{aligned}
\]
where the term containing $\operatorname{div}C$ vanishes. The error in replacing the Hessian by $\nabla^2P_*(de_1)$ is $O(d^{-6})$, using $\int |C|^2=1$. The leading contraction is $-(M:\nabla^2)P_*(de_1)=-(M:\nabla^2)^2N(de_1)$. On harmonic functions $M:\nabla^2=-\partial_{11}/2$; derivatives of $N$ are harmonic away from the origin. Hence this contraction is $-\partial_{1111}N(de_1)/4$. Differentiating $N(re_1)=1/(4\pi r)$ four times at $r=d>0$ gives $\partial_{1111}N(de_1)=24/(4\pi d^5)$. The contraction is therefore $-q_d$, in agreement with \eqref{eq:rot}.

\emph{Transfer by variation of constants.} The profiles are orthonormal by separation and normalization. Define $Z(s)=\cos(q_ds)B+\sin(q_ds)C$. Differentiation and \eqref{eq:rot} give
\[
 Z'(s)+DZ(s)=\cos(q_ds)r_1+\sin(q_ds)r_2=:R(s),
 \qquad \|R(s)\|_2\le Cd^{-6}.
\]
The exact orbit $Y(s)=e^{-sD}B$ solves $Y'+DY=0$ and $Y(0)=Z(0)=B$. For $E=Y-Z$, we have $E'+DE=-R$, $E(0)=0$. Differentiate $e^{sD}E(s)$ to obtain $(e^{sD}E(s))'=-e^{sD}R(s)$, integrate, and multiply by $e^{-sD}$. This is the variation-of-constants (Duhamel) formula:
\[
 E(s)=-\int_0^s e^{-(s-r)D}R(r)\,dr,
 \qquad \|E(s)\|_2\le Csd^{-6}\quad(s\ge0),
\]
using the unitarity of $e^{-sD}$. At $s_d=\pi/(2q_d)=\pi^2d^5/3$, $Z(s_d)=C$, giving
\begin{equation}\label{eq:transfer}
 \norm{e^{-s_dD}B-C}_2\le Cd^{-1}.
\end{equation}
All these estimates are in the full Hilbert space $H$.
}

\end{proof}
{
The reference orbit lies in the orthonormal plane spanned by $B,C$, while the exact orbit is estimated in the ambient space. In particular the norm of the component of $Y(s)$ perpendicular to this plane is at most $Csd^{-6}$. The common moment tensor fixes the equal leading coefficients of the two interactions, and the transverse polarization ensures that the Hessian acts as a scalar on both profiles. Figure~\ref{fig:rotation} represents the reference orbit and the full-space error separately.
}
\begin{figure}[htbp]
 \centering
\begin{tikzpicture}[font=\normalfont\normalsize,>=Stealth,line cap=round]
  \definecolor{oseenblue}{RGB}{37,78,132}
  \begin{scope}[x=3.45cm,y=3.45cm]
    \draw[->] (-.1,0)--(1.24,0) node[right] {$B$};
    \draw[->] (0,-.1)--(0,1.23) node[above] {$C$};
    \draw[oseenblue,very thick,->] (1,0) arc[start angle=0,end angle=90,radius=1];
    \coordinate (z) at ({cos(38)},{sin(38)});
    \draw[oseenblue,->,thick] (0,0)--(z);
    \draw[densely dotted,gray] (z)--({cos(38)},0) (z)--(0,{sin(38)});
    \draw[->] (.19,0) arc[start angle=0,end angle=38,radius=.19];
    \node at (.38,.08) {$q_ds$};
    \fill[oseenblue] (1,0) circle (.85pt) (0,1) circle (.85pt);
    \node[below=4pt] at (1,0) {$s=0$};
    \node[left=5pt] at (0,1) {$s_d$};
    \node[above right=2pt] at (z) {$Z(s)$};
  \end{scope}
  \node[anchor=west,align=left,text width=6.9cm,text=blue,font=\small] at (4.9,2.1) {Reference orbit in the $B,C$ plane:\par\smallskip $Z(s)=\cos(q_ds)B+\sin(q_ds)C$\par\medskip Exact orbit in $H$:\par\smallskip $Y(s)=e^{-sD}B$\par $\|Y(s)-Z(s)\|_2\le Csd^{-6}$\par\medskip At $s_d=\pi/(2q_d)$:\par $Z(s_d)=C$, $\|Y(s_d)-C\|_2\le C/d$};
\end{tikzpicture}
 \caption{\protect{The quarter-circle depicts the reference orbit $Z(s)$, with its orthogonal coordinates along the unit vectors $B$ and $C$. The right panel estimates the exact orbit $Y(s)$ in the whole space $H$, including its component perpendicular to this plane.}}
 \label{fig:rotation}
\end{figure}

The exact radial scalar coupling and the leading coefficient of the fixed-time transfer error are given in Appendix~\ref{app:radial-num}; numerical illustrations appear in Figures~\ref{fig:num-pressure} and \ref{fig:num-effective}.

\section{Quantitative realization by group commutators}\label{sec:products}
{
Lemma~\ref{lem:rotation} provides a transfer generated by $D=[K_B,K_C]$. To implement it with a prescribed drift, the elementary evolutions available are $e^{\pm hA}$ and $e^{\pm hK}$, corresponding to signed pulses of $B$ and $C$. A product of these four evolutions can approximate the effective $D$-evolution. For bounded operators the group commutator formula in Childs and Wiebe \cite[Lemma 1, $k=1$]{CW} has leading term $h^2[A,K]$ in the exponent. Our transport generators act from $H^1_\sigma$ to $H$; the following integral argument works on their invariant smooth space and gives operator bounds in $H$ with constants uniform in the separation $d$. In addition to the approximation error, we require an estimate of the smoothing effect of each loop to control the cumulative Sobolev cost.
}
\begin{lemma}[A quantitative group loop]\label{lem:loop}
Put $L(h)=e^{hA}e^{hK}e^{-hA}e^{-hK}$. For $0<h\le1$,
\[
 \norm{L(h)-e^{h^2D}}_{2\to2}\le Ch^3d^{-5},\qquad
 \norm{L(h)-I}_{2\to H^m}\le C_mh^2d^{-5}.
\]
The same estimates hold with $A,K$ interchanged and $D$ replaced by $-D$.
\end{lemma}
\begin{proof}
{
\emph{Step 1: the double integral.} For a fixed $u\in\mathcal S$, all the following differentiations are justified in each Sobolev norm by Lemma~\ref{lem:groups} and the bounds of $A,K:H^{m+1}_\sigma\to H^m_\sigma$. First put $G(s)u=e^{(h-s)K}Ae^{sK}u$ for $0\le s\le h$. The product rule gives
\[
 G'(s)u=e^{(h-s)K}(AK-KA)e^{sK}u=e^{(h-s)K}De^{sK}u.
\]
Integration and the endpoint values $G(h)=Ae^{hK}$ and $G(0)=e^{hK}A$ on $\mathcal S$ yield
\[
 [A,e^{hK}]u=\int_0^h e^{(h-s)K}De^{sK}u\,ds.
\]
Next set $F(r)u=e^{(h-r)A}e^{hK}e^{rA}u$ for $0\le r\le h$. Its derivative is
\[
 F'(r)u=-e^{(h-r)A}[A,e^{hK}]e^{rA}u.
\]
Since $F(0)-F(h)=[e^{hA},e^{hK}]$, integration of $-F'$ followed by insertion of the first formula gives
\begin{equation}\label{eq:double}
 [e^{hA},e^{hK}]=\int_0^h\int_0^h e^{(h-r)A}e^{(h-s)K}D e^{sK}e^{rA}\,ds\,dr.
\end{equation}
The identity initially holds on $\mathcal S$. For any $u\in H$, the integrand applied to $u$ is jointly continuous in $(r,s)$ in $H$: each group acts strongly continuously with norm one, and $D$ is bounded, so the difference at two parameter pairs can be estimated by varying one factor at a time. The norm is at most $\|D\|\|u\|_2$. Its Bochner integral over the square defines a bounded linear operator on $H$, of norm at most $h^2\|D\|$. Both sides of \eqref{eq:double} are therefore bounded and the identity holds on $H$ by density.

\emph{Step 2: differences next to the commutator.} For $T=A$ or $K$, differentiating $e^{tT}D$ and $De^{tT}$ on $\mathcal S$ gives, after integration,
\[
 (e^{tT}-I)D=\int_0^t e^{rT}TD\,dr,\qquad
 D(e^{tT}-I)=\int_0^t DT e^{rT}\,dr.
\]
Here $TD,DT$ are the bounded operators of \eqref{eq:comm-compositions}; for negative $t$ use oriented integrals. These identities extend to $H$ by strong continuity and density. Unitarity gives all four estimates, for $T\in\{A,K\}$,
\begin{equation}\label{eq:group-diff}
 \|(e^{tT}-I)D\|_{H\to H}\le |t|\|TD\|_{H\to H},\qquad
 \|D(e^{tT}-I)\|_{H\to H}\le |t|\|DT\|_{H\to H}.
\end{equation}
In particular each bound is at most $C|t|d^{-5}$.

\emph{Step 3: operator approximation.} Right multiply \eqref{eq:double} by $e^{-hA}e^{-hK}$. The left side becomes $L(h)-I$ and the integrand is $E_1E_2 D E_3 E_4 E_5 E_6$, where
\[
\begin{aligned}
 E_1&=e^{(h-r)A},& E_2&=e^{(h-s)K},& E_3&=e^{sK},\\
 E_4&=e^{rA},& E_5&=e^{-hA},& E_6&=e^{-hK}.
\end{aligned}
\]
For $0\le r,s\le h$ subtract $D$ from the integrand by the following telescoping identity:
\[
\begin{aligned}
 E_1E_2DE_3E_4E_5E_6-D
 &=E_1(E_2-I)DE_3E_4E_5E_6\\
 &\quad +(E_1-I)DE_3E_4E_5E_6\\
 &\quad +D(E_3-I)E_4E_5E_6\\
 &\quad +D(E_4-I)E_5E_6\\
 &\quad +D(E_5-I)E_6+D(E_6-I).
\end{aligned}
\]
For instance, the first two differences replace the factor closest to $D$ on its left and then the remaining left factor. The next four replace the right factors in order starting at $D$. Expanding the differences verifies the cancellation of consecutive intermediate products. In each summand the difference adjacent to $D$ is estimated by \eqref{eq:group-diff} with a time of modulus at most $h$; the other factors are unitary in $H$. Thus each summand has operator norm at most $Chd^{-5}$. Integrating the resulting bound over the square of area $h^2$ proves
\[
 \norm{L(h)-I-h^2D}_{2\to2}\le Ch^3d^{-5}.
\]
The norm-convergent series of the bounded operator $D$ gives
\[
 \|e^{h^2D}-I-h^2D\|_{2\to2}
 \le\sum_{j\ge2}\frac{(h^2\|D\|)^j}{j!}
 \le\tfrac12 h^4\|D\|^2 e^{h^2\|D\|}\le C h^4d^{-10},
\]
by \eqref{eq:smooth} with $m=0$. For $h\le1$ and $d\ge1$, $h^4d^{-10}\le h^3d^{-5}$. The triangle inequality now yields
\begin{equation}\label{eq:loop}
 \norm{L(h)-e^{h^2D}}_{2\to2}\le Ch^3d^{-5}.
\end{equation}

\emph{Step 4: smoothing.} In the same integral for $L(h)-I$, let $u\in H$. By the unitary bounds for $E_3,\ldots,E_6$, the smoothing bound \eqref{eq:smooth} and Lemma~\ref{lem:groups} for $E_1,E_2$,
\[
 \begin{aligned}
 \|E_1E_2DE_3E_4E_5E_6u\|_{H^m}
 &\le e^{C_m(h-r)}e^{C_m(h-s)}\|DE_3E_4E_5E_6u\|_{H^m}\\
 &\le e^{2C_mh} C_m d^{-5}\|u\|_2.
 \end{aligned}
\]
The right product depends continuously on the parameters in $H$, and $D$ maps $H$ continuously to $H^m$. For a varying $v\in H^m$, the strong continuity and uniform bounds of the two left groups show joint continuity in $H^m$: for example $\|E(t)v-E(t_0)v_0\|_{H^m}\le C\|v-v_0\|_{H^m}+\|(E(t)-E(t_0))v_0\|_{H^m}$ on the compact time interval. Thus the integrand is Bochner integrable in $H^m$ for each $u$. Its integral in $H^m$ agrees with the integral in $H$ under the continuous inclusion, which commutes with integration. Integrate the displayed norm bound over $[0,h]^2$, using $h\le1$, to conclude
\begin{equation}\label{eq:sobloop}
 \norm{L(h)-I}_{L^2_\sigma\to H^m_\sigma}\le C_mh^2d^{-5}.
\end{equation}
For an input $u\in H^m_\sigma$, the same estimate bounds the difference in $H^m$ by $C_mh^2d^{-5}\|u\|_2\le C_mh^2d^{-5}\|u\|_{H^m}$. Interchanging $A,K$ throughout replaces $D$ by $-D$ and preserves the composition and smoothing bounds. This proves both estimates for the reversed loop.
}
\end{proof}

\subsection{Accumulating the rotation without losing regularity}

{
Write $A=K_B$, $K=K_C$ and $D=[A,K]$ as in Section~\ref{sec:products}. To implement the rotation $e^{-s_dD}$, we interchange the two generators and use
\[
 \widetilde L(h)=e^{hK}e^{hA}e^{-hK}e^{-hA}=L(h)^{-1}.
\]
The inverse identity follows by reversing the order of the four factors and changing their signs. Equations~\eqref{eq:loop} and \eqref{eq:sobloop}, with $A,K$ interchanged, bound respectively its distance from $e^{-h^2D}$ and the smoothing increment $\widetilde L(h)-I$.

Recall from Section~\ref{sec:rotation} that $s_d=\pi/(2q_d)$ is comparable to $d^5$. Given $0<h_0\le1$, choose
\[
 N_0=\lceil s_d/h_0^2\rceil,\qquad h=(s_d/N_0)^{1/2}.
\]
For $s_d/h_0^2\ge1$, the ceiling satisfies $s_d/h_0^2\le N_0\le2s_d/h_0^2$. Therefore $h_0/\sqrt2\le h\le h_0$ and $N_0h^2=s_d$ exactly. Put $E=e^{-h^2D}$. Both $E$ and $\widetilde L$ are unitary on $H$. The identity
\[
 \widetilde L^{N_0}-E^{N_0}=\sum_{k=0}^{N_0-1}\widetilde L^{N_0-1-k}(\widetilde L-E)E^k
\]
follows by cancellation of consecutive terms and does not require the factors to commute. Taking the $H$ operator norm and using \eqref{eq:loop} gives
\[
 \|\widetilde L^{N_0}-e^{-s_dD}\|_{2\to2}
 \le CN_0 h^3d^{-5}=Cs_d h d^{-5}\le C'h.
\]

We also need regularity of the entire path, not just accuracy of its final state. Lemma~\ref{lem:groups} bounds each group factor on $H^m$ by $e^{C_m h}$; multiplication over all $4N_0$ pulses would give $e^{4C_mN_0h}$. This estimate is too large for the polynomial costs required in Proposition~\ref{prop:stage}. Instead we use the smoothing increment:
\[
 \widetilde L^j-I=\sum_{k=0}^{j-1}(\widetilde L-I)\widetilde L^k.
\]
Each input $\widetilde L^k z$ has $H$ norm $\|z\|_2$, while \eqref{eq:sobloop} bounds the map $\widetilde L-I:H\to H^m$. Consequently for $z\in H^m_\sigma$ and $0\le j\le N_0$,
\[
 \|\widetilde L^jz-z\|_{H^m}\le C_m jh^2d^{-5}\|z\|_2
 \le C_m s_dd^{-5}\|z\|_2\le C_m'\|z\|_2.
\]
Adding $\|z\|_{H^m}$ bounds the full state. The same estimate for an inverse loop follows also from $L^{-1}-I=-(L-I)L^{-1}$ and unitarity of $L^{-1}$ on $H$. Within each cycle the state is obtained from its initial state by at most four factors with parameters of absolute value at most $h$. Lemma~\ref{lem:groups} therefore bounds its $H^m$ norm by $e^{4C_mh}(\|z\|_{H^m}+C_m'\|z\|_2)$, uniformly in the number of cycles. Starting with $B$ gives a bound independent of $d,h_0$ because $B$ is fixed. Products act chronologically from right to left; the signs of the controls in Figure~\ref{fig:pulses} use the equation $z_t+K_a z=0$.
}
\begin{figure}[htbp]
 \centering
\begin{tikzpicture}[font=\normalfont\normalsize,>=Stealth,line cap=round,x=2.85cm,y=1cm]
  \definecolor{oseenblue}{RGB}{37,78,132}
  \definecolor{oseenteal}{RGB}{25,108,108}
  \foreach \i/\lab in {0/0,1/h,2/2h,3/3h,4/4h}{
    \draw[gray!55,densely dotted] (\i,-1.55)--(\i,2.23);
    \node[above=2pt] at (\i,2.23) {$\lab$};
  }
  \draw[->] (-.06,1.25)--(4.18,1.25) node[right] {$t$};
  \draw[->] (-.06,-.10)--(4.18,-.10) node[right] {$t$};
  \node[left=4pt] at (0,1.25) {$B$};
  \node[left=4pt] at (0,-.10) {$C$};
  \draw[oseenblue,thick] (0,1.25) .. controls (.18,1.25) and (.20,2.05) .. (.5,2.05) .. controls (.8,2.05) and (.82,1.25) .. (1,1.25) -- (2,1.25) .. controls (2.18,1.25) and (2.20,.45) .. (2.5,.45) .. controls (2.8,.45) and (2.82,1.25) .. (3,1.25)--(4,1.25);
  \draw[oseenteal,thick] (0,-.10)--(1,-.10) .. controls (1.18,-.10) and (1.20,.70) .. (1.5,.70) .. controls (1.8,.70) and (1.82,-.10) .. (2,-.10)--(3,-.10) .. controls (3.18,-.10) and (3.20,-.9) .. (3.5,-.9) .. controls (3.8,-.9) and (3.82,-.10) .. (4,-.10);
  \foreach \x/\lab/\op in {.5/B/e^{-hA},1.5/C/e^{-hK},2.5/-B/e^{hA},3.5/-C/e^{hK}}{
    \node at (\x,-1.68) {$\lab$}; \node at (\x,-2.15) {$\op$};
  }
  \node at (2,-2.83) {$\widetilde L(h)=e^{hK}e^{hA}e^{-hK}e^{-hA}\approx e^{-h^2D}$};
  \node at (2,-3.42) {Execution time $4h$; effective commutator time $h^2$.};
\end{tikzpicture}
 \caption{Chronological order of the four controls. Pulse shapes are schematic; each positive pulse is normalized to time integral $h$, and each negative pulse to $-h$. The rightmost group factor acts first. The approximation has operator error $O(h^3d^{-5})$.}
 \label{fig:pulses}
\end{figure}

{
To realize each group factor by a smooth control, fix $\eta\in C_c^\infty(0,1)$, $\eta\ge0$, with $\int_0^1\eta=1$. On a pulse of duration $h$ starting at time $r_0$, take the control $\sigma\eta((r-r_0)/h)J$, where $J=B$ or $C$ and $\sigma=\pm1$. Set $\alpha(r)=\sigma h\int_0^{(r-r_0)/h}\eta(s)\,ds$. For a starting state $z_*$ the path $e^{-\alpha(r)K_J}z_*$ solves the projected transport equation by differentiation, since $\alpha'=\sigma\eta((r-r_0)/h)$. Here $|\alpha(r)|\le h$ and $\alpha(r_0+h)=\sigma h$, so the preceding intermediate Sobolev estimate still holds and the endpoint is exactly the desired group factor. The control vanishes in neighborhoods of both endpoints of the pulse, making the solution constant there and allowing smooth concatenation.
}

\section{A quantitative dilation stage}\label{sec:stage}
{
The rotation constructed in Section~\ref{sec:products} starts at the small profile $B=S_{1/2}V$ and ends at a state $W$ close to $C=V(\cdot-de_1)$. To reach the required final profile $V$, we first correct the difference $C-W$ by a short forced evolution with zero drift, and then move $C$ to the origin by a compact solenoidal drift. The latter is an exact inviscid evolution. Thus only the correction contributes to the residual $F$.

\begin{proof}[Proof of Proposition~\ref{prop:stage}]
Choose $d=D_0\epsilon^{-1}$ and $h_0=c_*\epsilon$, with $D_0$ large and $c_*$ small enough that the error from \eqref{eq:transfer} and the accumulated loop error is at most $\epsilon$. Since $s_d\asymp d^5$, the ceiling estimates give
\[
 N_0\asymp d^5h_0^{-2}\asymp\epsilon^{-7},\quad
 h\asymp h_0\asymp\epsilon,\quad 4N_0h\asymp\epsilon^{-6}.
\]
For $W=\widetilde L(h)^{N_0}B$, the triangle inequality with $e^{-s_dD}B$ gives $\|W-C\|_2\le\epsilon$. Unitarity gives $\|W\|_2=1$, and the accumulated Sobolev bound gives $\|W\|_{H^m}\le C_m$ for each fixed $m$.

In the next unit of execution time, with local coordinate $r\in[0,1]$, take a fixed smooth nondecreasing function $\theta$ equal to zero near $0$ and one near $1$, and put $U_{\rm raw}=(1-\theta)W+\theta C$. The drift is zero on this interval. Differentiating gives the solenoidal force $F_{\rm raw}=\theta'(C-W)$, so
\[
 \int_0^1\|F_{\rm raw}(r)\|_2\,dr
 =\|C-W\|_2\int_0^1\theta'(r)\,dr=\|C-W\|_2\le\epsilon.
\]
Since both endpoints have unit norm, expansion of the squared norm gives
\[
 \|(1-\theta)W+\theta C\|_2^2
 =1-\theta(1-\theta)\|W-C\|_2^2.
\]
This lies between $1-\epsilon^2/4$ and $1$, which implies the claimed norm bounds for $0<\epsilon\le1$. The triangle inequality in $H^m$ bounds the interpolant by $\max(\|W\|_{H^m},\|C\|_{H^m})$. The same fixed $\theta$ is used for every stage.

For the final translation use local execution time $r\in[0,d]$. Fix a smooth nondecreasing step $\vartheta$ equal to zero near $0$ and one near $1$, and set
\[
 c_d(r)=d(1-\vartheta(r/d))e_1,\quad
 c_d'=-\vartheta'(r/d)e_1,\quad c_d''=-d^{-1}\vartheta''(r/d)e_1.
\]
Choose a fixed compact smooth cutoff $\zeta$ equal to one on a neighborhood of $\operatorname{supp} V$. For a constant vector $\beta$ define
\[
 A_\beta(y)=\operatorname{curl}_y\bigl(\tfrac12\zeta(y)(\beta\times y)\bigr).
\]
This is linear in $\beta$, divergence-free by the identity $\operatorname{div}\operatorname{curl}=0$, and supported in the fixed support of $\zeta$. Where $\zeta=1$, the cutoff has zero derivative. For $\beta=(\beta_1,\beta_2,\beta_3)$ the vector $\beta\times y$ has components $\beta_2y_3-\beta_3y_2$, $\beta_3y_1-\beta_1y_3$, $\beta_1y_2-\beta_2y_1$. Taking the curl gives $(2\beta_1,2\beta_2,2\beta_3)$, so $A_\beta=\beta$ there. Take $a_{\rm raw}(r,x)=A_{c_d'(r)}(x-c_d(r))$ and $U_{\rm raw}(r,x)=V(x-c_d(r))$. On the support of $\nabla V(x-c_d(r))$ the drift equals $c_d'(r)$, so
\[
 \partial_rU_{\rm raw}=-c_d'\cdot\nabla U_{\rm raw},\qquad
 a_{\rm raw}\cdot\nabla U_{\rm raw}=c_d'\cdot\nabla U_{\rm raw}.
\]
The second field is solenoidal because its coefficient is spatially constant and $\operatorname{div}U_{\rm raw}=0$. The projection thus leaves it unchanged. The projected and full inviscid equations hold with $F_{\rm raw}=0$ and pressure zero on this part. Translations preserve all Sobolev norms of $V$.

Linearity and the fixed cutoff give $\|A_\beta\|_{H^m}+\|A_\beta\|_{C^m}\le C_m|\beta|$. In particular the translating control is uniformly bounded in these norms. Differentiation in time gives
\[
 \partial_ra_{\rm raw}=A_{c_d''}(\cdot-c_d)-c_d'\cdot\nabla A_{c_d'}(\cdot-c_d),
\]
whose $C^m$ norm is at most $C_m(|c_d''|+|c_d'|^2)\le C_m'$ for $d\ge1$. At each time the support lies in a fixed-radius ball centered at $c_d(r)$; the union of these balls is a fixed-width tube along the segment from $de_1$ to $0$. The instantaneous volume is therefore bounded independently of $d$.

The pulses, interpolation and translation have matching states at their interfaces. The controls and force vanish on neighborhoods of every interface, and the states are constant there. Hence the concatenation is smooth. Let $S=4N_0h+1+d\asymp\epsilon^{-6}$ denote its total execution time. For $s\in[0,1]$ set
\[
 U_\epsilon(s)=U_{\rm raw}(Ss),\quad
 a_\epsilon(s)=S a_{\rm raw}(Ss),\quad F_\epsilon(s)=S F_{\rm raw}(Ss).
\]
The chain rule gives the equation in Proposition~\ref{prop:stage}. Since the raw drift is uniformly bounded in $H^m$ on each pulse and on the translation, $\sup_s\|a_\epsilon(s)\|_{H^m}\le C_mS\le C_m'\epsilon^{-6}$. The state bound and norm bounds remain unchanged, and the change of variable $r=Ss$ gives $\int_0^1\|F_\epsilon\|_2\,ds=\int_0^S\|F_{\rm raw}\|_2\,dr\le\epsilon$. The initial and final states are exactly $S_{1/2}V$ and $V$; the fields $a_\epsilon,F_\epsilon$ vanish near both endpoints. These facts establish all the assertions of the proposition.
\end{proof}
}
{The residual is small in the projected inviscid equation, while both endpoint conditions hold exactly.} This distinction is essential for the later concatenation. The table distinguishes the physical execution time before normalization from the norms on the normalized unit interval.
\begin{center}
\begin{tabular}{ll}
\toprule
Parameter & Sufficient order\\
\midrule
Distance $d$ & $\epsilon^{-1}$\\
Pulse length $h$ (before normalization) & $\epsilon$\\
Number of loops $N_0$ & $\epsilon^{-7}$\\
Total time (before normalization) & $\epsilon^{-6}$\\
$\sup_s\norm{U_\epsilon(s)}_{H^m}$ & $1$\\
$\sup_s\norm{a_\epsilon(s)}_{H^m}$ (normalized) & $\epsilon^{-6}$\\
$\norm{F_\epsilon}_{L^1L^2}$ & $\epsilon$\\
\bottomrule
\end{tabular}
\end{center}
{
The table gives sufficient bounds for this particular realization.
}

Section~\ref{sec:numerical} distinguishes this forced reference stage from the homogeneous viscous pulse computations and illustrates the transfer before translation.

\section{Uniform stage estimates on large tori}\label{sec:torus}
{
For the periodic construction we repeat the transport and correction stages directly on a torus $\T_L^3$ of large period $L$. Only the compact input profiles and translating controls are periodically extended. The projection of a compact transport term is generally not compactly supported, since it includes derivatives of a Newtonian potential. Thus the intermediate states on $\R^3$ are not the states used on the torus. We now compare the separated-support pressure kernels, which is the step where the geometry affects the transfer estimate.

With the Fourier convention of Section~\ref{sec:groups}, the Fourier coefficients of $\delta_0$ are all $L^{-3}$, and the symbol of $-\Delta$ is $|2\pi k/L|^2$. Solving the coefficient equations at nonzero frequencies and prescribing zero mean gives the Green distribution
\[
 G_L(x)=L^{-3}\sum_{k\in\mathbb Z^3\setminus\{0\}}
 \frac{e^{2\pi i k\cdot x/L}}{|2\pi k/L|^2},\qquad
 -\Delta G_L=\delta_0-L^{-3}.
\]
The coefficients have polynomial growth, so the series defines a distribution when paired with smooth tests, whose coefficients decrease rapidly. This also verifies the Green formula used in Appendix~\ref{app:pressure}. Substitution into the series gives $G_L(x)=L^{-1}G_1(x/L)$. Write $N(x)=1/(4\pi|x|)$ and, in the coordinate ball of radius $1/2$ about the origin of the unit torus, set $R=G_1-N$. Because $-\Delta N=\delta_0$, one has $-\Delta R=-1$ in the ball. As $\Delta(|x|^2/6)=1$, the distribution $R-|x|^2/6$ is harmonic. \par To see its local smoothness, convolve it with a radial approximate identity of radius $\varepsilon$ on a slightly smaller ball. The result is a smooth harmonic function. On a further interior ball, convolution with any fixed smooth radial kernel of integral one supported in a sufficiently small ball leaves this harmonic function unchanged: write the convolution in polar coordinates and use the spherical mean-value identity at each radius. Letting $\varepsilon\downarrow0$ in distributions shows that the original harmonic distribution agrees there with its convolution with that fixed kernel, which is smooth. Exhaustion by interior balls proves the claim.

Homogeneity of $N$ now yields $G_L(x)=N(x)+L^{-1}R(x/L)$ locally. For any fixed nonnegative integer $r$ and any smaller fixed ball $|x|/L\le\rho<1/2$, the chain rule gives
\[
 |\nabla^{4+r}(G_L-N)(x)|\le C_{r,\rho}L^{-5-r}.
\]
In the interaction of $B$ and $C$, all kernel arguments lie at distance comparable to $d$ from zero and within this ball after division by $L$, provided $d$ is large and $(d+2R_0)/L$ is small. The Euclidean derivatives are bounded by $C_r d^{-5-r}$. In the proof of \eqref{eq:smooth}, derivatives of the pressure Hessian are integrated against products of the input with a fixed compact profile; Cauchy--Schwarz bounds the $L^1$ norm of such products by $C\|u\|_2$. Leibniz's rule on the other compact support, followed by contractivity of $\Pp$ in derivative Sobolev norms, therefore gives $C_m(d^{-5}+L^{-5})\|u\|_2$. For $d/L$ small this is at most $C_m'd^{-5}\|u\|_2$.

The same reasoning in the calculation of \eqref{eq:rot} adds an error bounded by $CL^{-5}$ to the Euclidean $Cd^{-6}$ error in each of $DB$ and $DC$.

The Duhamel estimate of Section~\ref{sec:rotation} integrates this error over $s_d\asymp d^5$; the resulting rotation error is at most $C(d^{-1}+(d/L)^5)$.

The loop approximation adds $Ch$ by the accumulation estimate. All group estimates used here are uniform in $L$: Plancherel has the factor $L^3$ on both sides of each norm comparison, $P(\xi)$ has norm at most one at each frequency (including zero), and the equivalence of the derivative norm and the weight $(1+|\xi|^2)^m$ is a polynomial inequality with constants independent of the frequency lattice. The group proof uses only uniform spatial derivative bounds of the compact coefficients. These bounds are unchanged when a compact control is placed in a cell. In particular no period-dependent Poincar\'e estimate enters the argument.

For the cascade let $L_n=2\pi 2^n$, $d_n=D_0n^2$, $h_{0,n}=c_*n^{-2}$. The total error before interpolation is bounded by $c_1/d_n+c_2h_n+c_3(d_n/L_n)^5$. Choose $D_0$ with $c_1/D_0\le1/3$ and $c_*$ with $c_2c_*\le1/3$. Since $h_n\le h_{0,n}$, the first two terms are each at most $n^{-2}/3$. For the third, $n^2(d_n/L_n)^5=(D_0/(2\pi))^5 n^{12}2^{-5n}\to0$. Increasing $n_0$ makes it at most $1/(3c_3)$ for all $n\ge n_0$. Thus the interpolation residual has norm at most $n^{-2}$, and the norm and endpoint estimates of the elementary stage hold with uniform constants. The full tube of controls and both endpoint supports fit inside a centered fundamental cell for these indices: their distance from zero is at most $d_n+C$ and $(d_n+C)/L_n\to0$. Translation and interpolation are then defined as in Section~\ref{sec:stage}, using the periodic states.

The components of $V$ integrate to zero by oddness in $x_3$ and $x_2$, respectively; dilation and translation preserve zero integral. Each projected transport also preserves the spatial mean: $\Pp$ acts as the identity on the zero mode, and periodic integration by parts gives $\int a\cdot\nabla z=-\int(\operatorname{div}a)z=0$. Linear interpolation of two zero-mean fields and translation preserve the same property. The pressure has zero mean by definition, and the endpoint norms are exactly the Euclidean norms because the compact supports fit in the cell.
}

\section{Infinite concentration cascade}\label{sec:cascade}
{
We now concatenate stages with increasingly small spatial scales toward the initial time. The elementary stage has exact endpoints, residual cost at most $\epsilon$ and a uniform $H^1$ bound on the state, while its drift costs at most $C_m\epsilon^{-6}$ in $H^m$ (Proposition~\ref{prop:stage}). We choose $\epsilon_n=n^{-2}$ so the residual costs are summable. At scale $\ell_n$ the gradient norm of the unit-energy state increases by $\ell_n^{-1}$; to make its squared time integral summable we choose the duration $\delta_n=\ell_n^2 n^{-2}$. The exponential decay of $\ell_n$ will also compensate for the polynomial growth of the drift norms, as the calculations below show.

Choose a sufficiently large $n_0$, let $\ell_n=2^{-n}$, $\delta_n=\ell_n^2 n^{-2}$, $t_n=\sum_{j\ge n}\delta_j$ and $T=t_{n_0}$. Then $t_n\downarrow0$ and $t_n-t_{n+1}=\delta_n$. Take the stages $(U_n,a_n,F_n)$ of Proposition~\ref{prop:stage} with $\epsilon_n=n^{-2}$ and parameters $d_n\asymp n^2$, $h_{0,n}\asymp n^{-2}$ as in the previous section. On the torus use period $L_n=2\pi 2^n$. For $I_n=[t_{n+1},t_n]$, set $s=(t-t_{n+1})/\delta_n$, $y=x/\ell_n$ and define
\[
 v(t,x)=\ell_n^{-3/2}U_n(s,y),\quad
 b(t,x)=\frac{\ell_n}{\delta_n}a_n(s,y),\quad
 f(t,x)=\frac{\ell_n^{-3/2}}{\delta_n}F_n(s,y).
\]
In the periodic case $x+2\pi e_i$ corresponds to $y+L_ne_i$, so these fields are periodic with period $2\pi$.

On either domain the Helmholtz projection defined in {Section~\ref{sec:prelim}} commutes with the spatial scaling: the Euclidean Fourier transform of $g(\cdot/\ell_n)$ is $\ell_n^3\widehat g(\ell_n\xi)$, and $P(\ell_n\xi)=P(\xi)$ for nonzero frequencies. On the torus the same coefficient indexed by $k$ changes physical frequency from $2\pi k/L_n$ to $k=(2\pi k/L_n)/\ell_n$, which leaves $P$ unchanged; the constant mode is the identity on both tori.

By the chain rule,
\[
 \partial_t v=\frac{\ell_n^{-3/2}}{\delta_n}\partial_s U_n,
 \qquad b\cdot\nabla_x v=\frac{\ell_n^{-3/2}}{\delta_n}a_n\cdot\nabla_y U_n.
\]
The normalized stage equation therefore gives $\partial_t v+\Pp(b\cdot\nabla v)=f$ on $I_n$.

The left and right endpoint states are $S_{\ell_n}S_{1/2}V=S_{\ell_{n+1}}V$ and $S_{\ell_n}V$, respectively, by direct substitution in the dilation formula of Section~\ref{sec:target}. The right endpoint of stage $n+1$ equals the left endpoint of stage $n$. These identities hold for the compact periodized profiles as well. Since $a_n,F_n$ vanish and $U_n$ is constant near the ends of the normalized stage, $b,f$ vanish and $v$ is constant near every positive junction. In particular the distributional time derivative has no jump term there: integration by parts on adjacent stages produces endpoint pairings of opposite signs with the very same state. This proves the equation throughout $(0,T]$ and smoothness across positive junctions.

For the norm calculations, $dx=\ell_n^3dy$ and $dt=\delta_n ds$; the normalized estimates are $\sup\|U_n\|_{H^m}\le C_m$, $\sup\|a_n\|_{H^m}\le C_m n^{12}$ and $\int_0^1\|F_n\|_2\,ds\le n^{-2}$. Thus $\|v(t)\|_2=\|U_n(s)\|_2\le1$, and
\begin{align*}
 \int_{I_n}\|\nabla v\|_2^2dt&=\delta_n\ell_n^{-2}\int_0^1\|\nabla U_n\|_2^2ds\le C n^{-2},\\
 \sup_{I_n}\|b\|_2&=\ell_n^{5/2}\delta_n^{-1}\sup_s\|a_n\|_2\le C\ell_n^{1/2}n^{14},\\
 \int_{I_n}\|b\|_2^2dt&=\ell_n^5\delta_n^{-1}\int_0^1\|a_n\|_2^2ds\le C\ell_n^3n^{26},\\
 \int_{I_n}\|\nabla b\|_2^2dt&=\ell_n^3\delta_n^{-1}\int_0^1\|\nabla a_n\|_2^2ds\le C\ell_n n^{26},\\
 \int_{I_n}\|f\|_2dt&=\int_0^1\|F_n\|_2ds\le n^{-2}.
\end{align*}
For example the spatial derivative of $b$ removes one factor $\ell_n$ from its amplitude; its squared integral gains the volume factor $\ell_n^3$ and the time factor $\delta_n$. Substituting $\delta_n=\ell_n^2n^{-2}$ gives the fourth estimate. The table summarizes these physical-time costs.
}
\begin{center}
\small
\begin{tabular}{lll}
\toprule
Quantity & Scaling factor & Bound on $I_n$\\
\midrule
$\sup\norm{v}_2$ & $1$ & $1$\\
$\int\norm{\nabla v}_2^2$ & $\delta_n\ell_n^{-2}$ & $Cn^{-2}$\\
$\sup\norm{b}_2$ & $\ell_n^{5/2}\delta_n^{-1}$ & $C\ell_n^{1/2}n^{14}$\\
$\int\norm{b}_2^2$ & $\ell_n^5\delta_n^{-1}$ & $C\ell_n^3n^{26}$\\
$\int\norm{\nabla b}_2^2$ & $\ell_n^3\delta_n^{-1}$ & $C\ell_n n^{26}$\\
$\int\norm{f}_2$ & $1$ & $Cn^{-2}$\\
\bottomrule
\end{tabular}
\end{center}
{
We next record pointwise bounds on the actual controls, which will also provide the lower estimates for mixed norms. In what follows $X\lesssim Y$ means $X\le CY$ for a constant independent of $n$, and a subscript on this symbol allows dependence on the indicated derivative order. The notation $X\asymp Y$ means bounds in both directions. The elementary-stage formulas give $N_n\asymp n^{14}$, $h_n\asymp n^{-2}$ and $S_n=4N_nh_n+1+d_n\asymp n^{12}$. The two time changes give the physical pulse width and drift amplitude
\[
 w_n=\frac{\delta_n h_n}{S_n}\asymp\ell_n^2 n^{-16},\qquad
 A_n=\frac{\ell_n S_n}{\delta_n}\asymp\ell_n^{-1}n^{14}.
\]
For instance on a pulse starting at physical time $t_p$, the drift is exactly $\pm A_n\eta((t-t_p)/w_n)J(x/\ell_n)$, where $J=B$ or $C=V(\cdot-d_ne_1)$ (periodically extended when appropriate). During translation it is $A_n$ times the raw translating control evaluated at the corresponding execution time and at $x/\ell_n$. The latter control has uniformly bounded spatial derivatives and time derivative by Section~\ref{sec:stage}. During interpolation the drift vanishes. The support at each time is contained in a ball of radius $C\ell_n$ about one of the centers or the moving center; all these centers lie on the segment from $0$ to $\ell_nd_ne_1$. Hence its instantaneous volume is at most $C\ell_n^3$ and the whole support lies in $B_{Cn^2\ell_n}(0)$ in the physical domain.

Differentiating a pulse in physical time costs $A_n/w_n\lesssim\ell_n^{-3}n^{30}$, and differentiating the translation costs $A_n S_n/\delta_n\lesssim\ell_n^{-3}n^{28}$. Each spatial derivative costs a factor $\ell_n^{-1}$. These computations give
\begin{equation}\label{eq:control-derivatives}
 \|\partial_t b\|_\infty\lesssim\ell_n^{-3}n^{30},\qquad
 \|\nabla^j b\|_\infty\lesssim_j\ell_n^{-1-j}n^{14}\quad(j\ge0).
\end{equation}
The fixed smooth pulse $\eta$ is nonconstant because it vanishes near the ends and has integral one. Its derivative is therefore bounded away from zero in absolute value on some interval of positive length inside $(0,1)$. On the corresponding physical subintervals, the exact pulse formula and $\|B\|_2=\|C\|_2=1$ give $\|\partial_t b\|_2\ge c(A_n/w_n)\ell_n^{3/2}\ge c'\ell_n^{-3/2}n^{30}$. Their union has measure comparable to $4N_nw_n=\delta_n(4N_nh_n/S_n)\asymp\delta_n$. These are derivative-active sets; the amplitude-active sets used below are obtained instead from a subinterval on which $\eta$ itself is positive. All choices of parameters and profiles are made independently of viscosity and of $p,q$.

Summing the estimates above is possible because $\sum n^{-2}<\infty$ and $\sum 2^{-an}n^k<\infty$ for every $a>0$ and fixed $k$ (the ratio of successive terms tends to $2^{-a}<1$). The latter also gives $\sup_{I_n}\|b\|_2\to0$. At positive times the smooth joins give continuity in $H$, so defining $b(0)=0$ yields $b\in C([0,T];H)\cap L^2(0,T;H^1_\sigma)$. Each interval $[\tau,T]$, $\tau>0$, intersects only finitely many stages, hence $b$ is smooth there with bounded spatial derivatives.

The table gives $f\in L^1(0,T;H)$ and $v\in L^\infty(0,T;H)\cap L^2(0,T;H^1_\sigma)$ (the $L^2_tH$ part follows from $T<\infty$). The normalized state has norm one at each node and norm between $1-n^{-2}$ and one throughout $I_n$; the spatial scaling preserves this norm. Consequently $\|v(t)\|_2\to1$ as $t\downarrow0$. Figure~\ref{fig:cascade} summarizes the node states; the weak trace requires a separate argument.
}

\begin{figure}[htbp]
 \centering
\begin{tikzpicture}[font=\normalfont\normalsize,>=Stealth,line cap=round]
  \definecolor{oseenblue}{RGB}{37,78,132}
  \draw[->] (0,0)--(12.0,0) node[right] {$t$};
  \node[below=4pt] at (0,0) {$0$};
  \node at (.74,.45) {$\cdots$};
  \foreach \x/\r/\lab/\scale in {2.1/.18/{t_{n+2}}/{\ell_{n+2}},4.9/.36/{t_{n+1}}/{\ell_{n+1}},8.0/.72/{t_n}/{\ell_n}}{
    \draw (\x,.08)--(\x,-.08);
    \node[below=4pt] at (\x,0) {$\lab$};
    \draw[gray,densely dotted] (\x,.1)--(\x,1.9);
    \draw[oseenblue,thick,fill=oseenblue!8] (\x,2.65) circle (\r);
    \node[above=4pt] at (\x,3.55) {$S_{\scale}V$};
    \fill[oseenblue] (\x,1.25) circle (1.5pt);
  }
  \draw[oseenblue,dashed] (2.1,1.25)--(8.0,1.25);
  \node[anchor=west] at (8.35,1.25) {$\|v(t_j)\|_2=1$};
  \draw[<->] (2.1,-.75)--node[below] {$I_{n+1}$} (4.9,-.75);
  \draw[<->] (4.9,-.75)--node[below] {$I_n$} (8,-.75);
  \node[anchor=west,align=left] at (9.0,2.65) {Increasing\\spatial scale};
  \node[anchor=west] at (0,-1.8) {$v(t_j)\rightharpoonup0$ as $j\to\infty$; time spacing is schematic.};
\end{tikzpicture}
 \caption{The time intervals accumulate at zero. At each node $t_n$ the state is $S_{\ell_n}V$ with unit norm and shrinking support. The graphic depicts the exact endpoint states with schematic time spacing, not intermediate profiles or numerical data. The dashed segment merely connects the unit-norm node markers; the all-time weak trace and norm limit are justified in the text.}
 \label{fig:cascade}
\end{figure}

\subsection{Identification of the initial trace}
{
At each node $v(t_n)=S_{\ell_n}V$ has norm one and support of measure at most $C\ell_n^3$. For every $g\in H$, Cauchy--Schwarz gives $|(v(t_n),g)|\le\|g\|_{L^2(\operatorname{supp}v(t_n))}\to0$ by absolute continuity of the integral of $|g|^2$. This proves weak convergence at the nodes on either domain.

To extend it to all times, fix a smooth solenoidal spatial test $\phi$ of compact support on $\R^3$, or a smooth periodic test. The rescaled stage equation and the matching joins give
\[
 \frac d{dt}(v(t),\phi)=-(b(t)\cdot\nabla v(t),\phi)+(f(t),\phi).
\]
Here self-adjointness of $\Pp$ and $\Pp\phi=\phi$ remove the projection. Spatial Cauchy--Schwarz bounds the absolute value by $\|\phi\|_\infty\|b\|_2\|\nabla v\|_2+\|f\|_2\|\phi\|_2$. This is integrable on $(0,T)$, since $b$ and $\nabla v$ have square-integrable norms in time and $f\in L^1H$. The difference of the pairings at two positive times is the integral of this derivative between them; it tends to zero when both times tend to zero. The pairing thus has a limit, equal to zero by the node subsequence. Density of the smooth solenoidal fields in $H$ ({the Fourier approximation in Section~\ref{sec:prelim}}) and $\sup_t\|v(t)\|_2\le1$ extend the limit to every $g\in H$: the error in replacing $g$ by a smooth test is at most its $H$ approximation error. Defining $v(0)=0$ gives $v\in C_w([0,T];H)$.

For the global distributional equation, take a smooth time-dependent solenoidal test $\phi$ as in \eqref{eq:weak}. Integrating on $[t_n,T]$ by parts in time and space yields
\[
 -\int_{t_n}^T(v,\partial_t\phi)\,dt
 -\int_{t_n}^T\!\int_\Omega(v\otimes b):\nabla\phi\,dx\,dt
 =(v(t_n),\phi(t_n))+\int_{t_n}^T(f,\phi)\,dt.
\]
The terminal pairing is zero because the test vanishes near $T$. The initial pairing tends to zero: split it into $(v(t_n),\phi(0))$ and $(v(t_n),\phi(t_n)-\phi(0))$, using weak convergence for the first and strong continuity of the test with the uniform norm bound for the second. The three integrals converge as $t_n\downarrow0$: their absolute values are bounded by integrable functions using $\|v\|_2\le1$, $b\in L^2_tH$, $f\in L^1_tH$ and bounded test norms. This gives the forced inviscid equation with zero weak initial datum, while the norm limit remains one.
}

\section{Viscous evolutions and proof of the main result}\label{sec:viscous}
{
The reference path just constructed satisfies $\partial_t v+\Pp(b\cdot\nabla v)=f$, has unit norm at each node and finite integrated gradient cost. We retain the same drift $b$ and remove the residual by constructing homogeneous viscous solutions from successively earlier nodes. Their distance from the reference path will be controlled by the residual and the viscous cost on the short initial interval.
}

\subsection{Comparison with the reference trajectory}
Fix $\nu>0$ and put $V_m=S_{\ell_m}V$. For $m\ge n_0$ let $U^{(m)}$ solve
\[
 \partial_t U^{(m)}-\nu\Delta U^{(m)}+\Pp(b\cdot\nabla U^{(m)})=0,
 \qquad U^{(m)}(t_m)=V_m
\]
on $[t_m,T]$ (the single point interval for $m=n_0$ may be omitted).
{
On $[t_m,T]$ only finitely many smooth stages occur, so $B_m=\sup_{[t_m,T]}\|b(t)\|_\infty<\infty$. Define the form on $X=H^1_\sigma$ by
\[
 a_t(z,\psi)=\nu(\nabla z,\nabla\psi)+(b(t)\cdot\nabla z,\psi).
\]
It is measurable for fixed arguments, by integration of the jointly measurable integrand, and satisfies
\[
 |a_t(z,\psi)|\le(\nu+B_m)\|z\|_X\|\psi\|_X.
\]
For smooth solenoidal $z$, integration by parts gives $(b\cdot\nabla z,z)=\tfrac12\int b\cdot\nabla|z|^2=0$. The same cancellation on $X$ follows by density and the form bound. Thus $a_t(z,z)=\nu\|\nabla z\|_2^2$.

The shifted form $a_t(z,\psi)+(z,\psi)$ has diagonal at least $\min(\nu,1)\|z\|_X^2$. Indeed, if $y=e^{-(t-t_m)}U^{(m)}$, then $y'=e^{-(t-t_m)}(\partial_t U^{(m)}-U^{(m)})$, so the homogeneous equation becomes $y'+(A(t)+I)y=0$, with the same initial value; $A(t):X\to X^*$ denotes the operator represented by the form. The variational theorem \cite[Vol.~I, Ch.~III, (4.3)--(4.4), Theorem~4.4, p.~243]{LM1972} applies on the translated finite interval with the dense Hilbert triple $X\subset H\subset X^*$. The differentiation operator on $L^2(t_m,T;X^*)$ with domain given by the zero initial trace and derivative in $L^2(t_m,T;X^*)$ is the translated version of (4.11)--(4.12), p.~237, in that reference; the theorem allows the prescribed nonzero initial value.

Undoing the exponential change gives $U^{(m)}\in L^2(t_m,T;X)\cap C([t_m,T];H)$ and $\partial_tU^{(m)}\in L^2(t_m,T;X^*)$. Pairing the equation with $U^{(m)}$ using the chain rule in Appendix~\ref{app:chain} and the cancellation above gives $\tfrac12\frac d{dt}\|U^{(m)}\|_2^2=-\nu\|\nabla U^{(m)}\|_2^2$. Integration with $\|V_m\|_2=1$ yields
\[
 \|U^{(m)}(t)\|_2^2+2\nu\int_{t_m}^t\|\nabla U^{(m)}\|_2^2=1.
\]
The difference of two homogeneous solutions on a positive interval $[s,T]$ has the same variational regularity and solves the same equation, with initial value the difference at $s$. Applying the preceding calculation to that difference $z$ gives $\|z(t)\|_2^2+2\nu\int_s^t\|\nabla z\|_2^2=\|z(s)\|_2^2$. In particular the evolution is contractive in $H$.

Set $e_m=v-U^{(m)}$. The reference equation can be written as $\partial_t v-\nu\Delta v+\Pp(b\cdot\nabla v)=f-\nu\Delta v$. Subtraction therefore gives
\[
 \partial_t e_m-\nu\Delta e_m+\Pp(b\cdot\nabla e_m)=f-\nu\Delta v,\qquad e_m(t_m)=0.
\]
All fields of the reference path are smooth with bounded Sobolev norms on this finite positive interval, so $f-\nu\Delta v\in L^2(t_m,T;X^*)$. The difference belongs to the same variational class as the viscous solution. Pairing with $e_m$ and integrating in time gives
\[
 \frac12\|e_m(t)\|_2^2+\nu\int_{t_m}^t\|\nabla e_m\|_2^2
 =\int_{t_m}^t(f,e_m)+\nu\int_{t_m}^t(\nabla v,\nabla e_m).
\]
Use $|(f,e_m)|\le\|f\|_2\|e_m\|_2$ and $2(\nabla v,\nabla e_m)\le\|\nabla v\|_2^2+\|\nabla e_m\|_2^2$ to obtain
\[
 \|e_m(t)\|_2^2+\nu\int_{t_m}^t\|\nabla e_m\|_2^2
 \le2\int_{t_m}^t\|f\|_2\|e_m\|_2+\nu\int_{t_m}^t\|\nabla v\|_2^2.
\]
Write $F(t)=\int_0^t\|f\|_2$, $G(t)=\int_0^t\|\nabla v\|_2^2$ and $Y=\sup_{t_m\le r\le t}\|e_m(r)\|_2$. Applying the last inequality at every $r\le t$ and discarding the nonnegative gradient integral gives $Y^2\le2F(t)Y+\nu G(t)$. Completing the square yields $Y\le F(t)+\sqrt{F(t)^2+\nu G(t)}\le2F(t)+\sqrt{\nu G(t)}$. Hence
\begin{equation}\label{eq:comparison}
 \sup_{t_m\le r\le t}\|e_m(r)\|_2\le M_\nu(t):=2\int_0^t\|f(s)\|_2\,ds+\sqrt{\nu\int_0^t\|\nabla v(s)\|_2^2\,ds}.
\end{equation}
Both integrals tend to zero by absolute continuity of the Lebesgue integral. Since $v,f,b$ and the nodes were fixed in Section~\ref{sec:cascade} before choosing viscosity, $M_\nu\le M_{\nu_0}$ for every $0<\nu\le\nu_0$, with $M_{\nu_0}(t)\to0$.
}
\subsection{Limit and initial trace}
{
For $m>k>n_0$, $U^{(k)}(t_k)=V_k=v(t_k)$. Thus \eqref{eq:comparison} at $t_k$ bounds the difference $U^{(m)}(t_k)-U^{(k)}(t_k)$ by $M_\nu(t_k)$. By the homogeneous difference identity on $[t_k,T]$, the supremum of its squared norm is at most $M_\nu(t_k)^2$ and the gradient integral multiplied by $\nu$ is at most $M_\nu(t_k)^2/2$. Adding gives
\[
 \sup_{t_k\le t\le T}\|U^{(m)}-U^{(k)}\|_2^2
 +\nu\int_{t_k}^T\|\nabla(U^{(m)}-U^{(k)})\|_2^2
 \le\tfrac32M_\nu(t_k)^2.
\]
Fix $0<\tau<T$. For all sufficiently large $k$, $t_k<\tau$. The last inequality controls the $C([\tau,T];H)$ and gradient $L^2(\tau,T;L^2)$ differences; the $L^2_tH$ difference is bounded by $\sqrt T$ times the supremum norm. Hence the sequence is Cauchy in the complete space $C([\tau,T];H)\cap L^2(\tau,T;X)$. The limits on different positive intervals agree because the same sequence converges on their overlap. They define $u_\nu$ on $(0,T]$. For every $\tau>0$, the individual energy identity bounds $\sup_{[\tau,T]}\|u_\nu\|_2\le1$ and $2\nu\int_\tau^T\|\nabla u_\nu\|_2^2\le1$ after strong convergence. Monotone convergence as $\tau\downarrow0$ gives the global gradient bound. On $[\tau,T]$, convergence in $L^2X$ and boundedness of $b$ imply convergence of the diffusion and projected transport terms in $L^2X^*$; strong $L^2H$ convergence gives convergence of the time derivatives in distributions. Thus the limit solves the homogeneous projected equation on positive times.

At any $t>0$, convergence in $H$ in \eqref{eq:comparison} gives $\|u_\nu(t)-v(t)\|_2\le M_\nu(t)$.

For any $g\in H$, the difference of the two pairings is bounded by $M_\nu(t)\|g\|_2$; the preceding weak trace proof implies $u_\nu(t)\rightharpoonup0$. The reverse triangle inequality with $\|v(t)\|_2\to1$ also gives $\|u_\nu(t)\|_2\to1$. Set $u_\nu(0)=0$, giving weak continuity on the entire interval and nontriviality. The comparison is uniform for $0<\nu\le\nu_0$ as above.

For a test in \eqref{eq:weak}, integrate the equation for the limit on $[t_m,T]$:
\begin{align*}
 -\int_{t_m}^T(u_\nu,\partial_t\phi)\,dt
 +\nu\int_{t_m}^T(\nabla u_\nu,\nabla\phi)\,dt
 -\int_{t_m}^T\!\int_\Omega(u_\nu\otimes b):\nabla\phi\,dx\,dt
 &=(u_\nu(t_m),\phi(t_m)).
\end{align*}
The initial pairing tends to zero by weak convergence and the strong continuity of the test, as for $v$. The diffusion term has integrable norm by the global gradient bound and Cauchy--Schwarz in time; the transport term is bounded in absolute value at each time by $\|u_\nu\|_2\|b\|_2\|\nabla\phi\|_\infty$, which is integrable since $T<\infty$. The time-test term is integrable by the uniform $H$ bound. Letting $m\to\infty$ gives \eqref{eq:weak} with $u_0=0$. This argument integrates the limit solution, rather than extending the individual launches across their initial times.
}
\subsection{Pressure and energy balance}
{
We apply the pressure formula already derived in {Section~\ref{sec:prelim}} and Appendix~\ref{app:pressure}. For $z=b$ or $u_\nu$, the energy bounds give $z\in L^\infty_tL^2_x\cap L^2_tH^1_x$. The Sobolev embedding $H^1\hookrightarrow L^6$ on $\R^3$ and its fixed-torus version (the periodic extension multiplied by a smooth cutoff equal to one on a fundamental cell, as explained in {Section~\ref{sec:prelim}}) give $z\in L^2_tL^6_x$. Spatial interpolation uses $3/10=(2/5)/2+(3/5)/6$, hence
\[
 \|z\|_{10/3}\le C\|z\|_2^{2/5}\|z\|_{H^1}^{3/5},\qquad
 \int_0^T\|z\|_{10/3}^{10/3}dt\le C\|z\|_{L^\infty_tL^2_x}^{4/3}\|z\|_{L^2_tH^1_x}^2.
\]
The second inequality follows by raising the first to $10/3$ and taking the $L^2$ norm factor outside the time integral. Thus $b,u_\nu\in L^{10/3}((0,T)\times\Omega)$; H\"older gives $u_\nu\otimes b\in L^{5/3}$. Define
\[
 p_\nu=\sum_{i,j}R_iR_j(u_{\nu,i}b_j),\qquad
 -\Delta p_\nu=\sum_{i,j}\partial_i\partial_j(u_{\nu,i}b_j).
\]
Each Riesz multiplier is bounded on $L^{5/3}$ (the Euclidean bound is cited in {Section~\ref{sec:prelim}}, and the periodic bound is proved in Appendix~\ref{app:pressure}); composition and the finite sum give $\|p_\nu\|_{L^{5/3}_{t,x}}\le C\|u_\nu\|_{L^{10/3}_{t,x}}\|b\|_{L^{10/3}_{t,x}}$. The constant torus pressure mode is zero.

For the full equation we also need the tensor product in a space with square-integrable spatial norm. Interpolation $\|b\|_3\le C\|b\|_2^{1/2}\|b\|_{H^1}^{1/2}$ gives $b\in L^4_tL^3_x$ by taking the fourth power and integrating. With $u_\nu\in L^2_tL^6_x$, spatial and temporal H\"older give $u_\nu\otimes b\in L^{4/3}_tL^2_x$, since $1/3+1/6=1/2$ and $1/4+1/2=3/4$. Consequently the diffusion and projected transport terms belong to $L^{4/3}_tH^{-1}$ (using the finite interval for diffusion). The symbols from {Section~\ref{sec:prelim}} extend $\Pp,\Qq$ to $H^{-1}$ by the weighted Plancherel estimate; they commute with differentiation.

To recover the projected equation in the whole dual space, test the residual in time against a compactly supported smooth scalar function. The resulting spatial distribution lies in $H^{-1}$, since the time derivative is tested as an integral of $u_\nu$ times the scalar derivative. It is in the range of $\Pp$ because $u_\nu$ is solenoidal and the other terms are projected. It vanishes on the dense smooth solenoidal tests by the weak equation, hence on $H^1_\sigma$ by continuity. For an arbitrary $H^1$ test $\psi$, the pairing with the residual equals its pairing with $\Pp\psi\in H^1_\sigma$ by self-adjointness in duality. It is therefore zero.

In particular $\partial_tu_\nu$ is represented by the projected equation in $L^{4/3}_tH^{-1}$.

To identify the complementary part, put $T_{ij}=u_{\nu,i}b_j$ temporarily. At a nonzero frequency $\xi$,
\[
 (Q(\xi)\widehat{\operatorname{div}T})_l
 =i\xi_l\frac{\sum_{ij}\xi_i\xi_j\widehat T_{ij}}{|\xi|^2}
 =-i\xi_l\widehat p_\nu.
\]
The zero torus mode vanishes on both sides. The tensor is in $L^2_x$ for almost every time by the preceding $L^{4/3}_tL^2_x$ bound, so the Fourier calculation is justified by Plancherel, with the $L^2_x$ pressure multiplier agreeing with the $L^{5/3}_x$ multiplier on their common domain. Thus $\Qq\operatorname{div}T=-\nabla p_\nu$ in distributions, and the projected equation becomes the full equation \eqref{eq:oseen}. The computation in $H^{-1}$ determines the gradient without an additional harmonic term. For arbitrary smooth space-time tests the initial pairing follows by integrating the full equation from positive times and using the weak trace; the pressure term is integrable against the smooth compactly supported divergence of the test by the $L^{5/3}$ estimate. All other terms converge as in the solenoidal weak formulation.

Finally fix $s>0$. Boundedness of $b$ on $[s,T]$ gives $b\otimes u_\nu\in L^2(s,T;L^2)$, and the projected equation yields $\partial_tu_\nu\in L^2(s,T;X^*)$. The chain rule of Appendix~\ref{app:chain} and the transport cancellation proved in {Section~\ref{sec:uniqueness}} give, for every $s<t\le T$,
\[
 \tfrac12\|u_\nu(t)\|_2^2+\nu\int_s^t\|\nabla u_\nu(r)\|_2^2\,dr=\tfrac12\|u_\nu(s)\|_2^2.
\]
The global bound $\int_0^T\|\nabla u_\nu\|_2^2<\infty$ means the viscous dissipation, namely $\nu$ times this integral, is finite. Letting $s\downarrow0$ and using $\|u_\nu(s)\|_2\to1$ yields the energy identity of Theorem~\ref{thm:main}. The positive limiting energy is $1/2$, although the weak initial datum is zero. The drift and reference path were fixed before $\nu$; thus this construction works for every positive viscosity with the same drift on each domain. This proves Theorem~\ref{thm:main}.
}

\section{Exact mixed-norm membership, sharpness and consequences}\label{sec:consequences}
\subsection{Exact mixed-norm membership and proof of sharpness}
{We first establish the precise mixed-norm membership of the constructed drift, then extend the construction to an arbitrary prescribed time horizon to complete Theorem~\ref{thm:sharp}(2).} Lower bounds for the actual drift, rather than the failure of an upper estimate, are needed on the critical line.

{
For the drift $b$ defined in Section~\ref{sec:cascade}, the number of pulses is $4N_n\asymp n^{14}$ and their combined execution time is $4N_nh_n\asymp n^{12}$. Translation and interpolation add $d_n+1=O(n^2+1)$, so $S_n\asymp n^{12}$. Since the fixed nonnegative pulse $\eta$ has integral one, there is a subinterval of positive length on which $\eta\ge c>0$. Let $E_n$ be the union of the corresponding physical subintervals of all pulses of stage $n$. Its measure is comparable to $4N_nw_n\asymp\delta_n$. On $E_n$, the exact pulse formula gives
\[
 \|b(t)\|_q=A_n|\eta((t-t_p)/w_n)|\ell_n^{3/q}\|J\|_q
 \ge c_q A_n\ell_n^{3/q},\quad J=B\text{ or }C.
\]
The two profiles have fixed positive $L^q$ norms independent of $n$, since translation preserves norms and the periodic support fits in one cell. The formula includes $q=\infty$ by $3/\infty=0$. At every time the drift is either a pulse, zero, or the scaled translating control. The uniform $C^0$ bound and fixed support volume of the raw controls imply $\|b(t)\|_q\le C_q A_n\ell_n^{3/q}$ throughout $I_n$. For $p<\infty$, integration of the lower estimate on $E_n$ and the upper estimate on $I_n$ gives bounds by positive constants times $\delta_n A_n^p\ell_n^{3p/q}$. Inserting $A_n\asymp\ell_n^{-1}n^{14}$ and $\delta_n=\ell_n^2n^{-2}$ yields
\begin{equation}\label{eq:driftnorm}
 \int_{I_n}\|b(t)\|_q^p\,dt\asymp\ell_n^{2+p(3/q-1)}n^{14p-2}.
\end{equation}
The constants may depend on $p,q$ and the fixed profiles, but not on $n$. The lower bound concerns this prescribed choice of controls, so it establishes divergence of the actual norm rather than merely failure of an upper estimate.

For the spatial weak-$L^3$ norm, choose a fixed positive level at which each nonzero compact profile has a superlevel set of positive measure. We can choose a common smaller level and a common positive lower bound for the two measures. Scaling by $\ell_n$ multiplies these measures by $\ell_n^3$. On $E_n$, therefore, $|b(t)|$ exceeds $c A_n$ on a set of measure at least $c'\ell_n^3$. By the weak norm definition preceding Proposition~\ref{prop:spatiallorentz},
\[
 \|b(t)\|_{3,\infty}\ge c'' A_n\ell_n\gtrsim n^{14}\qquad(t\in E_n).
\]
Since every $E_n$ has positive measure and $n$ is unbounded, the essential supremum in time is infinite. This is a direct weak-norm lower bound, valid in both domains. Also, on $E_n$ one has $\|b(t)\|_\infty\ge c A_n$. The time weak-$L^2$ definition \eqref{eq:weaklorentzdef}, evaluated at a level slightly below $c A_n$, gives a lower bound $c' A_n|E_n|^{1/2}\gtrsim\ell_n^{-1}n^{14}\ell_n n^{-1}=n^{13}$; hence that temporal weak norm is infinite. Each compact nonzero profile has $\|\nabla J\|_\infty>0$, and on $E_n$ spatial differentiation gives $\|\nabla b(t)\|_\infty\ge c A_n\ell_n^{-1}$. Integrating there gives $\int_{I_n}\|\nabla b\|_\infty\gtrsim\delta_n A_n\ell_n^{-1}\asymp n^{12}$. In particular $b\notin L^1_tW^{1,\infty}_x$.

The strong critical norms $L^2_tL^\infty_x$ and $L^\infty_tL^3_x$ also fail by the pulse bounds. In contrast, inserting $p=q=4$ into \eqref{eq:driftnorm} gives $\ell_n n^{54}$, a summable sequence, so $b\in L^4_tL^4_x$.

The constructed drift also satisfies the logarithmic integrability condition considered by Cheskidov and Liu \cite[Theorems 1--2]{CL2026}: for every fixed $A>0$,
\[
 \int_0^T G_A(\|b(t)\|_\infty)\,dt<\infty,
 \qquad G_A(s)=s^2\exp\{-A[\log(e+s)]^{3/4}\}.
\]
To check this, note that for $s>0$ the logarithmic derivative with respect to $\log s$ is $2-(3A/4)\frac{s}{e+s}[\log(e+s)]^{-1/4}$, which tends to two. Thus $G_A$ increases for large $s$ and is bounded on the remaining bounded interval. On $I_n$, $\|b\|_\infty\le C\ell_n^{-1}n^{14}$ by the control bounds. For sufficiently large $n$, the logarithm of $e+C\ell_n^{-1}n^{14}$ is bounded below by $cn$, with a positive constant independent of $n$. The contribution of the stage is therefore bounded by
\[
 C_A\delta_n+C\delta_n\ell_n^{-2}n^{28}e^{-c' A n^{3/4}}
 =C_A\delta_n+C n^{26}e^{-c' A n^{3/4}}.
\]
The first series converges and, for fixed $A>0$, the second converges since $n^{3/4}/\log n\to\infty$, so its terms are eventually bounded by $n^{-2}$.

The finitely many remaining stages have bounded drift and finite duration.

We now characterize the strong mixed norms. For $p<\infty$, write $\alpha=2+p(3/q-1)$, so \eqref{eq:driftnorm} is comparable to $2^{-n\alpha}n^{14p-2}$. If $\alpha>0$ the series converges by the ratio test. If $\alpha=0$, the terms grow as a positive power of $n$ because $p\ge1$; if $\alpha<0$, they grow exponentially. In both latter cases the series diverges. Since $\alpha/p=2/p+3/q-1$, convergence is exactly the strict supercritical condition. For $p=\infty$, the upper bound on the whole stage and the lower bound on $E_n$ give $\operatorname{ess\,sup}_{I_n}\|b\|_q\asymp\ell_n^{3/q-1}n^{14}$, bounded over $n$ exactly when $3/q-1>0$. This also includes $q=1$ and $q=\infty$ under the reciprocal convention. Consequently
\begin{equation}\label{eq:membership}
 b\in L^p_tL^q_x\quad\Longleftrightarrow\quad \frac2p+\frac3q>1,
 \qquad 1\le p,q\le\infty,
\end{equation}
with $1/\infty=0$.

For comparison, interpolate the two energy bounds $b\in L^\infty_tL^2_x$ and $b\in L^2_tL^6_x$. For $2\le q\le6$, put $\theta=3(1/2-1/q)\in[0,1]$. The spatial interpolation bound is $\|b\|_q\le\|b\|_2^{1-\theta}\|b\|_6^\theta$. Taking the time exponent $p_*=2/\theta$ (infinity for $\theta=0$) and integrating gives $b\in L^{p_*}_tL^q_x$ and $2/p_*+3/q=3/2$. Finite time gives all smaller $p$, or equivalently $2/p+3/q\ge3/2$ in this range of $q$. On the torus, H\"older also gives $\|b\|_q\le|\T^3|^{1/q-1/2}\|b\|_2$ for $1\le q<2$, yielding all time exponents there. The point $(1/p,1/q)=(1/4,1/4)$ satisfies $2/p+3/q=5/4$, strictly between $1$ and $3/2$, so it is in the actual membership region but outside the common energy interpolation region. Figure~\ref{fig:exponents} depicts these regions. Theorem~\ref{thm:sharp}(1) gives uniqueness for every admissible drift in the closed critical and subcritical region; the single constructed drift gives a counterexample in every strictly supercritical space. These distinct quantifiers are what establish sharpness.
}
\begin{figure}[htbp]
 \centering
\begin{tikzpicture}[font=\normalfont\normalsize,>=Stealth,line cap=round]
  \definecolor{oseenblue}{RGB}{37,78,132}
  \definecolor{oseengreen}{RGB}{34,111,76}
  \begin{scope}[x=6.9cm,y=6.9cm]
    \fill[oseenblue!7] (0,0) rectangle (1,1);
    \fill[oseengreen!35] (0,0)--(.5,0)--(0,{1/3})--cycle;
    \fill[pattern=north east lines,pattern color=gray!65] (0,.5)--(1,.5)--(1,{1/6})--(.5,{1/6})--cycle;
    \draw[gray!65] (0,0) rectangle (1,1);
    \draw[oseengreen,very thick] (0,{1/3})--(.5,0);
    \draw[gray!85,dashed,thick] (0,.5)--(.5,{1/6});
    \draw[->] (0,0)--(1.12,0) node[right] {$1/p$};
    \draw[->] (0,0)--(0,1.09) node[above] {$1/q$};
    \foreach \x/\lab in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/1}{\draw (\x,.009)--(\x,-.009) node[below=3pt] {$\lab$};}
    \foreach \y/\lab in {.1666667/{1/6},.3333333/{1/3},.5/{1/2},1/1}{\draw (.009,\y)--(-.009,\y) node[left=3pt] {$\lab$};}
    \node[align=center] at (.51,.78) {One counterexample\\$2/p+3/q>1$};
    \node[align=center] at (.14,.105) {Unique};
    \fill[oseengreen] (0,{1/3}) circle (1.7pt) (.5,0) circle (1.7pt);
    \fill[oseenblue] (0,.5) circle (1.7pt) (.5,{1/6}) circle (1.7pt) (.25,.25) circle (1.7pt);
    \node[anchor=south west,fill=white,inner sep=1.5pt] at (.01,.5) {$L^\infty_tL^2_x$};
    \node[anchor=south west,fill=white,inner sep=1.5pt] at (.01,{1/3}) {$L^\infty_tL^3_x$};
    \node[anchor=west,fill=white,inner sep=1.5pt] at (.27,.25) {$L^4_tL^4_x$};
    \node[anchor=north west,fill=white,inner sep=1.5pt] at (.52,{1/6}) {$L^2_tL^6_x$};
    \node[anchor=south west,fill=white,inner sep=1.5pt] at (.52,.015) {$L^2_tL^\infty_x$};
  \end{scope}
  \begin{scope}[shift={(8.4,6.45)}]
    \fill[oseengreen!35] (0,-.11) rectangle (.42,.11);
    \node[anchor=west,text width=4.65cm] at (.58,0) {Unique for $2/p+3/q\le1$};
    \fill[oseenblue!7] (0,-1.11) rectangle (.42,-.89);
    \node[anchor=west,text width=4.65cm] at (.58,-1) {One counterexample};
    \fill[pattern=north east lines,pattern color=gray!65] (0,-2.31) rectangle (.42,-2.09);
    \node[anchor=west,text width=4.65cm] at (.58,-2.2) {Energy-class inclusions on $\mathbb R^3$};
    \draw[oseengreen,very thick] (0,-3.4)--(.42,-3.4);
    \node[anchor=west,text width=4.65cm] at (.58,-3.4) {Critical line (included)};
    \draw[gray!85,dashed,thick] (0,-4.5)--(.42,-4.5);
    \node[anchor=west,text width=4.65cm] at (.58,-4.5) {Energy interpolation};
  \end{scope}
\end{tikzpicture}
 \caption{Sharp mixed-norm threshold in reciprocal coordinates. The darker triangular region, including the solid critical segment and its endpoints, guarantees uniqueness for every solenoidal drift in the corresponding mixed space, in the distributional energy class. The lighter complementary region is the membership region of the single constructed drift, which gives nonuniqueness throughout that region in the existential sense. Hatching marks the inclusions from the energy regularity of the drift alone on $\R^3$ (also valid on the torus).}
 \label{fig:exponents}
\end{figure}
\subsection{Arbitrary time horizon}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:sharp}(2)]
{The characterization \eqref{eq:membership} holds for any sufficiently large starting index $n_0$: convergence and divergence of the stage sums are unchanged by discarding finitely many stages. We now construct the drift and solution on the prescribed interval.}
\emph{Choice of the horizon.} The numbers $t_n$ decrease to zero because they are tails of the convergent positive series $\sum_{j\ge1}2^{-2j}j^{-2}$. Choose the starting index $n_0$ large enough to meet the geometric and stage estimates of the construction (including the growing-torus estimates in the periodic case) and to ensure $T_*:=t_{n_0}<T$. This choice is independent of viscosity and of $p,q$. Removing finitely many stages leaves the convergence and divergence of the above tails unchanged. Theorem~\ref{thm:main}, with the construction started at this index, gives $b$ and $u_\nu$ on $[0,T_*]$. The drift vanishes on a left neighborhood of $T_*$.

Define, on the full prescribed interval,
\[
 \widetilde b(t)=\begin{cases}b(t),&0\le t\le T_*,\\0,&T_*<t\le T,\end{cases}
 \qquad
 \widetilde u_\nu(t)=\begin{cases}u_\nu(t),&0\le t\le T_*,\\
 e^{\nu(t-T_*)\Delta}u_\nu(T_*),&T_*<t\le T.
 \end{cases}
\]
The zero extension of $b$ retains the claimed energy regularity and positive-time smoothness because it is already zero near the join. The heat semigroup acts on $H$ (in Fourier variables it multiplies by $e^{-\nu(t-T_*)|\xi|^2}$, or by the corresponding periodic factor); thus it preserves solenoidality and is strongly continuous at the join. The terminal datum $u_\nu(T_*)$ is in $H$, which is sufficient for this heat evolution.

\emph{Weak equation at the join.} To check \eqref{eq:weak}, take an admissible test $\phi$ on $[0,T]$. Integrate the Oseen equation on $[0,T_*]$ and the heat equation on $[T_*,T]$. The left-side integral in \eqref{eq:weak} restricted to the first interval equals $(u_0,\phi(0))-(u_\nu(T_*),\phi(T_*))$. This follows by cutting the test off near $T_*$ and using the strong trace there. The corresponding integral on the heat interval equals $(u_\nu(T_*),\phi(T_*))$, because the initial value for the heat equation is precisely the terminal trace of the Oseen solution. Adding the two equalities cancels the interface terms. There is no delta source at $T_*$, and the original initial datum $u_0=0$ is unchanged. The pressure on the appended interval is zero in the canonical normalization, since the drift is zero there. This is an extension of the limiting solution, not an extension of an individual launch by zero across its launch time.

\emph{Energy on the appended interval.} For $T_*\le t\le T$, Plancherel's identity applied to the heat multiplier gives
{\[
 \tfrac12\norm{\widetilde u_\nu(t)}_2^2+\nu\int_{T_*}^t
 \norm{\nabla\widetilde u_\nu(r)}_2^2\,dr=\tfrac12\norm{u_\nu(T_*)}_2^2.
\]}
For example the integrated gradient multiplier is $2\nu\int_0^{t-T_*}|\xi|^2 e^{-2\nu r|\xi|^2}\,dr=1-e^{-2\nu(t-T_*)|\xi|^2}$, also valid at frequency zero. Adding this heat identity to the balance at $T_*$ from Theorem~\ref{thm:main} gives
\[
 \tfrac12\norm{\widetilde u_\nu(t)}_2^2+\nu\int_0^t
 \norm{\nabla\widetilde u_\nu(r)}_2^2\,dr=\tfrac12.
\]
The bound holds also before $T_*$. In particular the extended solution is bounded in $L^\infty_t H$ and has square-integrable gradient; the $L^2_tL^2_x$ part of the $H^1$ norm is finite since $T$ is finite. Strong continuity at the join gives $C((0,T];H)$, and the original weak trace gives $C_w([0,T];H)$. Subtracting the balances at any two positive times gives the positive-time energy identity. The solution remains nonzero because its norm tends to one as $t\downarrow0$.

\emph{Mixed norms after extension.} For $1\le p<\infty$ and any $1\le q\le\infty$,
\[
 \int_0^T\norm{\widetilde b(t)}_q^p\,dt
 =\int_0^{T_*}\norm{b(t)}_q^p\,dt+\int_{T_*}^T0\,dt
 =\int_0^{T_*}\norm{b(t)}_q^p\,dt.
\]
For $p=\infty$, the essential supremum over $[0,T]$ is likewise the essential supremum over $[0,T_*]$, since the drift on the appended interval is zero. Thus zero extension preserves the mixed norms themselves, including infinite values. The same $\widetilde b$ works for all exponent pairs and all positive viscosities. Together with the zero solution, $\widetilde u_\nu$ proves failure of universal uniqueness in every strictly supercritical space, as asserted in part (2).
\end{proof}
\subsection{Scalar and vector equations}
\begin{corollary}[Scalar--vector distinction]\label{cor:scalar}
On $\T^3$ there exists a drift $b\in C_tL^2_\sigma\cap L^2_tH^1_\sigma$ such that, for every $\nu>0$, the scalar equation $\rho_t-\nu\Delta\rho+b\cdot\nabla\rho=0$ has at most one distributional solution in $L^\infty_tL^2_x\cap L^2_tH^1_x$ for each prescribed scalar $L^2$ datum, whereas the solenoidal vector equation \eqref{eq:oseen} has more than one such solution for zero weak datum.
\end{corollary}
\begin{proof}
{
Use the periodic drift of Theorem~\ref{thm:main}, which belongs to $L^2_tL^2_x$. The scalar uniqueness theorem \cite[Definitions 2.1, 2.3 and Theorem 2.7]{BCC2024} applies after rescaling. Write $y=x/(2\pi)$, $\tau=\nu t/(2\pi)^2$ and $\widetilde\rho(\tau,y)=\rho(t,x)$. The chain rule (or change of variables in the weak equation) gives $\partial_t\rho=\nu(2\pi)^{-2}\partial_\tau\widetilde\rho$, $\Delta_x\rho=(2\pi)^{-2}\Delta_y\widetilde\rho$ and $\nabla_x\rho=(2\pi)^{-1}\nabla_y\widetilde\rho$. Division by $\nu(2\pi)^{-2}$ yields unit diffusivity on the unit torus, with drift $\widetilde b=(2\pi/\nu)b((2\pi)^2\tau/\nu,2\pi y)$. This drift is solenoidal and in $L^2_\tau L^2_y$ because the transformation multiplies the norms by finite positive constants. The same change of variables preserves the scalar energy class and the weak initial formulation; hence two scalar solutions with the same datum coincide by the cited theorem and inversion of the scaling. The vector solutions $0$ and $u_\nu$ are distinct by Theorem~\ref{thm:main}. If the pressure gradient of $u_\nu$ were zero, each component would solve the scalar equation in the scalar energy class with weak datum zero. Scalar uniqueness would force every component to vanish, a contradiction.
}
\end{proof}

\subsection{Further consequences and scope}
{
The adjoint estimate of Cheskidov and Luo \cite[Appendix A, Theorem A.3]{CLuo2022} is established for a weak Navier--Stokes solution in their critical space $X^{p,q}$ (ordinary mixed norms for finite $p$, continuous $L^q$ trajectories for $p=\infty$), with $2/p+3/q=1$ in dimension three and the continuous $L^3$ endpoint when $p=\infty$. The constructed drift fails every corresponding strong critical mixed norm by \eqref{eq:membership}, including $L^\infty_tL^3_x$, and is prescribed independently of the solution. Thus the hypotheses of that adjoint theorem do not cover the present example. In the inviscid problem of Kumar and Weber \cite[Lemma 2.5]{KW2026}, uniqueness is proved with the simultaneous assumptions $L^\infty_tW^{1,q}_x$ for some $q>1$ and $L^1_tW^{1,\infty}_x$. The divergent gradient integral above excludes the latter assumption, so their stability estimate does not furnish uniqueness for our control.
}

\begin{remark}[An obstruction at the adjoint endpoint]\label{rem:adjoint}
{
Let $E_\nu(t,s):H\to H$ denote the homogeneous viscous propagator on $0<s\le t\le T$, defined by the variational problem in Section~\ref{sec:viscous}. For fixed $\nu$, choose $k>n_0$ with $M_\nu(t_k)<1/4$. For each positive starting time $s_0<t_k$, solve the backward adjoint on $[s_0,t_k]$ with terminal value $V_k$ by reversing time. The adjoint equation in the original time variable is $-\partial_s\psi-\nu\Delta\psi-\Pp(b\cdot\nabla\psi)=0$. Reversing time yields a forward variational equation with drift $-b$ in reversed time and diffusion $\nu$. The adjoint trajectory $\psi(s)$ is consistent on overlapping positive intervals by uniqueness. For a forward solution $z$ on $[s_0,t_k]$, the bilinear version of the Hilbert-triple chain rule (obtained by polarization) gives $\frac{d}{ds}(z(s),\psi(s))=0$: the diffusion terms cancel and the transport terms cancel by skew symmetry. Thus $(z(s_0),\psi(s_0))=(E_\nu(t_k,s_0)z(s_0),V_k)$ for arbitrary $z(s_0)\in H$. This identifies $\psi(s)=E_\nu(t_k,s)^*V_k$ and yields $\|\psi(s)\|_2\le1$ by contractivity.

For $m>k$, the comparison \eqref{eq:comparison} bounds $\|E_\nu(t_k,t_m)V_m-V_k\|_2$ by $M_\nu(t_k)$, so
\[
 (V_m,\psi(t_m))=(E_\nu(t_k,t_m)V_m,V_k)\ge1-M_\nu(t_k)>3/4.
\]
If a subsequence of $\psi(t_m)$ converged strongly to some $g\in H$, its pairing with $V_m$ along that subsequence would tend to zero: the difference from $(V_m,g)$ is bounded by $\|\psi(t_m)-g\|_2$, and $(V_m,g)\to0$ by the weak node trace. The lower bound contradicts this. Hence a uniform $H$ bound on the positive-time adjoint alone cannot supply the strong trace needed for passage to the limit against the weakly convergent node data.
}
\end{remark}

\begin{remark}[An additional integrability distinction]
{
Although $b\in L^4_tL^4_x$, the constructed $u_\nu$ does not belong to this space. At the start of stage $n$ the pulse shape vanishes on a fixed relative interval. Its physical duration is at least $c w_n\asymp\ell_n^2 n^{-16}$, and on this plateau the reference path is exactly $v=S_{\ell_n/2}V$. Write $A_n^{\rm supp}$ for the support of this profile. Since its $L^2$ norm is one and the comparison bound on $I_n$ is at most $M_\nu(t_n)\to0$, we have
\[
 \|u_\nu(t)\|_{L^2(A_n^{\rm supp})}\ge 1-M_\nu(t_n)\ge1/2
\]
for large $n$ and all times of the plateau. The support measure is at most $C\ell_n^3$. H\"older on that set gives $\|u_\nu(t)\|_{L^2(A_n^{\rm supp})}\le |A_n^{\rm supp}|^{1/4}\|u_\nu(t)\|_4$, where the inequality is also valid if the right-hand side is infinite. Thus the fourth power is bounded below by $c\ell_n^{-3}$. Integrating over the disjoint plateaus gives a lower bound proportional to $\sum_n\ell_n^{-1}n^{-16}=\sum_n2^n n^{-16}=\infty$. Only the compact reference profile, not the viscous solution, is used to locate this lower bound.
}
\end{remark}

\subsection{Scope}
The defect occurs at the initial endpoint. On every strictly positive time interval the constructed solution satisfies the usual energy identity and is strongly continuous in $L^2$. Shifting the construction to an interior time and extending it by zero before that time gives a distributional solution with strong zero trace at the original initial time; its weak zero trace at the activation time excludes an atom in the momentum equation, but strong continuity fails there. The shifted drift may lose smoothness at the activation time. For this drift a difference which is strongly continuous and zero at activation vanishes thereafter by positive-time contraction. Neither construction yields nonuniqueness among globally energy-admissible solutions with zero datum. The drift is prescribed independently of $u_\nu$, so the theorem does not establish nonuniqueness for Navier--Stokes. Whether a distinct mechanism could produce nonuniqueness for globally strongly continuous energy-class solutions of the prescribed-drift system is not settled by this argument.

\section{Computational illustration of the elementary transfer}\label{sec:numerical}
The purpose of this section is to make the nonlocal mechanism in Sections~\ref{sec:comm}--\ref{sec:stage} visible and quantitatively interpretable. The computations are illustrative and are not part of the proof of the uniqueness or nonuniqueness results. They concern two distinct models: the effective Euclidean commutator on an invariant axisymmetric swirl space, and finite-dimensional projected transports on an auxiliary truncated cylinder. Neither model supplies a numerical construction of the infinite concentration cascade.

\subsection{Pressure coupling and the effective rotation}
For numerical illustrations we fix the radial function $\varphi(x)=\exp(-1/(1-|x|^2))$ for $|x|<1$, extended by zero, and retain the normalization of Section~\ref{sec:target}. The radii of $B$ and $C$ are $1/2$ and $1$. Thus, $d>3/2$ separates their enclosing balls. For these radial profiles the Euclidean scalar coupling is in fact exact:
\begin{equation}\label{eq:num-exact-q}
 -(DB,C)=q_d=\frac{3}{2\pi d^5}.
\end{equation}
This identity, proved in Appendix~\ref{app:radial-num}, is a refinement of the leading-order calculation in Lemma~\ref{lem:rotation}. It is not the vector identity $DB=-q_dC$. The spatial variation of the pressure Hessian produces additional directions, even in the invariant swirl space.

\begin{figure}[htbp]
 \centering\includegraphics[width=\linewidth]{pressure.pdf}
 \caption{Quadrature of the Euclidean pressure coupling for the radial bump (archived NUM01 data, $n$ denotes quadrature resolution). Left: coupling versus separation and the analytic law. Right: scaled coupling; the dashed line is $3/(2\pi)$. Small deviations are quadrature effects, including normalization error, rather than a correction to \eqref{eq:num-exact-q}.}\label{fig:num-pressure}
\end{figure}
The natural scaled time for the effective rotation is $\tau=q_ds$, with $s_d=\pi/(2q_d)$. Appendix~\ref{app:radial-num} also proves the first asymptotic coefficient for the fixed-time transfer error:
\begin{equation}\label{eq:num-asymp}
 E(d):=\|e^{-s_dD}B-C\|_2=\frac{\gamma}{d}+O(d^{-2}),\qquad
 \gamma=5\big(\|x_1 B\|_2^2+\|(x_1-d)C\|_2^2\big)^{1/2}.
\end{equation}
For the specified bump the radial moments give $\gamma\simeq1.47940047$ (numerical value). The result explains both the effectiveness of the transfer at large separation and the observed nonzero errors at the tested separations. It is an asymptotic for this particular time and these profiles, not an optimality statement over all possible drifts or all transfer times.
\begin{figure}[htbp]
 \centering\includegraphics[width=\linewidth]{effective.pdf}
 \caption{Effective Euclidean swirl rotation, archived NUM05 data. The error at the prescribed time $s_d$ is compared with $\gamma/d$; the right panel displays $dE(d)$. These are values for the integral commutator model, not for a viscous pulse simulation.}\label{fig:num-effective}
\end{figure}
The integral model is especially useful because it represents the separated pressure interaction without first discretizing each first-order transport. Table~\ref{tab:num-effective} records selected computed values. The last column reproduces the outward-rounded historical enclosures obtained using the harmonic-kernel method described in Appendix~\ref{app:num-methods}. The enclosure procedure has not been independently replayed in preparing this extended version; we report the archived intervals with their stated scope, rather than claiming a new computer-assisted certificate. The results at $d=2$ have no corresponding continuous enclosure in that archive.
\begin{table}[htbp]
\centering
\caption{Fixed-time effective rotation: selected numerical values and archived error enclosures.}\label{tab:num-effective}
\begin{tabular}{rrrl}
\toprule
$d$ & $E(d)$ & $dE(d)$ & Historical enclosure for $E(d)$\\
\midrule
2 & .87227509 & 1.744550 & not enclosed\\
4 & .38484367 & 1.539375 & $[.38478706,.38490028]$\\
10 & .14886939 & 1.488694 & $[.14882719,.14891158]$\\
20 & .07408566 & 1.481713 & $[.07406576,.07410556]$\\
100 & .01479493 & 1.479493 & $[.01478717,.01480269]$\\
1000 & .00147940 & 1.479401 & $[.0014790189,.0014797839]$\\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\subsection{Homogeneous viscous pulses}
The inviscid reference stage in Section~\ref{sec:stage} uses a small force after the pulses to obtain the exact profile $C$. This force is \emph{not} used in the homogeneous viscous runs described here. In the numerical model we start with the orthogonal spectral representation of $B$, use the four signed pulses in the order $B,C,-B,-C$, and retain the resulting state. In the unit interval of zero drift we apply heat evolution only. A translation, when computed, acts on the actual resulting state, not on a newly inserted ideal profile.

Let $N_0=\lceil s_d/h_0^2\rceil$, $h=(s_d/N_0)^{1/2}$ and $S=4N_0h+1+d$. We denote the viscosity in normalized stage time by $\mu$; in raw execution time it is $\kappa=\mu/S$. This distinction is essential: $\mu$ is not the viscosity at the physical scale of the full cascade. In Section~\ref{sec:cascade} the dimensionless stage viscosity for the chosen time increments is $\nu/n^2$.

The spatial representation and the compressed evaluation of loop powers are detailed in Appendix~\ref{app:num-methods}. For $d=10$, cylinder radius $R=12$, resolution parameter $m=80$, $h_0=.002$ and $\mu=10^{-4}$, the number of loops is $82\,246\,703\,343$. The computation does not step through these loops individually. Figure~\ref{fig:num-swirl} reconstructs the azimuthal component from the stored coefficients at three cycle boundaries, using one signed colour scale. The remote profile emerges during the pulses, before any translating drift is used. The plot is a meridian cut, not a three-dimensional pressure field or a depiction of the subsequent concentration cascade.
\begin{figure}[htbp]
 \centering\includegraphics[width=\linewidth]{swirl.pdf}
 \caption{Azimuthal velocity reconstructed from stored Fourier--Bessel coefficients for $d=10$, $R=12$, $m=80$, $h_0=.002$, $\mu=10^{-4}$. The three panels show cycle boundaries at pulse fractions 0, $1/2$ and 1. The common colour scale is signed and the displayed meridian is only a subset of the cylinder.}\label{fig:num-swirl}
\end{figure}
At the last pulse boundary the squared coefficient norm is about $.98762431$, the distance to $C$ is $.14975960$, and the overlap with its projected profile is $.98259818$. Re-evaluation of the coefficient norms of the six stored states agreed with the archived energies to within $5.2\cdot10^{-12}$. This check establishes the consistency of the plotted data, not the accuracy of the continuous evolution.

For a fixed smaller discretization ($d=4$, $R=5$, $m=48$, $h_0=.004$) we compare several normalized viscosities in Figure~\ref{fig:num-viscosity} and Table~\ref{tab:num-viscosity}. The quantity denoted by $\mathcal E$ is the squared $L^2$ norm, not the kinetic energy $\mathcal E/2$. Increasing viscosity lowers the computed energy. It need not increase the distance to the unit-norm target monotonically, because the target error includes both the norm and the overlap. In particular a smaller target error is not evidence of improved numerical accuracy.
\begin{figure}[htbp]
 \centering\includegraphics[width=\linewidth]{viscosity.pdf}
 \caption{Archived compressed pulse-boundary trajectories on the same cylinder and at the same spatial and temporal resolution, for five viscosities. The dashed curve marked fail ($\mu=10^{-2}$) violates the residual criterion and is retained only as a diagnostic.}\label{fig:num-viscosity}
\end{figure}
\begin{table}[htbp]
\centering\caption{Pulse endpoint diagnostics, $d=4$, $R=5$, $m=48$, $h_0=.004$, compression dimension at most 24, two diffusion subdivisions per pulse. The residual column is a floating-point indicator for the compressed discretized loop, not a continuous error certificate.}\label{tab:num-viscosity}
\begin{tabular}{rrrrl}\toprule
$\mu$ & $\mathcal E$ & $\|u-C\|_2$ & Residual & Gate ($.05$)\\\midrule
0 & 1.000000 & .387018 & .013202 & pass\\
$10^{-5}$ & .998743 & .386872 & .012906 & pass\\
$10^{-4}$ & .987606 & .385728 & .013343 & pass\\
$10^{-3}$ & .888581 & .380651 & .029528 & pass\\
$10^{-2}$ & .381270 & .494638 & .310818 & fail\\\bottomrule
\end{tabular}
\end{table}
\FloatBarrier
\subsection{What the computations establish and what they do not}
The numerical evidence supports the interpretation of the pressure commutator as a transfer between separated regions and illustrates the persistence of the elementary transfer at small positive normalized viscosity. The effective integral calculation and the pulse computation are not identical numerical models. Their agreement in selected observables is useful but does not estimate all discretization errors. The Galerkin domain is an artificial cylinder, and the computations are axisymmetric. In particular, refinement of the spectral translation revealed a substantial discrepancy in the field despite nearly identical energies. An alternative reconstruction by characteristics for swirl improves cross-resolution agreement, but it is a hybrid endpoint, not a new fully viscous integration. Appendix~\ref{app:num-methods} records this and the unsuccessful attempts at concatenating two stages. No convergent numerical sequence of launches at times tending to zero has been established. The theoretical nonuniqueness proof does not rely on any of these computations.

\appendix
\section{The Hilbert-triple energy identity}\label{app:chain}
Let $X\subset H\subset X^*$ be a dense Hilbert triple. If $z\in L^2(J;X)$ and $z'\in L^2(J;X^*)$, then $z$ has a representative in $C(\overline J;H)$ and
\begin{equation}\label{eq:chain}
 \norm{z(t)}_H^2-\norm{z(s)}_H^2=2\int_s^t\langle z'(r),z(r)\rangle\,dr.
\end{equation}
The continuity statement is the trace theorem of Lions and Magenes \cite[Vol.~I, Chapter I, Proposition 2.1 and Theorem 3.1, pp.~18--20]{LM1972}. For the identity, reflect $z$ across the endpoints (it is continuous in $X^*$ by its $H^1(J;X^*)$ regularity), and convolve in time. The smooth approximations $z_j$ converge in $L^2(J;X)$ and their derivatives converge in $L^2(J;X^*)$. To justify convergence also at every time, apply the smooth energy identity to $q=z_j-z_k$ and choose a time where $\norm{q}_H^2$ is no larger than its mean on $J$. Then
\[
 \sup_{t\in J}\norm{q(t)}_H^2
 \le |J|^{-1}\norm{q}_{L^2(J;H)}^2+2\norm{q'}_{L^2(J;X^*)}\norm{q}_{L^2(J;X)}.
\]
The approximations are Cauchy in $C(\overline J;H)$ and passing to the limit in their identities proves \eqref{eq:chain}. This argument also explains why the integrability exponent $4/3$ available at the initial endpoint is insufficient for this particular chain rule.

\section{Pressure multipliers on a torus}\label{app:pressure}
We only need the second-order multipliers $R_iR_j=\partial_{ij}(-\Delta)^{-1}$. On $\R^3$ they are bounded on $L^p$ for $1<p<\infty$ by the Calder\'on--Zygmund theory, as in \cite[Propositions 4.15--4.16, pp.~74--75]{RP2019}. On the fixed torus choose a smooth cutoff $\chi$ supported in a small coordinate ball and equal to one near zero. The distribution $G_L-\chi N$ is smooth everywhere on the torus, by the local Green expansion in Section~\ref{sec:torus} and elliptic regularity away from zero. Therefore $\partial_{ij}G_L$ is a smooth kernel plus the periodization of $\partial_{ij}(\chi N)$. The latter differs from $\chi\partial_{ij}N$ by smooth compactly supported kernels. For a smooth periodic input $g$, choose finitely many smooth partition-of-unity factors $\psi_\alpha$ supported in small coordinate balls and lift $g_\alpha=\psi_\alpha g$ by zero to $\R^3$. Choose each ball small enough that the support of $\partial_{ij}(\chi N)$ added to it lies in a single larger coordinate patch. In that patch the localized periodic convolution equals the Euclidean convolution $\partial_{ij}(\chi N)*g_\alpha$; outside it the localized convolution is zero. On the bounded output patch,
\[
 \partial_{ij}(\chi N)*g_\alpha
 =\partial_{ij}N*g_\alpha + \partial_{ij}((\chi-1)N)*g_\alpha.
\]
The second kernel is smooth since $\chi-1$ vanishes near zero, and bounded on the bounded difference set of input and output coordinates. Its contribution is bounded in $L^p$ by $C\norm{g_\alpha}_p$ using H\"older on the bounded input patch. The first is the Euclidean second-order Riesz transform. Summing the finitely many localized bounds and the smooth periodic remainder gives the asserted $L^p$ estimate. Density extends it to every $g\in L^p$; the constant mode is annihilated because the kernel is a periodic derivative. This argument concerns a fixed torus only; no uniform $L^p$ bound in the growing period is used in the stage estimates, which require only $L^2$ Sobolev bounds.

\section{Exact radial coupling and the first transfer coefficient}\label{app:radial-num}
This appendix supplements Lemma~\ref{lem:rotation} in the Euclidean case. All statements concern the continuous effective commutator and are independent of the numerical data.
\begin{proposition}[Exact coupling for aligned radial swirls]\label{prop:radialexact}
For the profiles of Section~\ref{sec:target} in $\R^3$, with disjoint enclosing balls, the scalar identity \eqref{eq:num-exact-q} holds.
\end{proposition}
\begin{proof}
Write a centred profile as $W=f(|x|)Jx$, where $J$ is the skew matrix of rotation about $e_1$ and $f$ includes the normalization. Let $F(r)=-\int_r^\infty t f(t)^2\,dt$. Since $(Jx)\cdot x=0$, direct differentiation gives $(W\cdot\nabla)W=J^2\nabla F$. The function $F$ is smooth, radial and compactly supported. Integrating the identity $\partial_j(W_iW_j)=\partial_j((J^2)_{ij}F)$ against $x_k$ gives
\[
 \int W\otimes W=J^2\int F=M.
\]
Consequently $p_W[W]=(J^2:\nabla^2N)*F$, with $N(x)=1/(4\pi|x|)$. Outside the enclosing ball the kernel is harmonic in the integration variable. Spherical averaging at each radius gives $p_W[W](x)=M:\nabla^2N(x)=P_*(x)$ there. The same identity holds for any translation, using coordinates about its centre. For $B$ and $C$, the normalization gives $M=\tfrac12\operatorname{diag}(0,1,1)$ as in Lemma~\ref{lem:rotation}. By \eqref{eq:D}, separation and solenoidality of $C$,
\begin{align*}
 -(DB,C)&=\int \nabla^2p_B[B]:(C\otimes C)\\
 &=-\int \nabla p_B[B]\cdot J^2\nabla F_C\\
 &=\int F_C\,(J^2:\nabla^2p_B[B]).
\end{align*}
The last integrand is a radial weight about $de_1$ times a harmonic function throughout the target ball. Spherical averaging again reduces the expression to $M:\nabla^2P_*(de_1)$. The Hessian calculated in Lemma~\ref{lem:rotation} gives exactly $q_d$. No assertion about a periodic Green function is needed.
\end{proof}
\begin{proposition}[First error coefficient at the prescribed rotation time]\label{prop:radialasymp}
For the same profiles on $\R^3$, \eqref{eq:num-asymp} holds as $d\to\infty$. The constant $\gamma$ is strictly positive.
\end{proposition}
\begin{proof}
Let $H_{\rm sw}$ be the closed $L^2$ space of axisymmetric azimuthal fields $u(s,\rho)e_\theta$, with measure $2\pi\rho\,d\rho\,ds$. Such fields are solenoidal distributionally: integration in the angle annihilates the angular derivative of a test function. For an axial swirl input, $p_B[u]$ and $p_C[u]$ are axisymmetric by rotational covariance of the Newtonian kernel. Away from the source, $\nabla^2p\, e_\theta=(\partial_\rho p/\rho)e_\theta$, with smooth extension at the axis. Thus the expression in braces in \eqref{eq:D} is itself an azimuthal field, and $\Pp$ acts as the identity on it. This proves invariance of $H_{\rm sw}$ under $D$ (not necessarily under $A$ or $K$ individually). The restriction of $D$ kills inputs off the two supports and has an off-diagonal skew block on their sum.

Identify the target space with a fixed translated ball, and write $\xi_B=x_1$ and $\xi_C=x_1-d$ in local coordinates. For fields $v,w$, write $|v\rangle\langle w|$ for $u\mapsto(u,w)v$. In the swirl space the block from the source ball to the target ball of $-D/q_d$ is
\begin{equation}\label{eq:cross-exp}
 T_d=|C\rangle\langle B|-
 \frac5d\big(|\xi_C C\rangle\langle B|-|C\rangle\langle\xi_B B|\big)+O(d^{-2})
\end{equation}
in operator norm. To verify the coefficients directly, use the integral of the fourth derivative of $N$ in the proof of Lemma~\ref{lem:smoothing}. All four contracted indices are transverse. At $de_1$, for transverse indices $i,j,k,l$ the fourth derivative tensor equals
\[
 \frac{3}{4\pi d^5}(\delta_{ij}\delta_{kl}+\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk}).
\]
For any swirl $u$ supported at the source, its transverse tensor $\int B\otimes u$ is $(B,u) I_2/2$ by angular integration. Contracting yields $q_d(B,u)C$. The transverse fifth derivatives of this tensor on the axis vanish by the reflection $x_\perp\mapsto-x_\perp$; the axial derivative equals $-5/d$ times the tensor. The displacement in that direction is $\xi_C-\xi_B$. The same angular calculation with $\xi_B u$ gives the first-order term in \eqref{eq:cross-exp}. The sixth derivatives of $N$ are $O(d^{-7})$ on the connecting segments for $d\ge3R_0$. Multiplying the Taylor remainder by the two fixed profiles and applying Cauchy--Schwarz bounds the remainder after division by $q_d$ in operator norm by $O(d^{-2})$, uniformly on the unit sphere of the swirl space. Translation of the target does not change this norm.

Write $D/q_d=D_0+d^{-1}D_1+O(d^{-2})$, using the source-to-target block $-T_d$ and its negative adjoint. Then $D_0B=-C$, $D_0C=B$; $D_0$ vanishes on the orthogonal complement of their span. By radial symmetry, $(\xi_B B,B)=(\xi_C C,C)=0$. Formula~\eqref{eq:cross-exp} therefore gives
\[
 D_1B=5\xi_C C,\qquad D_1C=5\xi_B B.
\]
The unperturbed solution at scaled time $\tau$ is $\cos\tau B+\sin\tau C$. The first variation of $e^{-\tau D/q_d}B$ is
\[
 -\int_0^\tau e^{-(\tau-r)D_0}D_1(\cos r B+\sin r C)\,dr
 =-5\big(\sin\tau\,\xi_C C+(1-\cos\tau)\xi_B B\big).
\]
The bounded-operator Duhamel formula twice, on a fixed time interval, gives an $O(d^{-2})$ remainder in $L^2$ by \eqref{eq:cross-exp}. At $\tau=\pi/2$ the unperturbed state is $C$; the two first-variation fields have disjoint support, hence their squared norms add. The reverse triangle inequality now proves \eqref{eq:num-asymp}. A nonzero radial smooth profile cannot be supported on the plane $x_1=0$, so $\gamma>0$.
\end{proof}
For the particular numerical bump let $I_k=\int_0^1 r^k\exp(-2/(1-r^2))\,dr$. Angular integration gives $\|x_1V\|_2^2=I_6/(5I_4)$, and the dilation gives $\|x_1B\|_2^2=\|x_1V\|_2^2/4$. Thus $\gamma=5\sqrt{I_6/(4I_4)}$ for that bump. The numerical moments used in Figure~\ref{fig:num-effective} give $\|x_1B\|_2^2\simeq.017509006$ and $\|(x_1-d)C\|_2^2\simeq.070036024$. These numerical evaluations are not needed for either proposition.

\section{Numerical models, diagnostics and limitations}\label{app:num-methods}
This appendix describes the principal computations underlying Section~\ref{sec:numerical}. The companion technical supplement contains file-level provenance, data, code and reproduction instructions. All numbers quoted here are from archived runs or postprocessing of stored states; no new numerical evolution was needed to prepare this version.

\subsection{Effective Euclidean integral model}
On the invariant space $H_{\rm sw}$ of Appendix~\ref{app:radial-num}, multiplication by the azimuthal amplitude of each profile identifies its support space with a weighted scalar $L^2$ space. The measure on each meridian is $|W_\theta|^2\,2\pi\rho\,d\rho\,ds$, of total mass one. The two constant functions in these weighted spaces represent $B$ and $C$. The generator $-D/q_d$ has block form $\left(\begin{smallmatrix}0&-T_d^*\\T_d&0\end{smallmatrix}\right)$. Its bounded separated kernel is obtained from the fourth derivatives of the Newtonian potential by integrating the azimuthal angle; the two profile factors are accounted for by the weighted measures. This representation preserves the skew structure of the operator without discretizing two differential transports.

For clarity, the harmonic representation used in the archived enclosure calculation is described here. Let $H_j(s,\rho)$ denote the axisymmetric homogeneous harmonic polynomial of degree $j$ for the five-dimensional Laplacian $\partial_s^2+\partial_\rho^2+3\rho^{-1}\partial_\rho$, normalized by $H_j(s,0)=s^j$. The polynomials can be written as $r^j C_j^{3/2}(s/r)/C_j^{3/2}(1)$, where $r=(s^2+\rho^2)^{1/2}$ and $C_j^{3/2}$ is a Gegenbauer polynomial. Their absolute values are bounded by $r^j$: the polynomial is the average of $(s+i\rho\omega_1)^j$ over the unit sphere in $\R^4$, which is harmonic and has the required normalization. In unscaled local meridian coordinates $(x,R')$ at $C$ and $(y,S')$ at $B$, the normalized weighted kernel is
\begin{equation}\label{eq:num-harmonic}
 k_d(x,R';y,S')=\sum_{j,k\ge0}(-1)^j\binom{j+k+4}{4}\binom{j+k}{j}
 d^{-j-k}H_j(x,R')H_k(y,S').
\end{equation}
Here the two local radii are at most 1 and $1/2$. To see this expansion, for a fixed source ring the scalar pressure is axisymmetric and harmonic on the target ball. If $p$ is such a pressure, $p_\rho/\rho$ satisfies the five-dimensional axial Laplace equation (differentiate the three-dimensional axial equation). The smooth extension at the axis follows from evenness in $\rho$. Symmetry of the fourth derivative of $N$ gives the same harmonicity in the source variables. The separated kernel is analytic in local variables near zero. Its expansion into bihomogeneous terms is therefore separately harmonic and axial. In each bidegree the two axial harmonic factors are unique up to a constant; the recurrence of coefficients follows by applying the axial Laplacian. On the two axes the normalized angular kernel is $(1+(x-y)/d)^{-5}$, by the transverse fourth-derivative calculation in Appendix~\ref{app:radial-num}. Its binomial expansion determines the coefficients in \eqref{eq:num-harmonic}. The bound $|H_j|\le r^j$ gives absolute convergence for $d>3/2$. The identity extends from a neighborhood of the centres to the product of the two balls by analyticity.

If the total degree is truncated at $M$, put $a=3/(2d)$. Since the two weights are probability measures, the operator-norm error is bounded by the supremum of the omitted kernel:
\[
 \delta_M\le \sum_{n>M}\binom{n+4}{4}a^n
 \le \frac{\binom{M+5}{4}a^{M+1}}{1-a(M+6)/(M+2)}
\]
when the denominator is positive. The two weighted measures are radial in the effective five-dimensional coordinates. Different harmonic degrees are orthogonal; the squared norm of $H_j$ for radius $R_W$ is $R_W^{2j}I_{4+2j}/(h_j I_4)$, with $h_j=(2j+3)(j+2)(j+1)/6$. Indeed the spherical reproducing kernel of degree $j$ has constant diagonal $h_j$ under normalized spherical measure; the normalized axial kernel is $H_j$ on the sphere and its squared norm is $1/h_j$. Radial integration gives the formula. Thus the finite kernel matrix and its Gram matrix can be bounded using only radial moments and exact rational coefficients.

The archived NUM05 method combines this analytic tail with outward enclosures of the moments, bounds on the normalization and finite-matrix action, and a polynomial evolution with an integrated residual. For an exact skew generator $G$, a differentiable approximate trajectory $w$ with the same initial value satisfies $\|e^{\tau G}w(0)-w(\tau)\|\le\int_0^\tau\|w'-Gw\|\,dr$. The calculation additionally includes a time-argument error in representing $\pi/2$. The intervals in Table~\ref{tab:num-effective} are the archived result of that procedure. The data and arithmetic code are supplied separately; this preparation checks their provenance and mathematical scope but does not independently replay the directed-rounding implementation. These enclosures concern only the specified Euclidean effective model, not the full three-dimensional velocity space, the periodic problem, real transport pulses or viscosity.

\subsection{Cylindrical Fourier--Bessel Galerkin model}
The pulse computations use the artificial cylinder $-R<s<d+R$, $0<\rho<R$, with azimuthal symmetry and physical measure $2\pi\rho\,d\rho\,ds$. Let $L_c=d+2R$, $k_i=i\pi/L_c$, and $\beta_j$ the positive zeros of $J_1(\beta_jR)$, with $J_0,J_1$ Bessel functions. Let $c_i,s_i$ be the normalized cosine and sine of $k_i(s+R)$, with $c_0=L_c^{-1/2}$ and no $s_0$. Write $g_{aj}(\rho)=J_a(\beta_j\rho)/(\sqrt\pi R|J_0(\beta_jR)|)$ for $a=0,1$. For $\lambda_{ij}=k_i^2+\beta_j^2$, the two orthonormal families, in the coordinates $(e_s,e_\rho,e_\theta)$, are
\begin{align*}
 \mathbf t_{ij}&=c_i g_{1j}e_\theta &&(i\ge0),\\
 \mathbf p_{ij}&=\frac{\beta_j}{\sqrt{\lambda_{ij}}}s_i g_{0j}e_s
       -\frac{k_i}{\sqrt{\lambda_{ij}}}c_i g_{1j}e_\rho &&(i\ge1).
\end{align*}
Indeed $\rho^{-1}\partial_\rho(\rho J_1(\beta\rho))=\beta J_0(\beta\rho)$, so the two contributions to the divergence cancel. At the end caps the normal component vanishes, and at the cylindrical wall the radial and azimuthal components vanish; the axial component has zero radial derivative. At the caps the tangential components have zero axial derivative. These are artificial mixed boundary conditions, not the original problem on $\R^3$ or $\T^3$. Integration by parts for the vector Laplacian, including the cylindrical metric terms, gives the diagonal Dirichlet form $\sum_{ij}\lambda_{ij}(|u_{ij}|^2+|p_{ij}|^2)$. The stored array includes a dummy zero poloidal row at $i=0$, not a physical zero-diffusion mode.

The cutoffs are $i\le\lceil L_c m\rceil$, $j\le\lceil Rm\rceil$. Cosine/sine transforms on midpoint axial nodes and Gauss--Legendre radial quadrature realize projection and synthesis; the radial weights include $2\pi\rho$. The number of axial nodes is $\lceil q(\lceil L_cm\rceil+1)\rceil$, and the radial quadrature uses $\lceil q\lceil Rm\rceil\rceil+16$ nodes (here $q$ is a quadrature oversampling parameter, not $q_d$). The drift in each swirl pulse has the form $f(s,\rho)\rho e_\theta$. On axisymmetric vectors its transport is multiplication by $f$ times the skew rotation between $e_\rho,e_\theta$. Its Galerkin matrix is therefore skew in the coefficient inner product when the same quadrature and adjoint transforms are used. The translation is evaluated by an explicitly antisymmetrized discrete transport. The method retains both toroidal and poloidal components; the invariant swirl property of the effective commutator is not assumed for the separate pulses.

\subsection{Evaluation of large loop powers and error controls}
The exact Galerkin heat factor is diagonal. For background on exponential operator splitting with unbounded generators, see \cite{JL2000,IK2024}; for stiff exponential integration, see \cite{HO2010}; for matrix exponential actions and residual-based methods, see \cite{AH2011,BGH2013}. These references are not used as error certificates for the present implementation. The recorded algorithm uses Strang heat--transport subdivisions of each smooth pulse and finite Taylor expansions of the transport action. To avoid cancellation it evaluates the inviscid loop increment using the commutator of the two exponential increments, and adds the accumulated diffusion difference by telescoping. This is an approximation to the exact Galerkin loop; the exact contractivity of the continuous loop does not automatically transfer to the Taylor implementation.

For an exact contractive loop $L$ and an orthonormal basis $Q$ containing $x$, let $P=Q^*LQ$, $R_L=LQ-QP$. For the compressed power one has
\begin{equation}\label{eq:num-resid}
 \|L^n x-QP^nQ^*x\|\le\sum_{j=0}^{n-1}\|R_LP^jQ^*x\|.
\end{equation}
This follows by telescoping the local defect using contractivity. The code constructs smooth or adaptive bases, evaluates the scaled increment and forms the compressed operator, and uses a small matrix logarithm/exponential for the large power. Its residual indicators, Taylor and subdivision checks, and sampled energy defects are calculated in floating point. They are useful consistency tests, but do not jointly constitute a certified bound for the continuous solution. In particular a small residual sampled at a finite set of times is not a uniform-in-time estimate. Conversely failure of an upper-bound criterion is not a lower bound for the actual error.

Table~\ref{tab:num-refine} summarizes representative controls with the same spatial normalization. The $d=10$ comparisons are between the $m=72,80$ cases at $R=12$, $h_0=.002$, $\mu=10^{-4}$. At $d=4$ the final spectral translation is likewise sensitive to resolution even when the pulse endpoint is relatively stable. Errors due to cylinder boundaries, projection, quadrature, transport Taylor and splitting errors, compression and time sampling are separate layers and cannot be summed without compatible rigorous estimates.
\begin{table}[htbp]
\centering\caption{Selected archived refinement diagnostics. The differences are $L^2$ field comparisons, not differences of norms.}\label{tab:num-refine}
\begin{tabular}{p{.62\linewidth}r}\toprule
Comparison & Indicator\\\midrule
$d=4$, $m=48\to64$, pulse endpoint & $1.61036\,10^{-4}$\\
$d=4$, $m=48\to64$, final spectral translation & $.22570916$\\
$d=10$, $m=72\to80$, pulse endpoint & $1.966\,10^{-5}$\\
$d=10$, $m=72\to80$, final spectral translation & $.05652981$\\
$d=10$, inviscid $R=10\to12$, $m=80$, pulse endpoint & $.03260070$\\
$d=10$, inviscid $R=12\to14$, $m=72$, pulse endpoint & $.00804315$\\
\bottomrule\end{tabular}
\end{table}
\FloatBarrier

\subsection{Translation by characteristics: a hybrid diagnostic}
The final raw translation time is $d$, and $\kappa=\mu/S$ is very small in the representative $d=10$ experiment ($\kappa\simeq1.52\,10^{-13}$). The translation drift has no azimuthal component. The inviscid azimuthal velocity satisfies scalar transport in the meridian, preserving the measure $2\pi\rho\,d\rho\,ds$. Thus the azimuthal part of the stored pulse endpoint can be transported by backtracking characteristics. This reconstruction is compared on common quadrature nodes and checked by time-step and interpolation refinements. The poloidal part of the hybrid endpoint is \emph{retained} from the original viscous spectral translation, not independently recomputed by the characteristic method.

For an exact inviscid scalar swirl reference $v$, and the viscous swirl evolution $w$ with the same data and compatible boundary conditions, the difference satisfies the energy estimate
\[
 \|w(d)-v(d)\|_2^2\le\kappa\int_0^d\|\nabla v(r)\|_2^2\,dr.
\]
Here the gradient includes the azimuthal metric contribution $|v_\theta/\rho|^2$. Test the difference equation by the difference and use Young's inequality; the transport contributes zero. The gradient action measured in the archived characteristic calculation gives an empirical indicator $1.36\,10^{-5}$ for the norm difference, not a rigorous upper enclosure of the integral. The exterior contribution was obtained by subtracting quadratures and can have a small negative defect. No clipping is interpreted as certification.

At quadrature resolution $384$ the hybrid endpoint at $m=80$ has estimated squared norm $.98762526$, target error $.14976277$ and cross-resolution difference $.00310854$ with $m=72$. The latter consists mostly of the retained poloidal difference $.00310847$; the swirl difference is about $1.97\,10^{-5}$. Figure~\ref{fig:num-translation} shows how the discrepancy of the original spectral translation develops and the agreement of the hybrid endpoints. This is evidence for a useful reconstruction of swirl, not a validated full viscous endpoint.
\begin{figure}[htbp]
 \centering\includegraphics[width=\linewidth]{translation.pdf}
 \caption{Left: cross-resolution field differences during the original spectral translation ($m=72,80$). Right: common-node hybrid comparisons at two quadrature levels, with the original final spectral difference for reference. The two computations use different approximations for swirl.}\label{fig:num-translation}
\end{figure}
\FloatBarrier

\subsection{The interface and the attempted second stage}
A change of scale is unitary in $L^2$ when the exact field is retained. Projecting the rescaled field onto the next finite basis is a separate approximation. The azimuthal projection defect at the next $m=80$ stage is about $.06047187$; the poloidal defect is about $.00360788$. Only a small portion of the swirl defect lies in the support of the next pulses (Figure~\ref{fig:num-interface}). The two quadrature levels 256 and 384 produce projected swirl coefficients differing by about $4.96\,10^{-4}$ in $L^2$. This is an empirical refinement indicator and not a bound for the projection error.
\begin{figure}[htbp]
 \centering\includegraphics[width=.83\linewidth]{interface.pdf}
 \caption{Localization of the interstage projection defect, archived NUM09 estimates at quadrature resolution 384. The near swirl region includes a gap of .08 around the pulse supports; the last two bars are the individual core supports. These norms refer to different portions of the defect, not independent errors to be added.}\label{fig:num-interface}
\end{figure}
A useful endpoint comparison can separate the omitted swirl into a near part $g_n$ and a far part $g_f$, with the omitted poloidal part $g_p$. For a contractive pulse propagator $U$ and compatible swirl heat evolution $H$, one has the algebraic identity
\[
 U(g_n+g_f+g_p)=U(g_n+g_p)+(U-H)g_f+H(g_n+g_f)-Hg_n.
\]
The near swirl and poloidal fields are orthogonal. If $\|g_n\|=a$, $\|g_p\|=b$, and the far interaction is bounded by $f_*$, the endpoint norm is at most
\[
 \sqrt{a^2+b^2}+f_*+\|H(g_n+g_f)\|+a.
\]
The far interaction can be estimated by Duhamel and heat off-diagonal decay in a compatible domain. The full heat-tail damping requires an exact orthogonal projection. The archived approximate quadratures yield a conditional indicator $.009366$ (more conservative heat-tail substitution: $.010842$), rather than a certified pass at $.01$. Neither controls the entire trajectory. The subsequent calculations used the projected input only; the omitted defect was not propagated as part of the state.

The second-stage global bases of dimensions 37 and 40 failed the residual criterion. Adaptive temporal windows also failed, with residual indicators $.729053$ on the first $6.25\%$ and $.217457$ on the first $1.5625\%$ of the pulse evolution. The global tolerance was $.05$. A final full-space binomial experiment failed its feasibility gate. It was based on the identity, for an exact contraction $L$ and $0\le p<n$,
\begin{equation}\label{eq:num-binomial}
 \left\|L^nx-\sum_{j=0}^p\binom nj(L-I)^jx\right\|
 \le\binom n{p+1}\|(L-I)^{p+1}x\|.
\end{equation}
Indeed the truncated polynomial at step $k+1$ minus $L$ times that at step $k$ equals $-\binom kp(L-I)^{p+1}x$. Summing the local defects proves the inequality. The implemented loop is approximate; this formula alone does not bound its discretization and rounding errors. In the archived scan the norms of the terms for $n=\lfloor N_0/4\rfloor$ grow from about $5.30$ to $8.59\,10^{56}$ at order 17. Even after re-scaling to the shortest considered macrointerval ($N_0/64$), no degree from 4 to 16 meets the required truncation budget. A JSON serialization failure prevented storing the complete scan; the decision is recoverable from the printed norms, not from unrecorded states. The growth does not imply a lower bound on the actual approximation error or establish the spectrum of the operator. Figure~\ref{fig:num-failures} documents the negative results. No second translation or second full stage was validated, and no further numerical integrations were undertaken.
\begin{figure}[htbp]
 \centering\includegraphics[width=\linewidth]{failures.pdf}
 \caption{Negative diagnostics. Left: residual estimates for two unequal initial windows of the projected second-stage pulses, with the global acceptance threshold. Right: printed norms of successive binomial terms, not an evolution in time. Neither graph measures the actual continuous error.}\label{fig:num-failures}
\end{figure}
\FloatBarrier

\section{A continuous effective viscous evolution}\label{app:effective-viscous}
The failed compression of a nonideal input motivates changing the order of approximation. The following result uses the continuous smoothing commutator before any spatial projection. It is an analytic comparison for an elementary pulse phase, not a validated algorithm or a replacement for the construction of the main theorem.

\begin{proposition}[Heat and continuous commutator comparison]\label{prop:heat-comm}
Work on $\R^3$, with the profiles and the separated-support hypotheses of Lemmas~\ref{lem:smoothing} and \ref{lem:loop}; the same assertion holds on the large tori of Section~\ref{sec:torus} with their uniform bounds. Use the four smooth signed raw pulses $B,C,-B,-C$, each of duration $h\le1$ and integrated signed strength $\pm h$. Denote the one-loop exact viscous propagator by $V_{\kappa,h}$, for raw viscosity $\kappa\ge0$. Fix $N_0$ with $N_0h^2=s_d=\pi/(2q_d)$, and set $S=4N_0h+1+d$, $\kappa=\mu/S$, and $T_p=4N_0h/S$. For $x\in H^2_\sigma$,
\begin{align}\label{eq:num-effective-viscous-bound}
 &\|V_{\kappa,h}^{N_0}x-e^{\mu T_p\Delta-s_dD}x\|_2\\
 &\quad\le C h\|x\|_2+C\mu h(\|x\|_{H^2}+\|x\|_2)
       +\frac{\mu T_p s_d}{2N_0}\|[\Delta,D]\|_{2\to2}\|x\|_2.\notag
\end{align}
Here the commutator $[\Delta,D]$ has a bounded extension on $H$, of norm $O(d^{-5})$. The constants in the first two terms depend on the fixed smooth profiles and pulse shape, but not on $N_0,d,\mu,h$ in the separated regime of the lemmas. The exponential in \eqref{eq:num-effective-viscous-bound} is the time-one semigroup of the indicated generator, not the product of two exponentials.
\end{proposition}
\begin{proof}
Write $H_\kappa(r)=e^{\kappa r\Delta}$, and $U(r,0)$ for the inviscid evolution during one loop. It is unitary in $H$ and uniformly bounded in $H^2$ for $0\le r\le4h$ by Lemma~\ref{lem:groups} applied to the signed pulse strengths (including partial pulses). The raw drift $a(r)$ has uniformly bounded $C^2$ norm. For smooth data, $w(r)=H_\kappa(r)U(r,0)x$ satisfies
\[
 (\partial_r-\kappa\Delta+K_{a(r)})w=[K_{a(r)},H_\kappa(r)]U(r,0)x.
\]
Since the Helmholtz projection commutes with the Laplacian on these domains, for a fixed smooth $a$ the commutator on a smooth core is
\[
 [K_a,\Delta]z=-\Pp\Big((\Delta a)\cdot\nabla z+
                  2\sum_j (\partial_j a)\cdot\nabla\partial_j z\Big).
\]
It maps $H^2_\sigma$ to $H$ with norm bounded by $C\|a\|_{C^2}$. Differentiation of $H_\kappa(r-s)K_aH_\kappa(s)$ for fixed $a$ and integration gives
\[
 [K_a,H_\kappa(r)]=\kappa\int_0^r H_\kappa(r-s)[K_a,\Delta]H_\kappa(s)\,ds.
\]
The identity extends from smooth data to $H^2$ using the bounds just stated. Contraction of the heat semigroup in $H$ and $H^2$ bounds the right-hand side by $C\kappa r\|z\|_{H^2}$. By the energy estimate, the viscous propagator on one loop is contractive, including for smooth time-dependent drift. Duhamel applied to the defect of $w$ therefore yields
\begin{equation}\label{eq:num-local-heat}
 \|V_{\kappa,h}x-H_\kappa(4h)\widetilde L(h)x\|_2
 \le C\kappa h^2\|x\|_{H^2}.
\end{equation}
One may first use smooth data and then extend by density in $H^2$; all terms are bounded in the required norms. The order of the four pulses is the one defining $\widetilde L(h)$ in Section~\ref{sec:products}.

Set $Q=H_\kappa(4h)e^{-h^2D}$. Both factors are contractions in $H$. Lemma~\ref{lem:loop} bounds the additional local difference in replacing $\widetilde L(h)$ by $e^{-h^2D}$ by $Ch^3d^{-5}\|x\|_2$. Also
\[
 e^{-h^2D}-I=-\int_0^{h^2}D e^{-sD}\,ds,
\]
so its $H\to H^2$ norm is bounded by $Ch^2d^{-5}$ by unitarity and smoothing. Consequently $\|Q^jx\|_{H^2}\le\|x\|_{H^2}+Cjh^2d^{-5}\|x\|_2$ (use heat contraction in $H^2$ and $\|Q^jx\|_2\le\|x\|_2$ in each increment). The exact telescoping identity for the difference of two powers, with the local estimate applied to $Q^jx$, yields
\begin{align*}
 \|V_{\kappa,h}^{N_0}x-Q^{N_0}x\|_2
 &\le C N_0\kappa h^2(\|x\|_{H^2}+C s_dd^{-5}\|x\|_2)\\
 &\quad +C N_0 h^3d^{-5}\|x\|_2.
\end{align*}
Here $s_dd^{-5}$ is constant and $N_0\kappa h^2\le\mu h/4$. This proves the first two terms in \eqref{eq:num-effective-viscous-bound}.

For the remaining difference put $X=\mu T_p\Delta$ and $Y=-s_dD$. The bounded skew-adjoint perturbation $Y$ generates a contraction semigroup together with $X$; for $\mu>0$ this follows, for instance, by the bounded perturbation construction and the dissipativity energy identity on the generator domain, then density (for $\mu=0$ it is unitarity). The operator $\Delta D$ is bounded on $H$ by smoothing, while $D\Delta$ has a bounded extension equal to $-(\Delta D)^*$ on the smooth core. Thus $[\Delta,D]$ is bounded with the stated norm. The Lie product on time interval $\tau=1/N_0$ is $Q=e^{\tau X}e^{\tau Y}$. Differentiating $e^{(\tau-r)(X+Y)}e^{rX}e^{rY}$ on the generator domain gives the defect $e^{(\tau-r)(X+Y)}[e^{rX},Y]e^{rY}$. The formula
\[
 [e^{rX},Y]=\int_0^r e^{(r-s)X}[X,Y]e^{sX}\,ds
\]
is justified on the core, then extended by boundedness; $Y$ preserves the Laplacian domain by smoothing. Contractivity bounds its norm by $r\|[X,Y]\|$. Integration proves $\|Q-e^{\tau(X+Y)}\|\le\tau^2\|[X,Y]\|/2$. Telescoping the $N_0$ powers yields the last term of \eqref{eq:num-effective-viscous-bound}.
\end{proof}

\subsection{Consequences for a possible discretization}
The effective equation in pulse fraction $r\in[0,1]$ is
\[
 z_r=\mu T_p\Delta z-s_dDz.
\]
If $D_M$ is a bounded skew-adjoint approximation to $D$ in operator norm on the same Hilbert space, then bounded perturbation and contraction give
\[
 \|e^{\mu T_p\Delta-s_dD}-e^{\mu T_p\Delta-s_dD_M}\|_{2\to2}
 \le s_d\|D-D_M\|_{2\to2}.
\]
The bounded-commutator estimates for Lie and symmetric splittings in \cite[Theorem 2.3 and Section 3.3]{IK2024} are relevant to this effective equation. The direct harmonic approximation in the Euclidean swirl space, combined with exact heat, is one candidate for such an approximation on that invariant space. For a finite-dimensional spatial model one must separately estimate the heat projection and domain truncation. For general solenoidal data the approximation of $D$ must include the other components. Neither \eqref{eq:num-effective-viscous-bound} nor the bounded-perturbation estimate supplies explicit sufficiently small constants for the archived values of $h,d$, or a certificate for the auxiliary cylinder.

There is a concrete distinction from discretizing the transports separately. With an orthogonal spatial projection $\Pi$ and on a common smooth core where the products are defined,
\begin{align*}
 [\Pi A\Pi,\Pi K\Pi]
 =\Pi D\Pi-\Pi A(I-\Pi)K\Pi+\Pi K(I-\Pi)A\Pi.
\end{align*}
The last two terms need not have the same smoothing estimate as $D$. Strong convergence of a projection on fixed smooth profiles does not imply uniform control of these terms on the unit sphere of the Galerkin space. The reported failure of explicit binomial macrosteps is consistent with loss of these cancellations, but is not a proof of its cause. For example, on the $d=10$ cylinder the largest retained diffusion eigenvalue is approximately $126364$, so for pure heat and the first macrointerval $n=\lfloor N_0/4\rfloor$, the ratio of the second binomial term norm to the first is at most $(n-1)\|e^{4\kappa h\Delta_m}-I\|/2\simeq1.61$ as an upper estimate, using $1-e^{-x}\le x$. The observed ratio for the implemented increment was approximately $8296$. This excludes pure heat as an explanation of the observed ratio; it does not identify a spectral radius or separate truncation and arithmetic effects.

\subsection{Other directions: weak residuals and observables}
For smooth bounded drift on a positive time interval, suppose an approximate trajectory has projected residual $\Pp\operatorname{div}F$ in the homogeneous viscous equation. Under the energy hypotheses allowing a difference test, its difference $e$ from an exact solution satisfies
\[
 \|e(t)\|_2^2+\nu\int_s^t\|\nabla e\|_2^2
 \le\|e(s)\|_2^2+\nu^{-1}\int_s^t\|F\|_2^2.
\]
The identity uses integration by parts and the cancellation of the transport, followed by Young's inequality. This is a homogeneous negative-norm estimate, not the corresponding bound for an arbitrary inhomogeneous $H^{-1}$ residual. It may be useful for spatially fine errors, but the factor $\nu^{-1}$ must be accounted for in the relevant normalized stage time.

For a fixed terminal test $c\in H$, duality gives $(E_\nu(t,s)x,c)=(x,E_\nu(t,s)^*c)$. The adjoint trajectory on a positive interval is the backward adjoint with terminal datum $c$; in reversed time it is again a contractive forward viscous evolution with the drift negated and time reversed. Applying the heat--commutator argument to the reversed, signed pulse schedule (and correspondingly the reversed commutator sign) can bound the error of this observable for arbitrary $L^2$ input by the adjoint approximation error for a smooth terminal profile. It does not bound the full field. The initial-endpoint adjoint obstruction discussed in the main text does not preclude this positive-time calculation. Finally, exact unitary dilations and contractive stage propagators allow addition of verified endpoint error bounds across a finite number of stages. Those bounds would need to include all the numerical layers identified above. These directions suggest future mathematical and computational work; no such new calculation is claimed in this paper.

\section*{Use of generative AI}
Generative AI tools (OpenAI ChatGPT, including Astra) were used in exploring the construction, developing and reconstructing mathematical arguments, assisting critical checks and bibliographic searches, drafting the text, and preparing the \LaTeX{} source and schematic figures. In the computational part these tools also assisted with the development of numerical code, analysis of archived outputs, postprocessing, preparation of figures and reconstruction of mathematical error estimates. The figures showing computed fields are derived from numerical data, not generated illustrations. Responsibility for the mathematical content, references and presentation rests entirely with the author.

\section*{Statements and Declarations}
\noindent\textbf{Funding.} No funding was received for this research.

\noindent\textbf{Competing interests.} The author declares no competing interests.

\noindent\textbf{Data availability.} The theoretical proofs do not require datasets. The numerical illustrations are based on archived computational results and stored coefficients. Selected tables, compact meridian cuts and diagnostics are included in the companion reproducibility package prepared for this version; larger field files are retained by the author. The package and additional archived data can be requested from the author. No public dataset identifier is asserted here.

\noindent\textbf{Code availability.} Selected original computational scripts and the postprocessing scripts for the figures are included in the companion reproducibility package, obtainable from the author. The schematic figures are reproducible from the embedded TikZ source.

\noindent\textbf{Preprint.} This extended preprint adds numerical illustrations and independent analytical appendices to the theoretical version dated 15 December 2026. It is not a peer-reviewed version. An earlier preprint is available at \href{https://arxiv.org/abs/2612.20958v1}{arXiv:2612.20958v1}.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}